\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{%
  pdftitle={Cycle-Space Couplings, Four-Cut Decompositions, and the Ten-Sevenths Barrier in Half-Integral TSP},
  pdfauthor={James Kurz}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\E}{\mathbb{E}}            % expectation

\newcommand{\F}{\mathbb{F}}
\newcommand{\one}{\mathbf{1}}

\newcommand{\sep}{\mathrm{SEP}}        % subtour polytope
\newcommand{\prism}{\mathbin{\square}} % Cartesian product

\begin{document}

\title[Cycle-space couplings and the ten-sevenths barrier]{Cycle-Space
Couplings, Four-Cut Decompositions, and the Ten-Sevenths Barrier in
Half-Integral TSP}

\author{James Kurz}
\address{Independent Researcher}
\email{james.kurz@gmail.com}
\thanks{ORCID: 0009-0005-1784-7675}



\begin{abstract}
Let $x$ be a half-integral point of the subtour relaxation of the metric
traveling salesman problem, and let $H$ be the $4$-regular multigraph with
$2x_e$ copies of each edge $e$. Splitting $H$ along its proper four-edge cuts leaves
doubled triangles and \emph{atoms}: simple $4$-regular graphs in which every cut
with at least two vertices on each side has at least six edges. We build random
tours by sampling a random even subgraph of every piece, gluing the pieces along
the cuts through a common law at the vertices, and joining the components by a
doubled spanning tree. We prove that $x$ admits a distribution of tours with
expected multiplicity at most $\frac{677}{468}x_e<1.4466\,x_e$ on every edge $e$. If
the support of $x$ is planar, the factor improves to $\frac{87}{61}<1.4263$. The
planar proof uses two independent random cuts of plane graphs and Edmonds'
description of the perfect matching polytope, and neither Guenin's edge-colouring
theorem nor the four-colour theorem. The factor is $\frac{10}{7}$, whatever the depth
of the decomposition, if every atom carries a random $2$-factor that uses each pair of
edges at each vertex with probability $1/6$, or is the square of the $7$-cycle. The
same factor holds for further classes, in some cases after allowing an exception at one
vertex of an atom. They include the atoms that can be drawn with at most one crossing,
those of even order $n$ with an independent set of size $n/2-1$ apart from three
excluded configurations, and all atoms of even order at most $20$ or odd order at most
$13$; in particular $\frac{10}{7}$ holds unconditionally by hand for every
half-integral point on at most $14$ vertices. Order $20$ depends on a finite computer
check, and every other proof uses no computation. If every atom of even order has a
perfect matching whose complement has no bridge, a weak form of a conjecture from a
companion paper, the factor $\frac{10}{7}$ holds at every half-integral point. When all
atoms are bipartite we obtain $\frac75$, and $\frac{43}{31}$ under a girth condition
and a condition on the doubled triangles. A single doubled triangle shows that
$\frac{10}{7}$ is the limit of rooted gluing with one common symmetric local law, so
the planar and bipartite bounds rely on asymmetric laws. Finally, we prove that
$\frac{13}{128}$ is the exact worst-case slope of the uniform even subgraph on reduced
partitions.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Half-integral points}\label{subsec:intro-half}

The subtour relaxation of the traveling salesman problem on $n\ge3$ vertices
is the polytope $\mathrm{SEP}(n)$ of vectors $x\ge0$ on the edges of the complete
graph with $x(\delta(v))=2$ at every vertex and $x(\delta(S))\ge2$ for every
nonempty proper subset $S$. For a metric cost $c$, the ratio between the cost of a
shortest Hamiltonian cycle and the minimum of $c\cdot x$ over $\mathrm{SEP}(n)$ is
conjectured never to exceed $\frac43$. Wolsey~\cite{Wol80} proved $\frac32$ (see also~\cite{SW90}), and
Karlin, Klein and Oveis Gharan~\cite{KKO22} proved $\frac32-\varepsilon$ for a
small $\varepsilon>0$, after their approximation algorithm with a factor below $\frac32$ for metric costs~\cite{KKO24}. Following Goemans~\cite{Goe95} and Carr and
Vempala~\cite{CV04}, for a fixed point $x$ every metric $c$ has a tour of cost at
most $\rho\,c\cdot x$ if and only if there is a random tour $W$ in the support of
$x$ with $\mathbb{E}W_e\le\rho\,x_e$ for every edge $e$; this is the form in which
we state our results.

A point is \emph{half-integral} if all its coordinates lie in
$\{0,\frac12,1\}$. Schalekamp, Williamson and van Zuylen~\cite{SWvZ14} conjectured
that the largest integrality gap is attained at half-integral points, and these
points have become the main testing ground for the four-thirds conjecture. Karlin,
Klein and Oveis Gharan~\cite{KKO20} gave a $1.49993$-approximation for them, the
first improvement over $\frac32$. Gupta, Lee, Li, Mucha, Newman and
Sarkar~\cite{GLLMNS24} improved the constant to below $1.4985$ by a matroid-based
rounding, and Klein and Taziki~\cite{KT25} proved $1.49776$ by dual charging.
Sharper bounds are known on structured subclasses: $\frac43$ for half-triangle
points by Boyd and Carr~\cite{BC11}, $\frac{10}7$ for square points by Boyd and
Seb\H{o}~\cite{BS21}, $\frac43$ for cycle-cut instances by Jin, Klein and
Williamson~\cite{JKW25}, who also showed that the maximum entropy algorithm achieves
$\frac{10}7$ there~\cite{JKW26}, and $\frac43$ for points with short trail decompositions by
Bhattacharjee~\cite{Bha26}. Haddadan and Newman~\cite{HN23} glued
distributions of tours across tight cuts. For points whose only tight cuts are the
degree cuts, Wu and Peng~\cite{WP26} proved $\frac{5841}{4000}$, and $\frac{13}9$
when the support is bipartite, and the companion paper~\cite[Theorem~1.2]{Kur26Cubic} (whose second version
also gives a complete Lean~4 formalization of its main theorem) proved
$\frac{11}8-\frac5{8n}$ for $n\ge5$ with a uniformly random even subgraph. In a separate
preprint~\cite{Kur26Half} the author gives a rounding of every half-integral point
with factor below $1.457122$.

\subsection{The method}\label{subsec:intro-method}

Let $x$ be half-integral and let $H=H(x)$ be the multigraph with $2x_e$ parallel
copies, called \emph{labels}, of each edge $e$. It is $4$-regular and
$4$-edge-connected, and a random tour of $H$ with expected multiplicity at most
$\rho/2$ on every label gives the ratio $\rho$ at $x$.

Most rounding schemes for $\mathrm{SEP}(n)$ follow Christofides and
Serdyukov~\cite{Chr76,Ser78}: they sample a connected structure and then correct its parity. We reverse the
order. We first sample an \emph{even} set $A$ of labels, so that the parity is
already right, and then connect the components of $A$ by a doubled spanning tree
$D$ chosen after $A$. The tour is $\mathbf{1}_A+2\cdot\mathbf{1}_D$. Its cost is
governed by one number per partition of the vertex set: the expected number of
components of $A$ after contracting the parts, compared with the number of labels
between parts (Proposition~\ref{prop:completion}).

The local behaviour of $A$ at a vertex is captured by its \emph{star law}, the
distribution of the set of selected labels among the four labels at the vertex.
We use the symmetric laws $S(z)$, $\frac12\le z\le\frac23$, which give each of the
six pairs probability $z/4$ and the empty and the full star probability
$\frac12-\frac34z$ each. A uniformly random even set has $S(\frac12)$ everywhere. On a
chain of parallel pairs, a \emph{doubled cycle}, it is expensive: a pair left empty
must be bought twice, and with $S(z)$ this happens with probability
$\frac{1-z}2$, so the ratio on such a chain is $2-z$, which is $\frac32$ for the
uniform law. Larger $z$ means more vertices of degree two. At $z=\frac23$ there are
no vertices of degree zero or four, and the even set is a random $2$-factor that
uses every pair at every vertex with probability $\frac16$. We call such a random
$2$-factor a \emph{pair-uniform factor law}. A $2$-factor, however, may have many
cycles, all of which must be joined.

Two observations organize the paper. First, the multigraph $H$ splits along its
four-edge cuts into doubled triangles and \emph{atoms}, simple $4$-regular graphs in
which every cut with at least two vertices on each side has at least six edges
(Section~\ref{sec:prelim}). Random even sets of the pieces with a \emph{common} star
law can be glued along these cuts by conditioning on the shared star, to any depth.
Second, a doubled triangle supports $S(z)$ only for $z\le\frac47$
(Theorem~\ref{thm:intro-floor}), and the mixture of the uniform law and a
pair-uniform factor law in proportion $4:3$ has exactly the star law $S(\frac47)$.
The main work is a discharging argument showing that this mixture can be completed
at cost $\frac3{28}$ per label inside every atom, which gives the ratio
$1+4\cdot\frac3{28}=\frac{10}7$.

On planar supports the symmetric law can be given up. A plane drawing singles out one
of the three pairings at each vertex, the one that joins opposite labels, and splitting
along four-edge cuts preserves the cyclic order. The star law may therefore treat this
pairing differently from the other two and still be the same on both sides of every
cut. Section~\ref{sec:plane-couplings} uses this freedom to pass below $\frac{10}7$.

\subsection{Main results}\label{subsec:intro-results}

Splitting $H$ repeatedly along four-edge cuts with at least two vertices on each
side ends with pieces that are doubled triangles or atoms. We call the latter the
\emph{atoms of the decomposition}; the decomposition need not be unique, and our
hypotheses refer to some fixed decomposition.

\begin{theorem}\label{thm:intro-main}
Let $x\in\mathrm{SEP}(n)$ be half-integral. Suppose that $H(x)$ has a four-cut
decomposition each of whose atoms has a pair-uniform factor law or is isomorphic to
the square $C_7^2$ of the $7$-cycle. Then there is a random tour $W$ of the complete
graph, supported on the support of $x$, with
\[
 \mathbb{E}W_e\le\tfrac{10}7\,x_e\qquad\text{for every edge }e .
\]
In particular some Hamiltonian cycle costs at most $\frac{10}7\,c\cdot x$ for every
metric $c$. The hypothesis holds for every atom that
\begin{enumerate}
\item[(a)] is $4$-edge-colourable, in particular every bipartite atom and every
planar atom of even order;
\item[(b)] has a perfect matching whose complement has no bridge;
\item[(c)] is the line graph of a simple $3$-edge-connected cubic graph;
\item[(d)] is the square $C_n^2$ of a cycle, $n\ge5$;
\item[(e)] has at most seven vertices.
\end{enumerate}
\end{theorem}

There is no restriction on the number of pieces, the depth of the decomposition,
the joins between atoms, or the six-edge cuts inside an atom, and different atoms
may use different laws. The point $x$ need not be a vertex of $\mathrm{SEP}(n)$ or
an optimal solution. Part (a) for planar atoms uses Guenin's edge-colouring
theorem, whose proof is an unpublished manuscript~\cite{Gue05}. For points with planar
support Theorem~\ref{thm:intro-planar} gives a smaller factor without it. Part (b) connects
the theorem with the matching conjecture of~\cite{Kur26Cubic}, which asserts that every atom of even order has a perfect
matching whose complement is $3$-edge-connected. The square $C_7^2$ has no
pair-uniform factor law, but a law of its own
(Proposition~\ref{prop:c72}). The number $\frac{10}7$ is also the ratio of the maximum
entropy algorithm on cycle-cut instances~\cite{JKW26}, where $\frac43$ was already
known~\cite{JKW25}; here the decomposition may contain atoms of all the types above.

The hypothesis is not universal. An atom is \emph{apex-over-bipartite} if deleting
some vertex leaves a bipartite graph. Such atoms of odd order exist in order nine
and in every order $4h+1$ with $h\ge4$ even, and none of them has a
pair-uniform factor law: a parity identity
(Theorem~\ref{thm:apex}) shows that every symmetric star law $S(\zeta)$ on such an
atom of order $n$ has $\zeta\le\frac{2n-2}{3n-2}$. For $C_7^2$ the largest
symmetric star law is $S(\frac{32}{49})$ (Proposition~\ref{prop:c72-zeta}). For
atoms that support only a weaker law, Theorem~\ref{thm:curve} gives the ratio
$\frac{8-7\zeta}{5-4\zeta}$ whenever every remaining atom supports $S(\zeta)$ with
$\frac{13}{21}\le\zeta\le\frac23$.

On bipartite atoms the symmetric law can be abandoned in favour of laws adapted to
the joins, and this goes below $\frac{10}7$.

\begin{theorem}\label{thm:intro-bipartite}
Let $x\in\mathrm{SEP}(n)$ be half-integral, and suppose that $H(x)$ has a four-cut
decomposition all of whose atoms are bipartite. Then $x$ admits a random tour with
$\mathbb{E}W_e\le\frac75\,x_e$ for every edge $e$. If, in addition, every atom has
girth at least six and no doubled triangle of the reduced decomposition is joined
to three atoms, the bound improves to $\frac{43}{31}$.
\end{theorem}

The joins between atoms are again unrestricted. The value $\frac75$ also occurs for
unweighted graph metrics, by Seb\H{o} and Vygen~\cite{SV14}; here the metric is
arbitrary and the assumption is on $x$.

For bipartite pieces in which every cut with at least $k$ vertices on each side has at
least $2k+2$ edges, $1\le k\le4$, joined along four-edge cuts to any depth,
Roberts~\cite{Rob26} gives a Lean proof of a mean load of at most $\frac{799}{1200}$ per
edge, which is the ratio $\frac{799}{600}\approx1.3317$ and is better than both
constants of Theorem~\ref{thm:intro-bipartite} on these graphs.
Theorem~\ref{thm:intro-bipartite} also covers bipartite atoms with four-cycles, or with
six-edge cuts that have at least three vertices on each side, which these conditions
exclude.

Our constructions are \emph{rooted}: every piece is completed so that it stays
connected after its root is removed, which is what allows gluing to any depth. The
ratio $\frac{10}7$ is the limit of rooted constructions with one symmetric star law,
as the following statement about a single doubled triangle shows.

\begin{theorem}\label{thm:intro-floor}
Let $A$ be a random even set of a doubled triangle with star law $S(z)$ at each of
its three vertices. Then $z\le\frac47$. Moreover, if $r$ is one of the vertices,
$L$ is the pair of labels joining the other two vertices, and $D$ is a random set
of labels, then
\[
 \mathbb{E}\bigl(|A\cap L|+2|D\cap L|\bigr)\ge2-z\ge\tfrac{10}7 .
\]
Here $D$ may be any random set, coupled with $A$ in any way, such that the labels
of $A\cup D$ that are not at $r$ join the other two vertices.
\end{theorem}

Theorem~\ref{thm:intro-main} attains this floor, and
Theorems~\ref{thm:intro-bipartite} and~\ref{thm:intro-planar} pass it by using laws that
are not symmetric at the joins. The floor concerns this way of gluing, not the
integrality gap.

Finally we determine how far the uniform law itself goes. A \emph{bundle} is a pair
of labels, two bundles are equivalent if their symmetric difference is a cut, and a
partition is \emph{reduced} if no bundle from a class of at least three equivalent
bundles has both labels between the same two parts (Section~\ref{sec:prelim}).
Merging the parts across such bundles is the step that requires a change of law;
on reduced partitions the uniform law is the natural benchmark.

\begin{theorem}\label{thm:intro-uniform}
Let $H$ be a loopless $4$-regular $4$-edge-connected multigraph and let $U$ be a
uniformly random even set of $H$.
\begin{enumerate}
\item[(a)] For every reduced connected partition $P$ with at least three parts,
\[
 \mathbb{E}\bigl(\kappa(P,U)-1\bigr)\le\tfrac{13}{128}\,|\delta P|-\tfrac{13}{32},
\]
where $\kappa(P,U)$ is the number of components of $U$ after contracting the parts.
\item[(b)] The slope $\frac{13}{128}$ is best possible. Join two copies of $K_5$
through a chain of $L\ge2$ doubled squares with transverse joins. On the resulting
simple graph the singleton partition is reduced and has ratio
\[
 \frac{52L+143}{512(L+4)}>\frac{26L+70}{64(4L+16)} .
\]
Both sides tend to $\frac{13}{128}$. The right side exceeds $\frac1{10}$ for
$L\ge82$, and the exact ratio does so if and only if $L\ge78$.
\item[(c)] For single-atom flat instances the bound improves to
$\frac3{32}|\delta P|-\frac5{16}$, and for flat simple necklaces to
$\frac{37}{384}|\delta P|-\frac9{32}$, in the sense of
Section~\ref{sec:uniform-excess}.
\end{enumerate}
\end{theorem}

The three slopes satisfy $\frac3{32}<\frac{37}{384}<\frac1{10}<\frac{13}{128}<\frac3{28}$.
The completion budgets for the ratios $\frac75$ and $\frac{10}7$ are $\frac1{10}$ and
$\frac3{28}$ per label. So on reduced partitions the uniform law alone fits the
$\frac{10}7$ budget, while part (b) shows that no argument based on the uniform law
on reduced partitions can reach $\frac75$ in general, although it can on the flat
classes of part (c). The graphs in (b) exceed $\frac1{10}$ only from $164$
vertices on, far beyond the reach of exhaustive searches over small graphs.

\subsection{Exceptional vertices, planar supports and all half-integral points}\label{subsec:intro-exceptional}

A pair-uniform factor law may fail to exist because of a parity condition that
can be charged to a single vertex. Section~\ref{sec:atom-tests} allows a law that
is exceptional at one vertex of each atom and corrects the uniform law at the
same vertex. This covers many more atoms.

\begin{theorem}\label{thm:intro-tests}
The conclusion of Theorem~\ref{thm:intro-main} holds whenever every atom $H$ of the
decomposition satisfies the hypothesis of that theorem or at least one of the
following conditions.
\begin{enumerate}
\item[(a)] $H$ can be drawn in the plane with at most one crossing.
\item[(b)] $H$ is apex-over-bipartite.
\item[(c)] $H$ has odd order and a vertex $w$ such that $H-w$ has a perfect matching
$M$ for which $H-M$ has no bridge.
\item[(d)] The edges of $H$ split into triangles, or into a Hamilton cycle and a
$2$-factor with at most one odd circuit, or $H$ is a Cayley graph of a finite abelian
group, or a Cartesian product of two graphs with at least two vertices each.
\item[(e)] $H$ has even order $n$ and an independent set $Y$ of size $\frac n2-1$, and
the four edges with no end in $Y$ do not form a graph isomorphic to
$P_4\sqcup K_2$, $P_3\sqcup 2K_2$ or $4K_2$.
\item[(f)] $H$ has even order at most $20$ or odd order at most $13$.
\end{enumerate}
Different atoms may satisfy different conditions. The conclusion also holds whenever
the support of $x$ can be drawn in the plane with at most one crossing.
\end{theorem}

In particular the ratio $\frac{10}7$ holds unconditionally by hand at every
half-integral point on at most fourteen vertices, since no atom of the decomposition has
more vertices than $H(x)$, and even orders at most $18$ together with odd orders at most
$13$ are proved entirely by hand (Appendix~\ref{sec:small-orders}), independently of
order $20$. Condition (a) and the last statement use Guenin's theorem~\cite{Gue05}, which
builds on the four-colour theorem~\cite{RSST97}; the other conditions use neither. In
(e) eight of the eleven possible configurations of the four edges are covered, at every
order. Condition (c) cannot be replaced by a colouring condition: there are arbitrarily
large atoms of odd order, the smallest in our construction with $45$ vertices, in which
the deletion of any vertex leaves a graph that is not $4$-edge-colourable.

The proof of (f) uses no computation for even orders at most $18$ and for all odd orders
at most $13$ (Appendix~\ref{sec:small-orders}). Order $20$ is different in kind. A hand
argument reduces it to $88$ configurations, whose list was generated by computer. A count
of cut edges excludes $62$ of them, and an exhaustive computer check, carried out by two
independent programs archived in \texttt{verifiers/order20\_condition\_e/}, excludes the
other $26$. No other proof in this paper depends on a computation.

\begin{theorem}\label{thm:intro-planar}
Every half-integral point $x\in\mathrm{SEP}(n)$ with planar support admits a
random tour $W$ with $\mathbb{E}W_e\le\frac{87}{61}x_e$ for every edge $e$, where
$\frac{87}{61}=\frac{10}7-\frac1{427}$.
\end{theorem}

The proof is in Section~\ref{sec:plane-couplings}. On each plane atom it mixes the
uniform law with a law obtained from two independent random cuts. The one matching
theorem it needs is Edmonds' description of the perfect matching
polytope~\cite{Edm65}. It uses neither Guenin's theorem nor the four-colour theorem,
which an argument through $4$-edge-colourings and Theorem~\ref{thm:intro-tests}(a) would
require for the weaker factor $\frac{10}7$. With arbitrary cut laws of this kind the
method cannot give a factor below $\frac{17}{12}$. Whether cut laws chosen to suit the
atom give $\frac43$ for planar supports is open.

Theorem~\ref{thm:intro-planar} is a statement about the relaxation. It is not implied by
the approximation scheme for shortest path metrics of planar graphs~\cite{Kle08}, which
compares with an optimal tour; see Section~\ref{subsec:planar}.

The next result connects the ratio $\frac{10}7$ at \emph{all} half-integral points
with a question about perfect matchings.

\begin{theorem}\label{thm:intro-matching}
Suppose that every atom of even order has a perfect matching whose complement has
no bridge. Then every half-integral point $x\in\mathrm{SEP}(n)$ admits a random
tour $W$ with $\mathbb{E}W_e\le\frac{10}7x_e$ for every edge $e$. In particular
this follows from the matching conjecture~\cite[Conjecture~1.5]{Kur26Cubic}, in
which the complement is required to be $3$-edge-connected.
\end{theorem}

The point $x$ need not minimize any metric cost. For half-integral points that do
minimize a metric cost and have only degree cuts tight, the matching conjecture
gives $\frac43$~\cite[Proposition~1.6]{Kur26Cubic}. The hypothesis of
Theorem~\ref{thm:intro-matching}, called Condition $E$ in
Section~\ref{sec:further-tests}, is open; by Theorem~\ref{thm:small-orders} it
holds for all atoms of even order at most $18$, and by Theorem~\ref{thm:twenty}
also for order $20$. Two further results need no
hypothesis on the atoms. \emph{Flat instances with cubic skeleton} are defined in
Section~\ref{sec:uniform-excess}: there the necklaces are simple paths of doubled
edges that join arbitrary connected hubs in the pattern of a cubic graph.

\begin{theorem}\label{thm:intro-flat}
Every half-integral point whose quartic multigraph is a flat instance with cubic
skeleton admits a random tour $W$ with $\mathbb{E}W_e\le\frac{10}7x_e$ for every
edge $e$. The number and the lengths of the necklaces are arbitrary.
\end{theorem}

\begin{theorem}\label{thm:intro-global}
Every half-integral point $x\in\mathrm{SEP}(n)$ admits a random tour $W$ with
$\mathbb{E}W_e\le\frac{677}{468}\,x_e$ for every edge $e$, where
$\frac{677}{468}<1.4466$.
\end{theorem}

Theorem~\ref{thm:intro-global} improves the bounds $1.49776$ of~\cite{KT25},
$1.457122$ of~\cite{Kur26Half}, and $\frac{1041}{719}<1.4479$ of the first version of
this paper. Its proof replaces the pair-uniform factor law by a weaker law that exists
on every atom, and bounds the number of its components by a rank argument that also
accounts for the corners of circuits (Appendix~\ref{sec:weighted-rank}). The same
appendix gives a family of atoms on which a related method, based on one fixed
nowhere-zero four-flow, cannot reach $\frac{10}7$.

\subsection{Organization}\label{subsec:intro-organization}

Section~\ref{sec:prelim} sets up the four-cut decomposition, random even sets and
their star laws, the completion by a doubled spanning tree, and the bound
$C(H)\le\frac n{16}+\frac{11}{16}$ on the expected number of nonempty components of a
uniform even set of an atom of order $n$, together with its extension to quotients
of atoms. Section~\ref{sec:ten-sevenths} proves Theorem~\ref{thm:intro-main}, the
star-parameter curve, and the results on $C_7^2$ and apex-over-bipartite atoms.
Section~\ref{sec:bipartite} proves Theorem~\ref{thm:intro-bipartite}
(Theorems~\ref{thm:bipartite} and~\ref{thm:long-circuits}), extends it to atoms with
few joins (Proposition~\ref{prop:sparse-joins}), and proves
Theorem~\ref{thm:intro-floor} (Theorem~\ref{thm:symmetric-floor}).
Section~\ref{sec:uniform-excess} proves Theorem~\ref{thm:intro-uniform}
(Theorems~\ref{thm:reduced-uniform} and~\ref{thm:flat-uniform}) and
Theorem~\ref{thm:intro-flat} (Theorem~\ref{thm:flat-cubic}).
Section~\ref{sec:atom-tests} proves Theorem~\ref{thm:intro-tests}
(Theorem~\ref{thm:atom-tests}, together with Section~\ref{sec:further-tests}) and
Theorem~\ref{thm:intro-matching} (Theorem~\ref{thm:matching-conditional}) and lists open
questions. Section~\ref{sec:plane-couplings} proves Theorem~\ref{thm:intro-planar}
(Theorem~\ref{thm:plane-improved}). Section~\ref{sec:further-tests} treats the
nonplanar classes and order $20$.
Appendix~\ref{sec:technical-appendix} collects certificates and auxiliary
estimates, Appendix~\ref{sec:weighted-rank} proves Theorem~\ref{thm:intro-global}
(Theorem~\ref{thm:global-improved}), and Appendix~\ref{sec:small-orders} treats atoms of
even order at most $18$ and odd order at most $13$.

\subsection{Use of AI systems and verification}\label{subsec:intro-ai}

James Kurz chose the problem and its subgoals, directed and coordinated the work,
and decided which results to present. Under the author's direction, AI systems
developed most of the mathematical arguments and drafted the text. AI systems are not
authors, and the author takes full responsibility for the content. No human referee
has read the manuscript.

Models from three families were used: OpenAI, Anthropic (Claude) and Google (Gemini).
Table~\ref{tab:provenance} records which family produced each main argument and which
families other than that one read its proof. A reading by a model of the same family is
not counted. In Theorem~\ref{thm:intro-main} the law on $C_7^2$, and in
Theorem~\ref{thm:intro-uniform} the bound $\frac3{32}$, are due to Anthropic models and
the rest to OpenAI models. For the finite check at order $20$, the Anthropic model wrote
and ran a second program.

\begin{table}[htbp]
\centering
\caption{Origin and checking of the main results.}\label{tab:provenance}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Result & Produced by & Read by other families \\
\midrule
Theorem~\ref{thm:intro-main} & OpenAI, Anthropic & Anthropic, Google \\
Theorems~\ref{thm:intro-bipartite} and~\ref{thm:intro-floor} & OpenAI & one family \\
Theorem~\ref{thm:intro-uniform} & OpenAI, Anthropic & Anthropic, Google \\
Theorem~\ref{thm:intro-tests}(a), (d), and the last statement & OpenAI & Anthropic \\
Theorem~\ref{thm:intro-tests}(b), (c) & OpenAI & at least one family \\
Theorem~\ref{thm:intro-tests}(e) & Anthropic & Google \\
Theorem~\ref{thm:intro-tests}(f), even $\le18$ and odd $\le11$ & OpenAI & Anthropic, Google \\
Theorem~\ref{thm:intro-tests}(f), odd order $13$ (hand proof) & Anthropic & none (exhaustively checked) \\
Theorem~\ref{thm:intro-tests}(f), order $20$, hand reduction & OpenAI, Anthropic & Google \\
Theorem~\ref{thm:intro-tests}(f), order $20$, finite check & Google & Anthropic \\
Theorem~\ref{thm:intro-planar}, estimates & OpenAI & Anthropic, Google \\
Theorem~\ref{thm:intro-planar}, cut law from~\cite{Edm65} & Anthropic & Google \\
Theorem~\ref{thm:intro-matching} & OpenAI & at least one family \\
Theorem~\ref{thm:intro-flat} & OpenAI & Anthropic, Google \\
Theorem~\ref{thm:intro-global} & OpenAI & Anthropic \\
\bottomrule
\end{tabular}
\end{table}

Several results were read by only one other family, as the table shows. Three entries
need further comment. The hand proof for odd order $13$ in
Appendix~\ref{sec:small-orders} has not yet been read by another model family, though an
independent Google program verified the conclusion across all $9{,}722$ atoms of order
$13$ at every vertex. Theorem~\ref{thm:intro-global} has been read by one other family,
whereas the weaker bound $\frac{1041}{719}$ of the first version had been read by models
from all three families. The order $20$ case of Theorem~\ref{thm:intro-tests}(f) rests in
part on computer programs, as explained after that theorem.

Some smaller contributions are not in the table. An Anthropic model found the value
$\zeta_{\max}(C_7^2)=\frac{32}{49}$, the law on the second atom of order seven, the
connection with the matching conjecture of~\cite{Kur26Cubic}, and
Proposition~\ref{prop:sparse-joins}, and wrote the short arguments for line graphs,
squares of cycles and the examples in Proposition~\ref{prop:apex-examples}. Those short
arguments have been checked only within one family. The parity bound of
Theorem~\ref{thm:apex} was found independently by OpenAI and Google models, and the
range $\frac{13}{21}\le\zeta\le\frac23$ in Theorem~\ref{thm:curve} independently by
Anthropic and Google models. Many of the readings were made on longer working
manuscripts, from which the text here was condensed. An OpenAI model wrote the text of
Section~\ref{sec:plane-couplings}, Section~\ref{sec:further-tests} and
Appendix~\ref{sec:weighted-rank} in this version, and an Anthropic model wrote this
introduction and the odd order-$13$ proof in Appendix~\ref{sec:small-orders}.

An accompanying Lean~4 library in the directory \texttt{lean/} (Lean~4.37.0 with
Mathlib~\texttt{v4.37.0}, $6{,}910$ lines across eight modules plus root and audit files,
$160$ audited theorems in \texttt{Audit.lean}, standard axioms only, zero \texttt{sorry})
verifies selected components across all main sections. The six modules from version~1
cover the parity identity and the bound of Theorem~\ref{thm:apex}, the rational coupling
curves and star-law identities, the one-star correction of Lemma~\ref{lem:one-star} and
split-cut estimates for planar atoms, the finite counts and closed forms in
\eqref{eq:square-chain-exact}, and conditional arithmetic and tree-selection components
for Theorems~\ref{thm:intro-bipartite} and~\ref{thm:intro-flat}. Two new modules for
version~2 cover: (i) \texttt{PlanarEightySevenSixtyFirsts}, formalizing the plane star
law, the triangle-cut uniqueness and $36$-outcome diamond-edge law of $Z_E$, heavy charge
and merger bounds, the $\lambda=\frac{27}{61}$ assembly to $\frac{87}{61}=\frac{10}7-\frac1{427}$,
and the $T_p$ ceilings ($\frac{17}{12}$, $\frac{612}{431}$, $\frac{64}{45}$); and
(ii) \texttt{GlobalCornerTransferAndOrder20}, formalizing the local quadratic
corner-transfer inequality \eqref{eq:corner-quadratic}, all six rows of
\eqref{eq:corner-table}, the $\frac{677}{468}$ mixture combination, the fixed-flow
$\frac{35}{24}$ dilution floor, the order-$20$ block arithmetic and $88=62+26$ census,
and an exhaustive kernel-checked verification of the eight covered shapes of
Theorem~\ref{thm:near-bipartite-four}. None of the end-to-end tour theorems, graph
discharging proofs, Guenin's theorem, small-order matching inductions, or finite
order-$20$ checks is formalized in Lean.

Apart from order $20$ in Theorem~\ref{thm:intro-tests}(f), no proof uses a computation.
The computed values for the graphs in Theorem~\ref{thm:intro-uniform}(b), the sharpness
observation after Theorem~\ref{thm:apex}, the exhaustive odd-order-$13$ check noted in
Appendix~\ref{sec:small-orders}, the cut-polytope linear-programming computations in
Section~\ref{subsec:questions}, and the search over small atoms mentioned in
Section~\ref{subsec:matching-reduction} are labelled as computational and are not used.

\section{Preliminaries and the four-cut decomposition}\label{sec:prelim}

Graphs are finite. Parallel edges are allowed and carry distinct
\emph{labels}; loops are not allowed, and loops created by a contraction are
discarded. For a set $X$ of vertices, $\delta(X)$ is the set of labels with
exactly one end in $X$ and $d(X)=|\delta(X)|$. A cut $\delta(X)$ is
\emph{proper} if both $X$ and its complement contain at least two vertices.
A partition $P$ of the vertex set is \emph{connected} if every part induces a
connected subgraph. We write $G/P$ for the graph obtained by contracting the
parts and $\delta P$ for its edge set, the set of labels joining different
parts.

\subsection{Half-integral points and quartic multigraphs}\label{subsec:quartic-support}

Let $\mathrm{SEP}(n)$ be the subtour polytope on a vertex set $V$ of size
$n\ge3$: the vectors $x\ge0$ on the edges of the complete graph with
$x(\delta(v))=2$ for every vertex and $x(\delta(S))\ge2$ for every nonempty
proper subset $S$. A point is \emph{half-integral} if $2x$ is integral. Since
$x(\delta(\{u,v\}))\ge2$ forces $x_{uv}\le1$, the coordinates are $0$,
$\tfrac12$ and $1$.

\begin{lemma}\label{lem:support}
Let $x\in\mathrm{SEP}(n)$ be half-integral and let $H=H(x)$ be the multigraph
on $V$ with $2x_e$ labels between the ends of each edge $e$. Then $H$ is
loopless, $4$-regular and $4$-edge-connected, and every cut of $H$ has even
size.
\end{lemma}

\begin{proof}
Every vertex has degree $2x(\delta(v))=4$ and every cut has size
$2x(\delta(S))\ge4$. Cuts of a graph with even degrees are even.
\end{proof}

A \emph{tour} of a multigraph $G$ is a connected spanning multiset $W$ of its
labels in which every vertex has even degree; $W_\ell$ denotes the
multiplicity of the label $\ell$. We shall construct random tours of $H$ with
small expected multiplicity on every label. The following standard reduction
turns such loads into tours of the complete graph.

\begin{lemma}\label{lem:loads-to-gap}
Let $x$ and $H$ be as in Lemma~\ref{lem:support}, and let $W$ be a random tour of
$H$ with $\mathbb{E}W_\ell\le\rho/2$ for every label $\ell$. Adding the
multiplicities of the labels of each edge gives a random tour $W'$ of the
complete graph, supported on the support of $x$, with
$\mathbb{E}W'_e\le\rho\,x_e$ for every edge $e$. For every metric cost $c$ some
Hamiltonian cycle costs at most $\rho\,c\cdot x$.
\end{lemma}

\begin{proof}
The first assertion is immediate since $e$ carries $2x_e$ labels. Some
outcome of $W'$ costs at most $\mathbb{E}\,c\cdot W'\le\rho\,c\cdot x$. It is
connected and even, so it has an Euler circuit, and shortcutting the circuit to
first visits does not increase the cost because $c$ is a metric.
\end{proof}

Accordingly we call $\rho$ the \emph{ratio} of a random tour with
$\mathbb{E}W_\ell\le\rho/2$ on every label. The lemma requires no optimality
of $x$: the bound concerns the integrality gap at every half-integral point.

\subsection{Atoms and the four-cut decomposition}\label{subsec:decomposition}

\begin{definition}\label{def:atom}
An \emph{atom} is a simple $4$-regular graph with at least five vertices in
which every proper cut has at least six edges.
\end{definition}

All cuts of a $4$-regular graph are even, so a simple connected $4$-regular graph
is an atom exactly when it is $4$-edge-connected and has no proper cut of size
four. An atom remains connected after deleting any two vertices: a singleton
component is excluded by simplicity, and two components with at least two
vertices each would need twelve of the eight edge ends leaving the deleted pair.

Let $G$ be a loopless $4$-regular $4$-edge-connected multigraph and let
$\delta(X)$ be a proper cut of size four. \emph{Splitting} $G$ at $\delta(X)$
produces the two graphs
\[
 G_1=G/\overline X,\qquad G_2=G/X,
\]
obtained by contracting the complement $\overline X$ of $X$ to a single vertex
$\bar x$, respectively $X$ to a single vertex $x$. The four labels of
$\delta(X)$ belong to both graphs: in $G_1$ they are the labels at $\bar x$, in
$G_2$ the labels at $x$.

\begin{lemma}\label{lem:split}
Both graphs $G_1$ and $G_2$ are loopless, $4$-regular and
$4$-edge-connected, and each has fewer vertices than $G$ and at least three.
\end{lemma}

\begin{proof}
The new vertex has degree $d(X)=4$, and other degrees are unchanged. A cut of
$G_1$ becomes a cut of $G$ of the same size when $\bar x$ is replaced by
$\overline X$, so it has at least four labels. Since $|X|,|\overline X|\ge2$,
the orders are $|X|+1<|V(G)|$ and at least three.
\end{proof}

\begin{lemma}\label{lem:terminal}
Let $G$ be a loopless $4$-regular $4$-edge-connected multigraph with at least
three vertices and without proper cuts of size four. Then either $G$ has three
vertices and is a \emph{doubled triangle}, with two parallel labels between
each pair of vertices, or $G$ is an atom.
\end{lemma}

\begin{proof}
On three vertices let $m_{ab},m_{bc},m_{ca}$ be the multiplicities. The degree
equations $m_{ab}+m_{ac}=m_{ab}+m_{bc}=m_{ac}+m_{bc}=4$ give $m=2$ throughout.
Let $G$ have at least four vertices. Two parallel labels between $u$ and $v$
would give $d(\{u,v\})\le8-4=4$ with at least two vertices on the other side,
a proper cut of size at most four. So $G$ is simple. A simple $4$-regular
graph has at least five vertices, and its proper cuts are even and larger than
four.
\end{proof}

Starting from $H=H(x)$ and splitting repeatedly until no piece has a proper cut
of size four, we obtain by Lemmas~\ref{lem:split} and~\ref{lem:terminal} a
finite set of \emph{terminal pieces}, each a doubled triangle or an atom. We
call the atoms among them the \emph{atoms of the decomposition}. The
decomposition is in general not unique, because four-edge cuts can cross; all
statements below refer to one fixed decomposition and hold for every choice.

The splitting can be read backwards. A \emph{join} of two loopless
$4$-regular graphs at vertices $u$ of the first and $w$ of the second deletes
$u$ and $w$, matches the four labels at $u$ bijectively with the four labels at
$w$, and concatenates matched labels into single labels. The graph $G$ above is
the join of $G_1$ at $\bar x$ and $G_2$ at $x$, where each label of
$\delta(X)$ is matched with itself. Recording the joins gives a tree whose
nodes are the terminal pieces. When a piece is split, each of its old join
vertices survives in exactly one daughter, so distinct joins at a piece use
distinct vertices. Figure~\ref{fig:4cut-decomposition} shows an example.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[
  x=.079\linewidth,y=.92cm,line cap=round,line join=round,font=\small,
  edge/.style={draw=black!72,line width=.65pt},
  neck/.style={draw=teal!68!black,line width=1.25pt},
  cut/.style={draw=black!58,dash pattern=on 3pt off 2pt,line width=.65pt},
  capv/.style={draw=black,fill=white,circle,inner sep=0pt,minimum size=5.8pt,line width=.85pt}]

  % --- Panel (a): Spliced multigraph H with two nontrivial 4-cuts ---
  \node at (0,3.52) {(a)\enspace Spliced half-integral multigraph $H$ with nontrivial $4$-cuts};

  % Subtle shading for parent atom, necklace bead region, and child atom
  \fill[black!4,rounded corners=5pt] (-5.35,-.28) rectangle (-2.38,2.52);
  \fill[teal!6,rounded corners=5pt] (-1.62,-.12) rectangle (1.62,2.46);
  \fill[black!4,rounded corners=5pt] (2.38,-.28) rectangle (5.35,2.52);

  % Dashed 4-cuts
  \draw[cut] (-2.00,-.42)--(-2.00,2.58);
  \draw[cut] (2.00,-.42)--(2.00,2.58);
  \node[above=2pt,font=\footnotesize] at (-2.00,2.58) {$\delta(S_1)$};
  \node[above=2pt,font=\footnotesize] at (2.00,2.58) {$\delta(S_2)$};

  % Parent atom interior (K_5 minus join cap: K_4 on p1..p4)
  \coordinate (p1) at (-4.75,1.82);
  \coordinate (p2) at (-4.75,0.42);
  \coordinate (p3) at (-2.95,1.95);
  \coordinate (p4) at (-2.95,0.29);
  \draw[edge] (p1)--(p2)--(p4)--(p3)--(p1) (p1)--(p4);
  \draw[edge,preaction={draw=black!4,line width=3pt}] (p2)--(p3);

  % Necklace real bead b and the three bundles (B_1, B_2, B_3)
  \coordinate (b) at (0,1.95);
  % Bundle B_1: pair from p3 (top) and p1 (via crossing) into b? Keep clean:
  % Each of p1,p2,p3,p4 has 1 exit edge into the 4-cut (so deg = 3+1 = 4 each!)
  % p1, p3 -> b (2 edges forming bundle B_1); p2, p4 -> child (2 edges forming bundle B_3)
  \coordinate (q1) at (2.95,1.95);
  \coordinate (q2) at (2.95,0.29);
  \coordinate (q3) at (4.75,1.82);
  \coordinate (q4) at (4.75,0.42);

  % Child atom interior (K_5 minus join cap: K_4 on q1..q4)
  \draw[edge] (q1)--(q2)--(q4)--(q3)--(q1) (q1)--(q4);
  \draw[edge,preaction={draw=black!4,line width=3pt}] (q2)--(q3);

  % Bundle B_1 (parent to bead b)
  \draw[neck] (p1) .. controls (-3.85,2.42) and (-1.20,2.38) .. (b);
  \draw[neck] (p3) .. controls (-1.85,1.95) and (-0.95,1.82) .. (b);
  % Bundle B_2 (bead b to child)
  \draw[neck] (b) .. controls (1.20,2.38) and (3.85,2.42) .. (q3);
  \draw[neck] (b) .. controls (0.95,1.82) and (1.85,1.95) .. (q1);
  % Bundle B_3 (direct pair across necklace from parent to child)
  \draw[neck] (p4)--(q2);
  \draw[neck] (p2) .. controls (-3.50,-0.10) and (3.50,-0.10) .. (q4);

  % Vertices in Panel (a)
  \foreach \v in {p1,p2,p3,p4,q1,q2,q3,q4,b} \fill (\v) circle (2pt);
  \node[below=3pt] at (b) {$b$};
  \node[font=\footnotesize,text=teal!68!black] at (-1.05,1.42) {$B_1$};
  \node[font=\footnotesize,text=teal!68!black] at (1.05,1.42) {$B_2$};
  \node[font=\footnotesize,text=teal!68!black] at (0,0.52) {$B_3$};

  \node[font=\footnotesize] at (-3.88,-0.56) {parent shore};
  \node[font=\footnotesize] at (0,-0.56) {$3$-bundle necklace};
  \node[font=\footnotesize] at (3.88,-0.56) {child shore};

  % Horizontal separator between panels
  \draw[black!25] (-5.55,-1.05)--(5.55,-1.05);

  % --- Panel (b): four-cut decomposition tree ---
  \node at (0,-1.52) {(b)\enspace The four-cut decomposition tree};

  % Left piece: Parent quartic atom (K_5 with open join cap u_1)
  \begin{scope}[shift={(-3.95,-3.35)}]
    \coordinate (a1) at (-1.25,0.68);
    \coordinate (a2) at (-1.25,-0.68);
    \coordinate (a3) at (-0.10,0.92);
    \coordinate (a4) at (-0.10,-0.92);
    \coordinate (u1) at (1.05,0);
    \draw[edge] (a1)--(a2)--(a4)--(a3)--(a1) (a1)--(a4);
    \draw[edge,preaction={draw=white,line width=2.8pt}] (a2)--(a3);
    \draw[edge] (a1) .. controls (-0.30,1.28) and (0.65,0.78) .. (u1);
    \draw[edge] (a3)--(u1) (a4)--(u1);
    \draw[edge] (a2) .. controls (-0.30,-1.28) and (0.65,-0.78) .. (u1);
    \foreach \v in {a1,a2,a3,a4} \fill (\v) circle (2pt);
    \node[capv] at (u1) {};
    \node[above right=1pt] at (u1) {$u$};
    \node[font=\footnotesize] at (-0.15,-1.58) {parent atom ($K_5$)};
  \end{scope}

  % Tree edge 1
  \draw[black!55,dash pattern=on 2pt off 1.8pt,line width=.7pt] (-2.62,-3.35)--(-1.58,-3.35);
  \node[above,font=\scriptsize] at (-2.10,-3.30) {join};

  % Middle piece: Doubled-edge necklace (2C_3)
  \begin{scope}[shift={(0,-3.35)}]
    \coordinate (w1) at (-1.18,-0.32);
    \coordinate (w2) at (0,0.95);
    \coordinate (w3) at (1.18,-0.32);
    % Parallel bundles
    \draw[neck] (w1) to[bend left=18] (w2);
    \draw[neck] (w1) to[bend right=18] (w2);
    \draw[neck] (w2) to[bend left=18] (w3);
    \draw[neck] (w2) to[bend right=18] (w3);
    \draw[neck] (w1) to[bend left=16] (w3);
    \draw[neck] (w1) to[bend right=16] (w3);
    \fill (w2) circle (2.1pt);
    \node[above=3pt] at (w2) {$b$};
    \node[capv] at (w1) {};
    \node[below left=1pt] at (w1) {$w_1$};
    \node[capv] at (w3) {};
    \node[below right=1pt] at (w3) {$w_2$};
    \node[font=\footnotesize] at (0,-1.58) {doubled necklace ($2C_3$)};
  \end{scope}

  % Tree edge 2
  \draw[black!55,dash pattern=on 2pt off 1.8pt,line width=.7pt] (1.58,-3.35)--(2.62,-3.35);
  \node[above,font=\scriptsize] at (2.10,-3.30) {join};

  % Right piece: Child quartic atom (K_5 with open root cap r)
  \begin{scope}[shift={(3.95,-3.35)}]
    \coordinate (r) at (-1.05,0);
    \coordinate (c1) at (0.10,0.92);
    \coordinate (c2) at (0.10,-0.92);
    \coordinate (c3) at (1.25,0.68);
    \coordinate (c4) at (1.25,-0.68);
    \draw[edge] (c1)--(c2)--(c4)--(c3)--(c1) (c1)--(c4);
    \draw[edge,preaction={draw=white,line width=2.8pt}] (c2)--(c3);
    \draw[edge] (r)--(c1) (r)--(c2);
    \draw[edge] (r) .. controls (-0.65,0.78) and (0.30,1.28) .. (c3);
    \draw[edge] (r) .. controls (-0.65,-0.78) and (0.30,-1.28) .. (c4);
    \foreach \v in {c1,c2,c3,c4} \fill (\v) circle (2pt);
    \node[capv] at (r) {};
    \node[above left=1pt] at (r) {$r$};
    \node[font=\footnotesize] at (0.15,-1.58) {child atom ($K_5$)};
  \end{scope}
\end{tikzpicture}
\caption{A four-cut decomposition of a $4$-regular $4$-edge-connected multigraph.
In (a), the dashed $4$-cuts $\delta(S_1)$ and $\delta(S_2)$ isolate a three-bundle necklace
$\{B_1,B_2,B_3\}$ (teal) containing one real bead vertex $b$ between two quartic shores.
In (b), contracting each complementary shore to an open join vertex decomposes $H$ into
a tree of atoms and doubled cycles; at each child atom, the vertex $r$ facing the parent
is the root for the recursive star-law coupling.}
\label{fig:4cut-decomposition}
\end{figure}

\begin{definition}\label{def:doubled-cycle}
A \emph{doubled cycle} of length $h\ge3$ is a cycle of length $h$ with every
edge replaced by two parallel labels, called a \emph{link}. At a vertex of a
doubled cycle the \emph{natural pairing} groups the four labels into the two
links at that vertex.
\end{definition}

A doubled triangle is a doubled cycle of length three. If two doubled cycles
are joined at vertices $u$ and $w$ and the join maps the natural pairing at
$u$ to the natural pairing at $w$, the result is a doubled cycle whose length is
the sum of the two lengths minus two. Combining pieces in this way as long as
possible gives a \emph{reduced decomposition}: its pieces are atoms and doubled
cycles, and at every join of two doubled cycles the two natural pairings
disagree. Such joins are called \emph{transverse}. Section~\ref{sec:ten-sevenths}
works with doubled triangles; Sections~\ref{sec:bipartite}
and~\ref{sec:uniform-excess} use the reduced form and the necklaces defined
next.

\begin{definition}\label{def:bundle}
A \emph{bundle} of $H$ is a set of two distinct labels. Two bundles are
\emph{equivalent} if their symmetric difference is a cut, the empty cut
included. A \emph{necklace} is an equivalence class containing at least three
bundles. A connected partition $P$ of $V(H)$ is \emph{reduced} if no bundle
of a necklace has both its labels between the same two distinct parts of $P$.
\end{definition}

Distinct equivalent bundles are disjoint, since $H$ has no cut of size two. The
links of a doubled-cycle piece of length $h\ge3$ in a reduced decomposition are
$h$ equivalent bundles of $H$: removing two links splits the cycle into two
arcs, and the vertices of $H$ represented by one arc together with the
subtrees of pieces hanging from it form a shore whose cut consists of exactly
those four labels.

\subsection{Even sets and the uniform law}\label{subsec:even-sets}

An edge set $A$ of $G$ is \emph{even} if every vertex has even degree in
$(V,A)$. The even sets form the binary cycle space $\mathcal{C}(G)$, a vector
space over the field with two elements under symmetric difference. We write
$U$ for a uniformly random element of $\mathcal{C}(G)$. More generally, for a set
$T$ of vertices of even size, a \emph{$T$-join} is an edge set whose vertices
of odd degree are exactly those of $T$.

\begin{lemma}[Parity routing]\label{lem:routing}
Let $G$ be connected, let $S$ be a spanning tree and let $|T|$ be even. For every
$Z\subseteq E\setminus S$ there is exactly one $T$-join $A$ with
$A\setminus S=Z$. In particular $|\mathcal{C}(G)|=2^{|E|-|V|+1}$.
\end{lemma}

\begin{proof}
We need $Y\subseteq S$ whose odd vertices form the symmetric difference of $T$
and the odd vertices of $Z$, a set of even size. At a leaf of $S$ the
requirement decides whether the leaf edge is in $Y$. Delete the leaf, correct
the requirement at its neighbour and continue. The last vertex imposes no
condition, by parity.
\end{proof}

\begin{lemma}[Projection]\label{lem:projection}
Let $G$ be connected and let $P$ be a connected partition. Then $U\cap\delta P$
is a uniformly random element of $\mathcal{C}(G/P)$. Moreover, if $F$ is a set of
labels such that $G-F$ is connected, then $U\cap F$ is uniformly distributed
on all subsets of $F$.
\end{lemma}

\begin{proof}
Summing degrees over a part shows that $U\cap\delta P$ is even in $G/P$.
Conversely, fix an even set $B$ of $G/P$. Its completions to an even set of $G$
are chosen independently inside the parts, and in a part $X$ one needs a
$T_X$-join of $G[X]$ for a set $T_X$ of even size determined by $B$. By
Lemma~\ref{lem:routing} their number does not depend on $B$. For the second
statement prescribe $U\cap F$ arbitrarily; the resulting parity demands on the
connected graph $G-F$ have even total and are met by the same number of
completions.
\end{proof}

\begin{lemma}[Local laws]\label{lem:local}
Let $G$ be connected.
\begin{enumerate}
\item[(a)] Every label that is not a bridge lies in $U$ with probability
$\tfrac12$.
\item[(b)] Let $v$ be a vertex of degree $d$ whose deletion leaves $j$
components. Then $U\cap\delta(v)$ is uniform among the subsets of
$\delta(v)$ that meet the labels to each component in an even number. In
particular $v$ is isolated in $(V,U)$ with probability $2^{j-d}$.
\item[(c)] If $G$ is $4$-edge-connected, then $j\le\lfloor d/4\rfloor$ in
\textup{(b)}. If $G$ is moreover $4$-regular, then $U\cap\delta(v)$ is uniform
on the eight even subsets of $\delta(v)$, for every vertex $v$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), adding a circuit through the label is a measure-preserving involution
that changes its status. For (b), contract $v$ and each component of $G-v$ and
apply Lemma~\ref{lem:projection}; the quotient is a star of $j$ bundles, and its
even sets are those meeting each bundle evenly. In (c) each component of
$G-v$ receives at least four labels from $v$.
\end{proof}

For an edge set $A$ and a connected partition $P$, let $\kappa(P,A)$ denote the
number of components of the graph with vertex set $P$ and edge set
$A\cap\delta P$, isolated vertices included. For the partition into single
vertices we write $\kappa(A)$. Let $C(G)$ be the expected number of components
of $(V,U)$ that contain at least one edge; these components are called
\emph{nonempty}.

\begin{lemma}\label{lem:monotone}
If $P$ is a connected partition of $G$, then $C(G/P)\le C(G)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:projection} we may realize the uniform even set of $G/P$ as
$U\cap\delta P$. Each nonempty component of the projection contains an edge of
some nonempty component of $(V,U)$, and distinct components of the projection
receive distinct components of $(V,U)$ in this way.
\end{proof}

\subsection{Star laws}\label{subsec:star-laws}

Let $v$ be a vertex of degree four. The even subsets of $\delta(v)$ are the
empty set, the full set and the six pairs. The six pairs fall into three
\emph{pairings}, partitions of $\delta(v)$ into two pairs. We say that an even
set $A$ is in \emph{class $\pi$} at $v$ if $A\cap\delta(v)$ is a block of the
pairing $\pi$, and in \emph{class $0$} if $A\cap\delta(v)$ is empty or full.
Complementing $A$ in a $4$-regular graph preserves every class. A random even
set is \emph{complement-invariant} if it has the same law as its complement.

\begin{definition}\label{def:star-law}
For $\tfrac12\le z\le\tfrac23$, the \emph{symmetric star law} $S(z)$ assigns
probability $z/4$ to each of the six pairs and probability
$o(z)=\tfrac12-\tfrac34z$ to each of the empty and the full set. A random
even set has star law $S(z)$ at $v$ if $A\cap\delta(v)$ has law $S(z)$.
\end{definition}

Under $S(z)$ every label at $v$ is selected with probability
$3\cdot\frac z4+o(z)=\frac12$, and for every pairing $\pi$ the two blocks of $\pi$
contain an odd number of selected labels with probability $z$. Mixtures of
star laws are linear: a mixture with weights $w_i$ of laws with star laws
$S(z_i)$ has star law $S(\sum_iw_iz_i)$. By Lemma~\ref{lem:local}(c) the
uniform even set of a $4$-regular $4$-edge-connected graph has star law
$S(\tfrac12)$ at every vertex.

A \emph{$2$-factor} is a spanning $2$-regular set of labels. A random
$2$-factor $F$ is a \emph{pair-uniform factor law} if each of the six pairs at
each vertex equals $F\cap\delta(v)$ with probability $\tfrac16$. In a
$4$-regular graph the complement of a $2$-factor is a $2$-factor, and pairs
complementary at a vertex lie in the same pairing. Hence replacing $F$ by its
complement with probability $\tfrac12$, independently, preserves pair-uniformity
and gives a complement-invariant even set with star law $S(\tfrac23)$.
Conversely an even set with star law $S(\tfrac23)$ is almost surely a
$2$-factor, since $o(\tfrac23)=0$. Throughout, pair-uniform factor laws are
taken in this complement-invariant form.

\begin{lemma}\label{lem:triangle}
Let $Y$ be a complement-invariant random even set of a $4$-regular graph with
star law $S(\zeta)$ at the three vertices of a triangle with labels
$\ell_1,\ell_2,\ell_3$. Then all three labels belong to $Y$ with probability
$o(\zeta)=\tfrac12-\tfrac34\zeta$.
\end{lemma}

\begin{proof}
At a corner the two triangle labels have equal status when $Y$ meets the star
there in the pair they form, in the complementary pair, or in the empty or full
set. This has probability $\frac\zeta2+2o(\zeta)=1-\zeta$. The number of
corners with equal status is $1$ or $3$, because the number of corners with
unequal status is even. Its mean is $3(1-\zeta)=1+2\Pr(\text{all equal})$, so all
three labels have the same status with probability $1-\tfrac32\zeta=2o(\zeta)$.
By complement invariance half of this mass has all three labels present.
\end{proof}

\subsection{Doubled completion}\label{subsec:completion}

Let $G'$ be a connected graph and $A$ a random subset of its labels. Given
$A$, contract the components of $(V(G'),A)$ and choose a spanning tree $D$ of
the contracted graph. Then $A\cup D$ is connected and spanning, and
$\mathbf{1}_A+2\cdot\mathbf{1}_D$ has the same odd vertices as $A$.

\begin{lemma}[Budget identity]\label{lem:budget}
Let $c\ge0$ be prices on the labels of $G'$, and let $D=D(A,c)$ be the tree
chosen by Kruskal's algorithm~\cite{Kru56} on the contracted graph. For $t\ge0$ let $P_t$
be the partition of $V(G')$ into the components of the labels of price at most
$t$. Then
\[
 c(D)=\int_0^\infty\bigl(\kappa(P_t,A)-1\bigr)\,dt .
\]
\end{lemma}

\begin{proof}
After the labels of price at most $t$ have been examined, the current components
are those of $A$ together with these labels, and there are $\kappa(P_t,A)$ of
them. Kruskal's algorithm still has to add $\kappa(P_t,A)-1$ labels, each of
price larger than $t$. Integrate over $t$.
\end{proof}

\begin{proposition}[Completion]\label{prop:completion}
Let $A$ be a random subset of the labels of a connected graph $G'$ and let
$\beta\ge0$. Suppose that
\begin{equation}\label{eq:completion-test}
 \mathbb{E}\bigl(\kappa(P,A)-1\bigr)\le\beta\,|\delta P|
\end{equation}
for every connected partition $P$ of $V(G')$. Then:
\begin{enumerate}
\item[(a)] for every price vector $c\ge0$, $\mathbb{E}\,c(D(A,c))\le\beta\sum_\ell c_\ell$;
\item[(b)] there is a coupling of $A$ with a random set $D$ that is always a
spanning tree of the graph obtained from $G'$ by contracting the components of
$A$, such that $\Pr(\ell\in D)\le\beta$ for every label $\ell$.
\end{enumerate}
\end{proposition}

\begin{proof}
For (a), every label of $\delta P_t$ has price larger than $t$, so
Lemma~\ref{lem:budget} and \eqref{eq:completion-test} give
\[
 \mathbb{E}\,c(D)\le\int_0^\infty\beta\,|\delta P_t|\,dt
 \le\beta\int_0^\infty\bigl|\{\ell:c_\ell>t\}\bigr|\,dt=\beta\sum_\ell c_\ell .
\]
For (b), assign to every value of $A$ a distribution on the spanning trees of
the corresponding contracted graph, and let $K\subseteq\mathbb{R}^{E(G')}$ be
the set of resulting vectors $(\Pr(\ell\in D))_\ell$. It is a weighted
Minkowski sum of finitely many polytopes, so $K+\mathbb{R}_{\ge0}^{E(G')}$ is closed
and convex. If $\beta\mathbf{1}$ were not in it, a separating vector $c$
would satisfy $\beta\sum_\ell c_\ell<c\cdot y$ for all $y$ in the set; the
orthant forces $c\ge0$, and taking for $D$ the Kruskal tree at prices $c$
contradicts (a).
\end{proof}

Part (a) is algorithmic once $A$ can be sampled, and part (b) gives one
distribution that serves all prices at once. For a fixed $A$ the
inequalities~\eqref{eq:completion-test} describe the dominant of a spanning
tree polytope~\cite{Edm71,Ful71}; the averaging is the argument of Carr and
Vempala~\cite{CV04}. For the analogous total-load test and the underlying
completion argument, see the proof of Proposition~2.6 of~\cite{Kur26Cubic}.

\subsection{The quartic uniform baseline}\label{subsec:baseline}

We now bound the number of nonempty components of a uniform even set of an
atom. The bound and its proof are those of~\cite[Section~4, especially Lemma~4.5]{Kur26Cubic};
we include them because all later estimates rest on them.

\begin{lemma}[Edge deletion]\label{lem:delete}
Let $G$ be a connected loopless multigraph and let $xy$ be a label without
parallel copies. Suppose that $R=G-\{x,y\}$ is nonempty and connected and that
$x$ and $y$ are incident with $a\ge1$ and $b\ge1$ labels other than $xy$. Then
\[
 C(G)\le C(G-xy)+2^{1-a-b}.
\]
\end{lemma}

\begin{proof}
Let $\Sigma$ be the space of sets $Z$ of labels other than $xy$ that have even
degree at every vertex of $R$. The labels of $Z$ between $\{x,y\}$ and $R$ are
even in number, so $x$ and $y$ have equal parity in $Z$, and
$U\mapsto U\setminus\{xy\}$ maps $\mathcal{C}(G)$ isomorphically onto $\Sigma$. The
subspace $\Sigma'=\mathcal{C}(G-xy)$ consists of the $Z\in\Sigma$ with even degree
at $x$; it has index two, because a path from $x$ to $y$ through $R$ lies in
$\Sigma\setminus\Sigma'$.

Let $K$ be the label set of a nonempty connected even subgraph of $R$. It is a
component of the random set exactly when $Z$ contains $K$ and no other label at
a vertex of $K$. The sets $Z\in\Sigma$ with this property form a coset
$K+\Sigma_K$, and those in $\Sigma'$ the coset $K+(\Sigma_K\cap\Sigma')$. Since
$|\Sigma_K|/|\Sigma_K\cap\Sigma'|=|\Sigma_K+\Sigma'|/|\Sigma'|\le|\Sigma|/|\Sigma'|$,
the event is at least as likely in $\Sigma'$ as in $\Sigma$. So the expected
number of nonempty components inside $R$ does not decrease on deleting $xy$.

Call the labels between $\{x,y\}$ and $R$ ports. If no port is chosen, no
nonempty component meets $\{x,y\}$. Otherwise there are one or two such
components, and two only if $x$ and $y$ lie in different components, which
forces $xy\notin U$ and $Z\in\Sigma'$. If $q$ is the probability of two such
components under $\Sigma'$, it is $q/2$ under $\Sigma$. By
Lemma~\ref{lem:projection}, applied to the connected parts $\{x,y\},V(R)$ in
$G$ and $\{x\},\{y\},V(R)$ in $G-xy$, no port is chosen with probability
$2^{1-a-b}$ in $G$ and $2^{2-a-b}$ in $G-xy$. The expected numbers of these
components are $1-2^{1-a-b}+q/2$ and $1-2^{2-a-b}+q$, and the first exceeds the
second by at most $2^{1-a-b}$.
\end{proof}

Suppressing a vertex of degree two with two distinct neighbours does not change
$C$, since both of its labels are selected together. In an atom $H$ the graph
$H-\{u,v\}$ is connected for every edge $uv$, so Lemma~\ref{lem:delete} with
$a=b=3$ gives
\begin{equation}\label{eq:delete33}
 C(H)\le C(H-uv)+\tfrac1{32}.
\end{equation}

A \emph{smoothing} at a vertex $v$ of an atom deletes $v$ and joins its four
neighbours by two disjoint new edges. There are three smoothings at $v$, and
one is \emph{admissible} if the result is an atom.

\begin{lemma}[Smoothing]\label{lem:twin}
Let $v$ be a vertex of an atom of order at least six. If no smoothing at $v$ is
admissible, then some neighbour of $v$ is adjacent to the other three
neighbours of $v$.
\end{lemma}

\begin{proof}
Let $R=H-v$ and call the neighbours of $v$ terminals. A smoothing that is not
admissible has a proper cut with at most four edges; indeed a parallel pair or a
disconnection would give such a cut. Let $Y$ be a shore, let $e_R(Y)$ be the
number of edges of $R$ leaving $Y$, and let $\tau$ be the number of terminals in
$Y$. In $H$ we have $e_R(Y)+\tau\ge6$ and $e_R(Y)+4-\tau\ge6$, and $e_R(Y)\le4$.
Hence $\tau=2$, $e_R(Y)=4$, no new edge crosses, and $Y$ contains both ends of one
new edge and neither end of the other.

Suppose that no smoothing is admissible. Fix a terminal $t_0$, take shores
$Y_1,Y_2,Y_3$ for the three smoothings with $t_0\notin Y_i$, and label each
vertex $z$ of $R$ by the vector in $\{0,1\}^3$ whose $i$th coordinate records
whether $z\in Y_i$. The terminals receive $000,011,101,110$. Counting each
edge of $R$ with the Hamming distance of its end labels gives
$e_R(Y_1)+e_R(Y_2)+e_R(Y_3)=12$. For an even label $\sigma$ the class
$X_\sigma$ contains exactly one terminal, so $d(X_\sigma)-1$ edges of $R$ leave
it, which is $3$ for a singleton and at least $5$ otherwise. Summing over the
four even labels, an edge between two even classes is counted twice and has
distance two, and an edge from an even class to an odd class is counted once
and has distance at least one. The sum is therefore at most $12$ and at least
$4\cdot3$. Equality forces each even class to be a single terminal, no edges
between different odd classes, and distance one on every edge between a terminal
and an odd class.

A nonempty odd class has neighbours only among the three terminals at distance
one, so it is not a single vertex and has $d\ge6$. The terminals send only
twelve edge ends into $R$, so at most two odd classes are nonempty. If none is,
$H$ has order five. If two are, say $X,X'$, then $d(X)=d(X')=6$, no edges join
terminals, and the terminal with no neighbour in $X$ sends its three edges in
$R$ to $X'$, so $d(X'\cup\{t\})=4$, a proper cut. Hence exactly one odd class
is nonempty, and the terminal with no neighbour in it is adjacent to the other
three terminals.
\end{proof}

\begin{lemma}\label{lem:exceptional}
Let $uv$ be an edge of an atom $H$ of order $n\ge6$ such that no smoothing at
$u$ or at $v$ is admissible. Then $u$ and $v$ have three common neighbours, no
two of them adjacent. Deleting $u$ and $v$ and joining these three vertices by
a triangle gives an atom $H'$ of order $n-2$, and
\[
 C(H-uv)\le C(H')+\tfrac1{16}.
\]
\end{lemma}

\begin{proof}
An atom of order at least six contains no $K_4$, since four mutually adjacent
vertices would have only four edges leaving them. By Lemma~\ref{lem:twin} there
are neighbours $u'$ of $u$ and $v'$ of $v$ with $N[u']=N[u]$ and $N[v']=N[v]$,
where $N[z]$ is $z$ together with its neighbours. If $u,u',v,v'$ were distinct
they would span a $K_4$; in every other case $N[u]=N[v]$. So $u,v$ have three
common neighbours $a_1,a_2,a_3$, pairwise nonadjacent since $H$ has no $K_4$.

Let $R=H-\{u,v,a_1,a_2,a_3\}$. Each $a_i$ has two \emph{ports}, edges to $R$.
Six edges leave $R$, so $R$ is nonempty, connected (each component would need
four exits) and not a single vertex. Thus $H'$ is simple, $4$-regular and of
order at least five. A proper cut of $H'$ keeping the triangle on one side lifts
to a cut of $H$ of the same size by putting $u,v$ on that side; a cut separating
$a_i$ from the other two crosses two triangle edges and lifts by putting $u,v$ with
the other two, so that $ua_i$ and $va_i$ cross instead. Hence $H'$ is an atom.

The graphs $H-uv$ and $H'$ share the graph $M$ formed by $R$, the vertices
$a_i$ and the ports, and differ in a gadget on $a_1,a_2,a_3$: the complete
bipartite graph $K_{2,3}$ with sides $\{u,v\}$ and $\{a_1,a_2,a_3\}$, or a triangle.
For a uniform even set of either graph, its trace $Z$ on $M$ is any subset with
even degrees on $R$, so $0$ or $2$ of the $a_i$ are odd in $Z$, and the rest is a
join in the gadget whose number of choices ($4$ and $2$) does not depend on $Z$.
So $Z$ has the same law in both graphs, the gadget part is uniform given $Z$, and
the chosen ports are uniform among the $32$ even subsets of the six ports.
Components inside $R$ depend on $Z$ only. Suppose the $a_i$ with chosen ports lie
in $k$ distinct components of $Z$. The expected numbers of nonempty components
meeting the gadget are as follows.
\begin{center}
\begin{tabular}{c|c|cc|c}
chosen ports at $a_1,a_2,a_3$ & subsets & triangle & $K_{2,3}$ & increase\\ \hline
$0,0,0$ & $1$  & $1/2$ & $3/4$ & $1/4$\rule{0pt}{2.6ex}\\
$2,0,0$ & $3$  & $1$ & $5/4$ & $1/4$\\
$1,1,0$ & $12$ & $1$ & $1$ & $0$\\
$2,2,0$ & $3$  & $(k+1)/2$ & $(3k+1)/4$ & $(k-1)/4\le1/4$\\
$2,1,1$ & $12$ & $(k+1)/2$ & $(k+1)/2$ & $0$\\
$2,2,2$ & $1$  & $(k+1)/2$ & $1,\ 3/2,\ 9/4$ for $k=1,2,3$ & $\le1/4$
\end{tabular}
\end{center}
With no odd $a_i$ the triangle offers $\varnothing$ and the whole triangle, and
$K_{2,3}$ offers $\varnothing$ and its three $4$-circuits. With two odd vertices
$a_i,a_j$ the triangle offers $a_ia_j$ and the path through the third vertex,
while $K_{2,3}$ offers two paths of length two and two of length four. In the
second row only the circuit through the two vertices without chosen ports adds a
component. In the fourth row only the circuit through the two vertices with
chosen ports can merge their components. In the last row a circuit of $K_{2,3}$
merges the components of two of the $a_i$, which reduces the count in two cases
out of three when $k=2$ and always when $k=3$. The mean increase is at most
$\frac1{32}(1+3+3+1)\cdot\frac14=\frac1{16}$.
\end{proof}

\begin{proposition}[Uniform baseline]\label{prop:baseline}
For every atom $H$ of order $n$ and every edge $e$ of $H$,
\[
 C(H-e)\le\frac n{16}+\frac{21}{32},\qquad C(H)\le\frac n{16}+\frac{11}{16}.
\]
\end{proposition}

\begin{proof}
The second bound follows from the first by~\eqref{eq:delete33}. We prove the
first by induction on $n$. For $n=5$, $H=K_5$; two vertex-disjoint nonempty even
sets would need six vertices, so every nonempty even set of $K_5-e$ is connected,
and $C(K_5-e)=1-2^{-5}=\frac{31}{32}$, which is the bound.

Let $n\ge6$ and $e=uv$. Suppose some smoothing at $u$ is admissible, joining
$v$ to the neighbour $x$ of $u$. Lemma~\ref{lem:delete} applied to the edge $ux$
of $H-uv$, with $a=2$ and $b=3$, gives $C(H-uv)\le C(H-uv-ux)+\frac1{16}$. In
$H-uv-ux$ the vertex $u$ has degree two with distinct neighbours, and
suppressing it gives the smoothed atom of order $n-1$ without its new edge $vx$.
By induction $C(H-uv)\le\frac{n-1}{16}+\frac{21}{32}+\frac1{16}$. An admissible
smoothing at $v$ is handled in the same way. If there is none at either end,
Lemma~\ref{lem:exceptional} and the second bound for $H'$ give
$C(H-uv)\le\frac{n-2}{16}+\frac{11}{16}+\frac1{16}=\frac n{16}+\frac{20}{32}$.
\end{proof}

\subsection{Quotients of atoms}\label{subsec:quotients}

Let $H$ be an atom and $P$ a connected partition of $V(H)$ with $p\ge3$ parts,
and put $J=H/P$ and $m=|E(J)|=|\delta P|$. A vertex of $J$ is \emph{light} if
its part is a single vertex of $H$ and \emph{heavy} otherwise; $l$ denotes the
number of lights. Lights have degree four. A heavy part $X$ has at least two
vertices and its complement contains at least two parts, so $d(X)\ge6$. Every
cut of $J$ is a cut of $H$; hence every cut of $J$ has at least four labels, and
every cut of size four has a shore consisting of one light. Two lights are
joined by at most one label, because $H$ is simple.

The next lemma expands each heavy vertex of degree $d$ into a tree of $d/2-1$
vertices of degree four. A cycle of $d/2$ vertices would also work but is one
vertex too large for the estimates of Section~\ref{sec:ten-sevenths}.

\begin{lemma}[Tree expansion]\label{lem:tree-expansion}
Let $G$ be an Eulerian loopless multigraph with at least four vertices in which
every cut has at least four labels and every cut with four labels has a shore
consisting of a single vertex of degree four. Let $v$ be a vertex of degree
$d\ge6$. Then $v$ can be replaced by two adjacent vertices $x$, of degree four,
and $y$, of degree $d-2$, distributing the labels at $v$ among them, so that the
new graph has the same properties.
\end{lemma}

\begin{proof}
Call the labels at $v$ ports and identify each with its end in $R=V\setminus\{v\}$.
We give three ports to $x$ and the other $d-3$ to $y$, and join $x$ to $y$. Parity
and looplessness are clear. A cut keeping $x$ and $y$ together is a cut of $G$
with the same shores, apart from $v$. A cut with shore $\{x\}$ or $\{y\}$ has size
$4$ or $d-2$ and a singleton shore. Every other cut has shores $\{x\}\cup S$ and
$\{y\}\cup(R\setminus S)$ with $\varnothing\ne S\subsetneq R$, both of size at
least two, and if $j$ of the three ports of $x$ end in $S$ its size is
\[
 d(S)+4-2j,
\]
where $d(S)$ is taken in $G$. It must be at least six. This holds automatically
for $j\le1$. For $j=2$ it fails exactly when $d(S)=4$; then $S$ is a single
vertex of degree four, because the other shore of $\delta(S)$ contains $v$ and
$R\setminus S$. For $j=3$ it fails exactly when $d(S)=6$, the case $d(S)=4$
being excluded as before. Hence the split is good if and only if
\begin{enumerate}
\item[(i)] $x$ receives at most one port at each neighbour of degree four, and
\item[(ii)] no set $S\subsetneq R$ with $d(S)=6$ receives all three ports of $x$.
\end{enumerate}
A neighbour $u$ of degree four joined to $v$ by $k$ labels gives
$d(\{u,v\})=4+d-2k\ge6$, so $k\le(d-2)/2$.

\emph{The case $d\ge8$.} Call a triple of ports \emph{admissible} if it
satisfies (i), and call it \emph{bad} if it violates (ii). Admissible pairs exist,
and every admissible pair extends to an admissible triple: a pair forbids at most
the other ports at the neighbours of degree four that it uses, at most $3+3<8$
ports in all when $d=8$, and at most $4+4<d$ when $d\ge10$. Suppose every
admissible triple is bad, and call a set $S\subsetneq R$ with $d(S)=6$
\emph{maximal} if it is inclusion-maximal among such sets. For any two sets
$A,B$ of vertices,
\[
 d(A)+d(B)=d(A\setminus B)+d(B\setminus A)+2\,e\bigl(A\cap B,\,V\setminus(A\cup B)\bigr).
\]
If $A\ne B$ are maximal and share at least two ports, then $v$ lies outside
$A\cup B$ and the last term is at least $4$, so $d(A\setminus B)=d(B\setminus
A)=4$. Both differences are nonempty, so they are single vertices of degree
four, and $A\cap B$ receives exactly two ports.

Fix an admissible pair. The maximal sets containing it cover all $d$ ports: a
permitted third port lies in a bad triple, and a forbidden one sits at a
neighbour already containing a port of the pair. No single set $S\subseteq R$
contains all ports, since then $d(S)\ge d>6$. So at least two maximal sets
contain the pair, and any two of them meet in exactly two ports. If some
neighbour $u$ carried two ports, then choosing one of them together with a
port elsewhere gives an admissible pair whose maximal sets all contain $u$, and
hence at least three common ports, a contradiction; if all ports sit at one
neighbour, every pair there is admissible and the same contradiction arises.
Thus the $d$ neighbours are distinct. Each maximal set $S$ containing the fixed
pair differs from another such set by one vertex of degree four, so it receives
at most three ports. Each of the $d-2$ remaining ports $p_i$, at the neighbour
$u_i$, lies in a maximal set $S_i$ that receives exactly the pair and $p_i$.
For $i\ne j$ the difference $S_i\setminus S_j$ is a single vertex containing the
end of $p_i$, so $S_i=X\cup\{u_i\}$ for one set $X$. The set $X$ contains the two
neighbours carrying the pair and misses $v$ and all $u_i$, so $b=d(X)\ge6$.
From $6=d(X\cup\{u_i\})=b+4-2e(X,u_i)$ we get $e(X,u_i)=(b-2)/2\ge2$ for each of
the $d-2\ge6$ indices, so the labels leaving $X$ other than the two ports
number at least $(d-2)(b-2)/2>b-2$, a contradiction.

\emph{The case $d=6$.} Here $y$ also has degree four, each neighbour of degree
four carries at most two ports, and we additionally require each such pair of
ports to be divided between $x$ and $y$ (otherwise the shore formed by $y$ or
$x$ and that neighbour would have only four edges). Extending these disjoint
pairs to three pairs of ports and choosing one port from each pair gives at least
four unordered splits into two triples satisfying (i) for both triples. Call
such a split bad if some $S\subsetneq R$ with $d(S)=6$ contains one of the
triples; say $S$ receives $i$ ports. Then $R\setminus S$ has
$d(R\setminus S)=12-2i\ge4$, so $i\le4$. If $i=4$, then $R\setminus S$ is a single
vertex of degree four whose two ports both lie in the opposite triple, which the
division requirement forbids. So $i=3$, $S$ receives exactly one triple, and
exactly $3$ edges of $G-v$ join $S$ to $R\setminus S$. In particular
$d(R\setminus S)=6$ and $R\setminus S$ receives exactly the other triple, so
either triple of a bad split can be taken as the one received. Given two
different bad splits, two triples from different splits share one or two ports,
and replacing one triple by its complement if necessary we obtain sets
$S_1,S_2$ of this kind whose triples share exactly one port. Then $S_1\setminus S_2$ and $S_2\setminus S_1$ receive two
ports each, both from one triple, so neither is a single vertex of degree four;
each has at least six edges in $G$ and at least four in $G-v$. But in $G-v$ the
identity above gives
$d_{G-v}(S_1\setminus S_2)+d_{G-v}(S_2\setminus S_1)\le d_{G-v}(S_1)+d_{G-v}(S_2)=6$,
a contradiction. So at most one split is bad, and a good split exists.
\end{proof}

\begin{corollary}\label{cor:uniform-quotient}
Let $H$ be an atom and $P$ a connected partition with $p\ge4$ parts, and let
$J=H/P$ have $l$ lights. Then
\[
 \mathbb{E}\bigl(\kappa(P,U)-1\bigr)\le-\frac5{16}+\frac3{16}\,l
 +\sum_{\text{heavy }v}u_{d_v},
 \qquad u_d=\frac{d/2-1}{16}+2^{\lfloor d/4\rfloor-d}.
\]
In particular $u_6=\frac5{32}$, and $u_d\le\frac{3d}{64}$ for all even $d\ge6$.
\end{corollary}

\begin{proof}
By the remarks before Lemma~\ref{lem:tree-expansion}, $J$ satisfies its
hypotheses. Apply the lemma repeatedly: a heavy vertex of degree $d$ becomes a
path-like tree of $(d-6)/2$ vertices from the splits at degrees $d,d-2,\dots,8$,
followed by the two vertices of the final split at degree six, that is, $d/2-1$
vertices of degree four. The resulting graph $J^*$ is $4$-regular, has at least
four vertices, and every cut with four labels has a singleton shore. A parallel
pair would give a proper cut with at most four labels, so $J^*$ is simple and
hence an atom, of order $n^*=l+\sum_{\text{heavy}}(d_v/2-1)$. Contracting the
trees gives $J$, so by Lemma~\ref{lem:monotone} and
Proposition~\ref{prop:baseline}, $C(J)\le n^*/16+11/16$. By
Lemma~\ref{lem:projection} the projection of $U$ is uniform on $\mathcal{C}(J)$, and
$\kappa(P,U)$ is the number of nonempty components plus the number of isolated
vertices of $J$. By Lemma~\ref{lem:local}, a light is isolated with probability
$\frac18$ and a heavy vertex of degree $d$ with probability at most
$2^{\lfloor d/4\rfloor-d}$. Adding these bounds and subtracting one gives the
claim. Finally $u_6=\frac2{16}+\frac1{32}$, and for $d\ge8$,
$u_d\le\frac{d-2}{32}+\frac1{64}\le\frac{3d}{64}$.
\end{proof}

\section{Pair-uniform atoms and the ten-sevenths bound}\label{sec:ten-sevenths}

This section proves Theorem~\ref{thm:intro-main}. The construction has three
layers. Inside an atom we mix the uniform even set with a pair-uniform factor
law in proportion $4:3$. The mixture has the star law $S(\tfrac47)$ at every
vertex, and a discharging argument on quotients
(Theorem~\ref{thm:quotient}) shows that its components can be joined by a
doubled tree of load $\tfrac3{28}$ per label, below any chosen root. Doubled
triangles carry an explicit law with the same star law and the same load.
Because all pieces share one star law, they can be glued along the four-edge
cuts by conditioning on the common star, to any depth. The same argument with
a general parameter gives the curve of Theorem~\ref{thm:curve}.

\subsection{Rooted certificates and gluing}\label{subsec:gluing}

Let $G$ be a loopless $4$-regular $4$-edge-connected multigraph with at least
three vertices and let $r$ be a vertex. For a connected partition $P$ of the
vertex set of $G-r$ (connected in $G-r$) let $m_P$ be the number of labels of
$G-r$ joining different parts, and for an edge set $A$ let $c_P(A)$ be the
number of components of the graph on $P$ formed by the labels of $A\cap E(G-r)$
between parts, isolated parts included. A random even set $A$ of $G$
\emph{satisfies the rooted inequality with budget $\beta$ at $r$} if
\begin{equation}\label{eq:rooted}
 \mathbb{E}\bigl(c_P(A)-1\bigr)\le\beta\,m_P
 \qquad\text{for every connected partition $P$ of $V(G)\setminus\{r\}$.}
\end{equation}

\begin{definition}\label{def:certificate}
Let $\tfrac12\le z\le\tfrac47$ and $\beta\ge0$. A \emph{rooted
$(z,\beta)$-certificate} of $G$ at $r$ is a random pair $(A,D)$ such that
\begin{enumerate}
\item[(i)] $A$ is an even set of $G$ with star law $S(z)$ at every vertex;
\item[(ii)] $D$ is a set of labels of $G-r$, and the graph on $V(G)\setminus\{r\}$
with label set $(A\cup D)\cap E(G-r)$ is connected;
\item[(iii)] $\Pr(\ell\in A)+2\Pr(\ell\in D)\le\tfrac12+2\beta$ for every label $\ell$
of $G-r$.
\end{enumerate}
\end{definition}

The graph $G-r$ is connected, since each of its components receives at least
four labels from $r$. By Proposition~\ref{prop:completion}, applied to $G-r$, a
random even set with star law $S(z)$ everywhere that satisfies the rooted
inequality with budget $\beta$ at $r$ extends to a rooted
$(z,\beta)$-certificate at $r$. (Every label is selected with probability
$\tfrac12$ under $S(z)$.)

\begin{lemma}[Doubled triangle]\label{lem:doubled-triangle}
Let $\tfrac12\le z\le\tfrac47$. A doubled triangle has a rooted
$(z,\tfrac{1-z}4)$-certificate at each of its vertices.
\end{lemma}

\begin{proof}
Let $r$ be the root and $a,b$ the other vertices; the root has labels
$p_1,p_2$ to $a$ and $q_1,q_2$ to $b$, and $a,b$ are joined by the inner labels
$i_1,i_2$. Put $\alpha=z/4$ and $o=o(z)=\tfrac12-3\alpha$; the condition
$z\le\frac47$ is equivalent to $\alpha\le2o$. Draw $A\cap\delta(r)$ from $S(z)$
and complete it as follows. If it is a pair $\{p_s,q_t\}$, select one of
$i_1,i_2$ uniformly. If it is $\{p_1,p_2\}$ or $\{q_1,q_2\}$, select both inner
labels or neither, with probability $\frac12$ each. If it is empty, select both
inner labels with probability $\alpha/(2o)$ and neither otherwise; if it is full,
select neither with probability $\alpha/(2o)$ and both otherwise. All degrees are
even.

At $a$ the pairs $\{p_s,i_t\}$ occur with probability $2\alpha\cdot\frac12=\alpha$
each. The pair $\{p_1,p_2\}$ occurs when the root takes $\{p_1,p_2\}$ and no inner
label is chosen, or the root is full and no inner label is chosen, with total
probability $\frac\alpha2+o\cdot\frac\alpha{2o}=\alpha$. The pair $\{i_1,i_2\}$
occurs with probability $\frac\alpha2+o\cdot\frac\alpha{2o}=\alpha$ by the
symmetric computation. The star at $a$ is therefore $S(z)$, and so is the star at
$b$. Both inner labels are absent with probability
\[
 \tfrac\alpha2+\tfrac\alpha2+o\Bigl(1-\tfrac\alpha{2o}\Bigr)+o\cdot\tfrac\alpha{2o}
 =\alpha+o=\tfrac{1-z}2 .
\]
In that event let $D$ consist of one inner label chosen uniformly; otherwise
$D=\varnothing$. Then $a$ and $b$ are joined, and each inner label has load
$\frac12+2\cdot\frac12\cdot\frac{1-z}2=\frac12+2\cdot\frac{1-z}4$.
\end{proof}

\begin{lemma}[Gluing]\label{lem:glue}
Let $\delta(X)$ be a proper four-edge cut of $G$ with $r\in X$, and let
$G_1=G/\overline X$ and $G_2=G/X$, with contracted vertices $\bar x$ and $x$. If
$G_1$ has a rooted $(z,\beta)$-certificate at $r$ and $G_2$ has one at $x$, then
$G$ has a rooted $(z,\beta)$-certificate at $r$.
\end{lemma}

\begin{proof}
Let $(A_1,D_1)$ be the certificate of $G_1$. Given $A_1$, draw $(A_2,D_2)$ from
the certificate law of $G_2$ conditioned on $A_2\cap\delta(x)=A_1\cap\delta(\bar
x)$; both sides are subsets of the four labels of $\delta(X)$. Since both stars
have the law $S(z)$, $(A_2,D_2)$ still has its unconditional law. Put
\[
 A=\bigl(A_1\cap E(G[X])\bigr)\cup\bigl(A_1\cap\delta(X)\bigr)\cup
 \bigl(A_2\cap E(G[\overline X])\bigr),\qquad D=D_1\cup D_2 .
\]
A vertex of $X$ has the same star in $A$ as in $A_1$, and a vertex of
$\overline X$ the same star as in $A_2$, so $A$ is even with star law $S(z)$
everywhere. The set $D_2$ avoids the labels at $x$, so $D_2\subseteq
E(G[\overline X])$, while $D_1$ consists of labels of $G[X]$ and of $\delta(X)$
not at $r$. Every label of $G-r$ therefore receives its load from exactly one of
the two certificates, which proves (iii). For (ii), the inner graph of $G_2$
connects $\overline X$, and in the inner graph of $G_1$ every label at $\bar x$
has its other end in $X$ and its end at $\bar x$ in $\overline X$; replacing $\bar
x$ by the connected set $\overline X$ keeps the graph connected.
\end{proof}

\begin{proposition}[Assembly]\label{prop:assembly}
Let $x\in\mathrm{SEP}(n)$ be half-integral, $H=H(x)$, and fix a four-cut
decomposition of $H$. Let $\frac12\le z\le\frac47$ and $\beta\ge\frac{1-z}4$, and
suppose that every atom of the decomposition has a rooted
$(z,\beta)$-certificate at each of its vertices. Then $H$ has a random tour $W$
with $\mathbb{E}W_\ell\le\frac12+2\beta$ for every label $\ell$; its ratio is
$1+4\beta$.
\end{proposition}

\begin{proof}
We show by induction along the splitting that every graph $G$ occurring in the
decomposition has a rooted $(z,\beta)$-certificate at every vertex. For atoms this
is the hypothesis, and for doubled triangles it is
Lemma~\ref{lem:doubled-triangle}, since a certificate with a smaller budget is
also one with a larger budget. If $G$ is split at $\delta(X)$ and $r\in V(G)$,
name the shores so that $r\in X$; the daughters have certificates at $r$ and at
$x$ by induction, and Lemma~\ref{lem:glue} applies.

Take a certificate $(A,D)$ of $H$ at any vertex $r$. If $A$ is empty at $r$, which
happens with probability $o(z)$, add two copies of a uniformly chosen label at
$r$. The multiset $W$ consisting of $A$, two copies of each label of $D$, and these
two copies is even, spans $V$, and is connected, because $V\setminus\{r\}$ is
connected by (ii) and $r$ has a label of $W$. Labels of $H-r$ have load at most
$\frac12+2\beta$, and labels at $r$ have load
$\frac12+\frac{o(z)}2\le\frac12+\frac{1-z}2\le\frac12+2\beta$.
\end{proof}

The ratio is $1+4\beta$ by Lemma~\ref{lem:loads-to-gap}. With
$z=\frac47$ and $\beta=\frac3{28}$ the ratio is $\frac{10}7$, and
Lemma~\ref{lem:doubled-triangle} supplies exactly this budget on doubled
triangles. It remains to produce certificates on atoms.

\subsection{The full quotient inequality}\label{subsec:quotient}

Throughout this subsection, $H$ denotes an atom and $Y$ a random even set of $H$
that is complement-invariant and has star law $S(\zeta)$ at every vertex, where
\[
 \tfrac{13}{21}\le\zeta\le\tfrac23,\qquad o=o(\zeta)=\tfrac12-\tfrac34\zeta .
\]
If $\zeta<\frac23$ we assume in addition that $H$ has at least seven vertices.
For a connected partition $P$ of $V(H)$ with $p\ge3$ parts we use the notation of
Section~\ref{subsec:quotients}: $J=H/P$, $m=|E(J)|$, lights and heavy vertices, and
\[
 D_U(P)=\mathbb{E}\bigl(\kappa(P,U)-1\bigr),\qquad
 D_Y(P)=\mathbb{E}\bigl(\kappa(P,Y)-1\bigr).
\]

\begin{theorem}[Full quotient inequality]\label{thm:quotient}
For every connected partition $P$ of $V(H)$ with at least three parts,
\[
 4(1-\zeta)\,D_U(P)+D_Y(P)\le\tfrac34(1-\zeta)\,(m-4).
\]
For $\zeta=\frac23$, that is for a pair-uniform factor law $Y$, this reads
$4D_U(P)+3D_Y(P)\le\frac34(m-4)$.
\end{theorem}

Write $a_\zeta=4(1-\zeta)$, $c_\zeta=\frac34(1-\zeta)$ and
$\Phi(P)=a_\zeta D_U(P)+D_Y(P)-c_\zeta(m-4)$. We prove $\Phi(P)\le0$ by induction
on $p$.

\begin{lemma}[Merging two parts]\label{lem:merge}
Let $p\ge4$, let $X,X'$ be parts joined by $a\ge1$ labels, and let $P'$ be
obtained by merging them. If $a\ge3$, or if $a=2$ and one of $X,X'$ is a single
vertex, then $\Phi(P)\le\Phi(P')$.
\end{lemma}

\begin{proof}
The merged part is connected. For every edge set $A$, merging lowers the number
of components by one if $X$ and $X'$ lie in different components of the
projection and leaves it unchanged otherwise; the former requires that none of
the $a$ labels is in $A$. Hence $\kappa(P,A)\le\kappa(P',A)+\mathbf{1}[\text{miss}]$,
where miss is the event that none of the $a$ labels is selected, while
$m=m'+a$. So $\Phi(P)\le\Phi(P')+a_\zeta\Pr_U(\text{miss})+\Pr_Y(\text{miss})-c_\zeta a$.

If $a\ge3$, fix three of the labels. They do not disconnect $H$, so by
Lemma~\ref{lem:projection} they are independent fair bits under $U$, and
$\Pr_U(\text{miss})\le\frac18$. Under $Y$ a single label is absent with
probability $\frac12$. Thus the increment is at most
$\frac{a_\zeta}8+\frac12-3c_\zeta=1-\frac\zeta2-\frac94(1-\zeta)\le0$, because
$\zeta\le\frac57$.

If $a=2$ and $X=\{u\}$, the two labels are two of the four labels at $u$. Under $U$
both are absent with probability $\frac28$, by Lemma~\ref{lem:local}(c). Under $Y$
both are absent when the star at $u$ is empty or is the complementary pair, with
probability $o+\frac\zeta4=\frac{1-\zeta}2$. The increment is
$(1-\zeta)+\frac{1-\zeta}2-2c_\zeta=0$.
\end{proof}

Merging keeps $p\ge3$. By induction it therefore suffices to prove
$\Phi(P)\le0$ when $p=3$, and when $p\ge4$ and
\begin{equation}\label{eq:reduced-quotient}
 \parbox{.8\linewidth}{any two parts are joined by at most two labels, and a
 light is joined to any other part by at most one label.}
\end{equation}

\begin{lemma}[Three parts]\label{lem:three-parts}
If $p=3$ then $\Phi(P)\le0$.
\end{lemma}

\begin{proof}
On three vertices, a vertex of positive degree in the projection is joined to
another vertex, and a graph on three vertices without isolated vertices is
connected. Hence $\kappa-1$ is at most the number of isolated vertices. Under $U$
a light is isolated with probability $\frac18$ and a heavy vertex of degree $d$
with probability at most $2^{\lfloor d/4\rfloor-d}\le\frac1{32}$
(Lemma~\ref{lem:local}). There are at most two lights, since $H$ has at least
five vertices.

\emph{Two lights $u_1,u_2$ and a heavy vertex $h$.} Here $m\ge7$ and
$D_U\le\frac9{32}$. A light with a selected label has at least two, and at most one
of them goes to the other light, so it is joined to $h$. If both lights are
empty, $h$ is isolated as well. Therefore
$\kappa-1\le\mathbf{1}[u_1\text{ empty}]+\mathbf{1}[u_2\text{ empty}]$ and
$D_Y\le2o$. We get
$\Phi\le\frac98(1-\zeta)+1-\frac32\zeta-\frac94(1-\zeta)=-\frac18-\frac38\zeta<0$.

\emph{One light $u$ and heavy vertices $h_1,h_2$.} Here $m\ge8$ and
$D_U\le\frac18+\frac2{32}=\frac3{16}$. Let $u$ send $a$ labels to $h_1$ and $4-a$ to
$h_2$. If $1\le a\le3$, the projection is connected whenever the star at $u$ is
full or is a pair meeting both heavy vertices. If $u$ is active otherwise, its star
is one of at most $\binom a2+\binom{4-a}2\le3$ pairs and $\kappa-1\le1$; this has
probability at most $\frac34\zeta\le\frac12$. If $u$ is empty, $\kappa-1\le2$.
So $D_Y\le\frac12+2o$. If $a\in\{0,4\}$, say all labels of $u$ go to $h_1$, then
$\kappa-1=\mathbf{1}[u\text{ empty}]+\mathbf{1}[h_2\text{ isolated}]$, and $h_2$
is isolated with probability at most $\frac12$ because any one of its labels is
absent with probability $\frac12$. Again $D_Y\le\frac12+2o=\frac32(1-\zeta)$.
Thus $\Phi\le\frac34(1-\zeta)+\frac32(1-\zeta)-3(1-\zeta)<0$.

\emph{No light.} Here $m\ge9$ and $D_U\le\frac3{32}$. In the graphic matroid of
$J$, the ranks of a label set and of its complement add up to at least the rank
two of $J$, and $\kappa=3-\mathrm{rank}$. So the deficits of a sample and of its
complement add up to at most two, and complement invariance gives $D_Y\le1$.
Then $\Phi\le\frac38(1-\zeta)+1-\frac{15}4(1-\zeta)\le0$, because
$1-\zeta\ge\frac13>\frac8{27}$.
\end{proof}

For $p\ge4$ we charge the components of $Y$. For a sample $A$ and a vertex $v$
of $J$ let $f_v$ be the number of selected labels at $v$ in the projection and
$r_v=d_v-f_v$ its \emph{residual degree}; both are even. Define the charge
$\tau_A(v)$ of a light as $1$ if it is isolated ($f_v=0$) and $\frac14$ otherwise,
and of a heavy vertex as
\[
 h(r_v)=\frac{r_v}6+\frac{\gamma(r_v)}{12},\qquad
 \gamma(0)=1,\quad\gamma(2)=\gamma(4)=\tfrac12,\quad\gamma(r)=0\ (r\ge6).
\]
Let $T(A)$ be the sum of all charges plus $\frac14$ for every component of the
projection that consists of exactly three lights. Every vertex receives at least
$\frac1{12}$.

\begin{lemma}\label{lem:expected-charge}
Under \eqref{eq:reduced-quotient},
$\mathbb{E}\,T(Y)\le\bigl(\tfrac14+o\bigr)l+\sum_{\text{heavy }v}\bigl(\tfrac{d_v}{12}+\tfrac1{24}\bigr)$.
\end{lemma}

\begin{proof}
A light is a vertex of $H$ all of whose labels cross parts, so it is isolated
with probability $o$, and its expected charge is $\frac14+\frac34o$. A component
consisting of three lights carries labels of $H$ only, each light has even
positive degree at most two inside it by simplicity, so it is a triangle of $H$
with all three labels selected. By Lemma~\ref{lem:triangle} this has probability
$o$ for each triangle. If $o>0$ then $H$ has at least seven vertices, and a light
$u$ lies in at most three triangles: four edges among its neighbours would give
$d(\{u\}\cup N(u))=20-16=4$ with at least two vertices outside, a proper cut of
size four. So at most $l$ triangles consist of lights, and the expected bonus is
at most $\frac{o}4l$. In total a light contributes at most $\frac14+o$.

Complementation replaces $r_v$ by $d_v-r_v$. For even $r$ and $d\ge6$ we have
$\gamma(r)+\gamma(d-r)\le1$: both values are positive only if $r,d-r\le4$, which
forces $d\in\{6,8\}$, and the pairs $(0,6),(2,4),(4,4),(2,6),(0,8)$ give at most
one. Hence $h(r)+h(d-r)\le\frac d6+\frac1{12}$, and complement invariance gives
$\mathbb{E}h(r_v)\le\frac{d_v}{12}+\frac1{24}$.
\end{proof}

\begin{lemma}\label{lem:deficit}
Under \eqref{eq:reduced-quotient},
$\mathbb{E}\bigl(\kappa(P,Y)-T(Y)\bigr)\le\frac13$. Consequently
$D_Y(P)\le\mathbb{E}\,T(Y)-\frac23$.
\end{lemma}

\begin{proof}
Fix a sample $A$. We first show that every component $K$ of the projection
receives charge at least one, counting the bonus of a three-light component,
unless (E1) the projection is connected, or (E2) it has exactly two components,
one of which is an isolated light.

An isolated light has charge one. A component of at least two vertices without
heavy vertices consists of active lights; two lights share at most one label, so
it has at least three, and three lights form a triangle and receive
$\frac34+\frac14$. Now let $K$ contain $q\ge1$ heavy vertices and $z$ lights, and
let $\widehat K$ be the union of its parts. Suppose that at least two vertices of
$H$ lie outside $\widehat K$. Then $d_H(\widehat K)\ge6$, because $\widehat K$
contains a heavy part. All labels leaving $\widehat K$ are unselected, and each
contributes to the residual degree of its end in $K$. A light of $K$ is active and
has residual degree at most two. With $R=\sum r_v$ over the heavy vertices of $K$,
\[
 2z+R\ge6,\qquad \text{charge}(K)\ge\frac z4+\frac R6+\sum_{\text{heavy }v\in K}\frac{\gamma(r_v)}{12}.
\]
If $z\ge4$ or $R\ge6$ we are done. If $z\le3$ and $2z+R\ge8$, then
$\frac z4+\frac R6=\frac{2z+R}6-\frac z{12}\ge\frac43-\frac14>1$. There remains
$2z+R=6$ with $1\le z\le3$, where the bonuses must supply $\frac z{12}$. If $q=1$,
its heavy vertex has $f_v=d_v-R\ge2z$ selected labels, all going to the $z$ lights
of $K$; but by \eqref{eq:reduced-quotient} each light sends at most one label to
it. If $q=2$, the selected degrees sum to at least $12-R=6+2z$, while at most four
selected incidences come from labels between the two heavy vertices and at most
$2z$ from labels to lights. Both cases are impossible. If $q\ge3$, then $z=3$
forces all residual degrees to vanish and the bonuses sum to $q/12$; $z=2$ leaves
one residual degree two and bonuses $(q-\frac12)/12$; $z=1$ leaves residual degree
four on one vertex or two and two on two vertices, and bonuses at least
$(q-1)/12$. Each is at least $z/12$.

If at most one vertex of $H$ lies outside $\widehat K$, either $K$ is the whole
projection, case (E1), or the outside vertex is a light whose labels all go to
$\widehat K$ unselected, case (E2). This proves the claim.

Outside (E1) and (E2) we have $\kappa(A)\le T(A)$. In case (E1), $T(A)\ge
\frac p{12}\ge\frac13$ and $\kappa(A)-T(A)\le\frac23$. In case (E2), either $K$
consists of lights and has charge at least one, or the four labels leaving
$\widehat K$ are unselected, so $2z+R\ge4$ for $K$, which gives
charge$(K)\ge\frac12$; with the isolated light, $T(A)\ge\frac32$ and
$\kappa(A)-T(A)\le\frac12$.

Pair $A$ with its complement $\bar A$. If at most one of them is exceptional the
two deficits add up to at most $\frac23$. If both are, let $j\in\{0,1,2\}$ be the
number of them of type (E2); together they have $2+j$ components. A light has
joint charge at least $\frac12$, and at least $\frac54$ if it is isolated in one of
the two samples, because it is then full in the other. A heavy vertex has joint
charge $h(r)+h(d-r)\ge\frac d6\ge1$. The isolated lights of the two samples are
distinct, so the joint charge is at least $\frac p2+\frac34j\ge2+\frac34j$, and the
joint deficit is at most $\frac j4\le\frac12$. By complement invariance
$\mathbb{E}(\kappa-T)\le\frac13$, and $D_Y=\mathbb{E}\kappa-1\le\mathbb{E}T-\frac23$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:quotient}]
By Lemmas~\ref{lem:merge} and~\ref{lem:three-parts} we may assume $p\ge4$ and
\eqref{eq:reduced-quotient}. Corollary~\ref{cor:uniform-quotient} and
Lemmas~\ref{lem:expected-charge} and~\ref{lem:deficit} give
\[
 a_\zeta D_U+D_Y\le
 \Bigl(\tfrac3{16}a_\zeta+\tfrac14+o\Bigr)l
 +\sum_{\text{heavy }v}\Bigl(a_\zeta u_{d_v}+\tfrac{d_v}{12}+\tfrac1{24}\Bigr)
 -\tfrac5{16}a_\zeta-\tfrac23 .
\]
Since $2m=4l+\sum_{\text{heavy}}d_v$, it suffices to compare coefficients with
$c_\zeta m-4c_\zeta$.

\emph{Lights.} $\frac3{16}a_\zeta+\frac14+o=\frac34(1-\zeta)+\frac34-\frac34\zeta
=\frac32(1-\zeta)=2c_\zeta$, with equality.

\emph{Heavy vertices.} We need
$a_\zeta u_d+\frac d{12}+\frac1{24}\le\frac{c_\zeta}2d=\frac38(1-\zeta)d$. Since
$a_\zeta u_d=(1-\zeta)\bigl(\frac{d-2}8+4\cdot2^{\lfloor d/4\rfloor-d}\bigr)$, this is
\[
 \frac d{12}+\frac1{24}\le(1-\zeta)\Bigl(\frac d4+\frac14-4\cdot2^{\lfloor d/4\rfloor-d}\Bigr).
\]
The bracket is positive, and $1-\zeta\ge\frac13$, so the right side is at least
$\frac d{12}+\frac1{12}-\frac43\cdot2^{\lfloor d/4\rfloor-d}\ge\frac d{12}+\frac1{24}$,
because $2^{\lfloor d/4\rfloor-d}\le\frac1{32}$ for $d\ge6$. Equality holds for
$d=6$ and $\zeta=\frac23$.

\emph{Constant.} We need $\frac5{16}a_\zeta+\frac23\ge4c_\zeta$, that is
$\frac54(1-\zeta)+\frac23\ge3(1-\zeta)$, or $1-\zeta\le\frac8{21}$. This is the
hypothesis $\zeta\ge\frac{13}{21}$.
\end{proof}

At $\zeta=\frac23$ the constant has slack $\frac1{12}$, while the light coefficient
and the merging step for a light with two labels into one part are tight for
every $\zeta$. The hypothesis $\zeta\ge\frac{13}{21}$ enters only through the
constant.

\subsection{Certificates on atoms}\label{subsec:atom-certificates}

\begin{lemma}[Root deletion]\label{lem:root-deletion}
Let $A$ be a random even set of an atom $H$ that is empty and full at $r$ with
equal probability. Let $P$ be a connected partition of $V(H)\setminus\{r\}$ with at
least two parts, and let $P^+=P\cup\{\{r\}\}$. Then
$\mathbb{E}(c_P(A)-1)\le\mathbb{E}(\kappa(P^+,A)-1)$, and $|\delta P^+|=m_P+4$.
\end{lemma}

\begin{proof}
The partition $P^+$ is connected. If $r$ is empty, deleting it removes one
component. Otherwise, let $Q$ be a piece of the component of $r$ after deleting
$r$. Its only connections to the rest of that component were labels at $r$, and
the number of them is even by summing degrees over $Q$ and positive by
connectivity. So $r$ of degree two leaves one piece and $r$ of degree four leaves
at most two. Thus $c_P-\kappa(P^+)\le\mathbf{1}[r\text{ full}]-\mathbf{1}[r\text{ empty}]$,
whose mean is zero.
\end{proof}

\begin{proposition}\label{prop:atom-certificate}
Let $H$ and $Y$ be as in Section~\ref{subsec:quotient} and put
\[
 X=\frac{4(1-\zeta)\,U+Y}{5-4\zeta},\qquad
 z=\frac{2-\zeta}{5-4\zeta},\qquad
 \beta=\frac{3(1-\zeta)}{4(5-4\zeta)}=\frac{1-z}4 ,
\]
where the fraction denotes the mixture of laws with these weights. Then $X$ is
complement-invariant with star law $S(z)$ at every vertex and satisfies the
rooted inequality with budget $\beta$ at every vertex. In particular $H$ has a
rooted $(z,\beta)$-certificate at every vertex. For $\zeta=\frac23$ we get $X=\frac47U+\frac37Y$,
$z=\frac47$ and $\beta=\frac3{28}$.
\end{proposition}

\begin{proof}
The star law is $S\bigl((2(1-\zeta)+\zeta)/(5-4\zeta)\bigr)=S(z)$, and both
components of the mixture are complement-invariant. Let $P$ be a connected
partition of $V(H)\setminus\{r\}$; if it has one part there is nothing to prove.
Otherwise Lemma~\ref{lem:root-deletion}, applied to $U$ and to $Y$, and
Theorem~\ref{thm:quotient} for $P^+$ give
\[
 (5-4\zeta)\,\mathbb{E}_X(c_P-1)\le a_\zeta D_U(P^+)+D_Y(P^+)\le c_\zeta\,m_P ,
\]
which is the rooted inequality with budget $c_\zeta/(5-4\zeta)=\beta$.
Proposition~\ref{prop:completion} supplies the certificate.
\end{proof}

We also record the uniform rooted inequality, used for dilution in
Section~\ref{subsec:curve}.

\begin{lemma}\label{lem:uniform-rooted}
The uniform even set of an atom satisfies the rooted inequality with budget
$\frac18$ at every vertex.
\end{lemma}

\begin{proof}
For $P$ with at least two parts, Lemma~\ref{lem:root-deletion} reduces the claim
to $D_U(P^+)\le\frac18(m-4)$ with $m=m_P+4$. If $P^+$ has $p\ge4$ parts,
Corollary~\ref{cor:uniform-quotient} with $u_4=\frac3{16}=\frac{3\cdot4}{64}$ and
$u_d\le\frac{3d}{64}$ gives $D_U\le\frac{3m}{32}-\frac5{16}$, which is at most
$\frac m8-\frac12$ since $m\ge8$. If $p=3$, the proof of Lemma~\ref{lem:three-parts}
gives $D_U\le\frac9{32},\frac6{32},\frac3{32}$ with $m\ge7,8,9$ in the three cases,
and $\frac{m-4}8\ge\frac38$.
\end{proof}

\subsection{The square of the seven-cycle}\label{subsec:c72}

Write $C_n^2$ for the graph on $\mathbb{Z}/n$ in which $i$ is adjacent to
$i\pm1$ and $i\pm2$. For $n\ge5$ this is an atom by Lemma~\ref{lem:squares}
below. See also~\cite[\S4.4]{Kur26Cubic} for $n\ge7$. The graph
$C_7^2$ has no pair-uniform factor law (Lemma~\ref{lem:squares}), but it has its
own law.

\begin{proposition}\label{prop:c72}
The atom $C_7^2$ has a complement-invariant random even set with star law
$S(\frac47)$ at every vertex that satisfies the rooted inequality with budget
$\frac3{28}$ at every vertex. Hence it has a rooted
$(\frac47,\frac3{28})$-certificate at every vertex.
\end{proposition}

\begin{proof}
Let $Z$ be the $6$-cycle $1\,2\,3\,5\,4\,6\,1$, which uses the labels
$12,23,45$ of step one and $35,46,61$ of step two, and omits the vertex $0$. Its
complement in $C_7^2$ is the union of the $5$-cycle $0\,1\,3\,4\,2\,0$ and the
triangle $0\,5\,6\,0$, which meet only at $0$. Let $Z^{(s)}=Z+s$, take $s$
uniform in $\mathbb{Z}/7$, and replace $Z^{(s)}$ by its complement with
probability $\frac12$.

At a vertex $v$ call the pairings of its labels to $v\pm1,v\pm2$
\emph{same length} $\{v\!-\!1,v\!+\!1\,|\,v\!-\!2,v\!+\!2\}$, \emph{same side}
$\{v\!-\!1,v\!-\!2\,|\,v\!+\!1,v\!+\!2\}$ and \emph{crossed}
$\{v\!-\!2,v\!+\!1\,|\,v\!-\!1,v\!+\!2\}$. On $Z$, the vertices $2$ and $6$ are in
class same length, $4$ and $5$ in class same side, $1$ and $3$ in class crossed, and
$0$ is empty. After the uniform rotation each class has probability $\frac27$ at
every vertex and class $0$ has probability $\frac17$; after the fair complement
each pair has probability $\frac17$ and the empty and full stars $\frac1{14}$ each.
This is $S(\frac47)$.

By symmetry let the root be $0$. For $s\ne0$, deleting $0$ from $Z^{(s)}$ leaves a
path on $V\setminus\{0,s\}$ and the isolated vertex $s$; for $s=0$ it leaves the
$6$-cycle. Deleting $0$ from the complement of $Z^{(s)}$ leaves a connected graph
for $s\ne0$, since $0$ lies on one of the two cycles through $s$, and leaves paths
on four and on two vertices for $s=0$. So $7$ of the $14$ equally likely outcomes
have two inner components and the others one. Contraction does not increase the
number of components, so $\mathbb{E}(c_P-1)\le\frac12\le\frac3{28}m_P$ whenever
$m_P\ge5$.

Let $m_P\le4$ and let $P$ have $k\ge2$ parts, $t$ of them with more than one
vertex. Every part has at least four labels leaving it in $H$, and a part with
more than one vertex has at least six, since its complement contains $0$ and
another part. Counting, $2m_P+4\ge4k+2t$. If $t=0$ then $k=6$ and $m_P\ge10$; if
$t\ge1$ and $k\ge3$ then $m_P\ge2k-2+t\ge5$. So $k=2$. A bipartition is disconnected exactly in the outcomes whose two inner
components are its two parts. These seven outcomes have seven different
bipartitions: six of them split off different single vertices $s$, and the
seventh has no singleton part. So $\mathbb{E}(c_P-1)\le\frac1{14}$, while
$m_P\ge1$ because $C_7^2-0$ is connected, and $\frac1{14}<\frac3{28}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:intro-main}]
Fix a decomposition whose atoms each have a pair-uniform factor law or are
isomorphic to $C_7^2$. Taking the factor law in complement-invariant form,
Proposition~\ref{prop:atom-certificate} with $\zeta=\frac23$ gives every atom of the
first kind a rooted $(\frac47,\frac3{28})$-certificate at each vertex, and
Proposition~\ref{prop:c72} does the same for $C_7^2$. Doubled triangles have
budget $\frac{1-4/7}4=\frac3{28}$. Proposition~\ref{prop:assembly} gives a random
tour of $H$ with load at most $\frac12+\frac6{28}=\frac57$ on every label, that is,
ratio $\frac{10}7$, and Lemma~\ref{lem:loads-to-gap} converts it into
$\mathbb{E}W'_e\le\frac{10}7x_e$. The list of covered classes is
Proposition~\ref{prop:classes} below.
\end{proof}

The proof does not bound the depth of the decomposition, the number of
pieces, or the number of adjacent doubled triangles, and it uses no condition on
the six-edge cuts of an atom or on the connectivity of the sampled
$2$-factors. Different atoms may use different factor laws.

\subsection{Atoms with pair-uniform factor laws}\label{subsec:classes}

\begin{lemma}\label{lem:matching-factor}
Let $M$ be a perfect matching of a $4$-regular graph $H$ such that $H-M$ has no
bridge. Then $H$ has a pair-uniform factor law.
\end{lemma}

\begin{proof}
Each component of the cubic graph $H-M$ is bridgeless, so every cut $\delta(S)$
with $|S|$ odd has at least three of its edges, and by Edmonds' perfect matching
polytope theorem~\cite{Edm65} the vector $\frac13\mathbf{1}$ is a convex
combination of perfect matchings of $H-M$. Let $N$ be a random perfect matching of
$H-M$ with all marginals $\frac13$. Then $M\cup N$ is a $2$-factor of $H$. At a
vertex $v$ it contains the edge of $M$ at $v$ and one of the three other edges,
each with probability $\frac13$. Complementing with probability $\frac12$ gives the
three complementary pairs with probability $\frac16$ each as well.
\end{proof}

\begin{lemma}[Line graphs]\label{lem:line-graphs}
Let $G$ be a simple $3$-edge-connected cubic graph. Then its line graph $L(G)$ is
an atom and has a pair-uniform factor law.
\end{lemma}

\begin{proof}
The line graph is simple and $4$-regular, with $|E(G)|\ge6$ vertices. Its edges
decompose into the triangles $T_u$, $u\in V(G)$, formed by the three edges of $G$
at $u$. Let $X$ be a set of edges of $G$, viewed as a vertex set of $L(G)$, with
$|X|\ge2$ and $|E(G)\setminus X|\ge2$. A vertex $u$ of $G$ with $k$ of its three
edges in $X$ contributes $k(3-k)$ edges of $T_u$ to the cut, so the cut has twice
as many edges as there are vertices of $G$ incident with edges both in $X$ and
outside $X$. Call these vertices mixed. No edge joins a vertex with all edges in
$X$ to a vertex with no edge in $X$. If both kinds existed and there were at most
two mixed vertices, these would separate $G$, which is impossible since a
$3$-edge-connected cubic graph is $3$-connected. If no vertex has all its edges in
$X$, every edge of $X$ joins two mixed vertices, and $|X|\ge2$ forces at least three
mixed vertices; the other case is symmetric. So every proper cut has at least six
edges.

By the argument in Lemma~\ref{lem:matching-factor}, $G$ has a random perfect matching
$M$ with every edge in $M$ with probability $\frac13$. Given $M$, choose for every
edge of $M$ one of its ends uniformly and independently and call it \emph{marked}.
At a marked vertex $u$, whose edge in $M$ is $a$ and whose other edges are $b,c$,
take the two edges $ab,ac$ of $T_u$; at an unmarked vertex take the edge $bc$. Every
vertex of $G$ is marked or unmarked, and every edge of $M$ has exactly one marked
end. An edge $e=uv\in M$ receives degree two from the triangle at its marked end
and zero from the other. An edge $e\notin M$ receives degree one from each of
$T_u$ and $T_v$. So the chosen edges form a $2$-factor $F$ of $L(G)$.

At the vertex $e=uv$ of $L(G)$, the pairing that separates its two edges in $T_u$
from its two edges in $T_v$ is used by $F$ exactly when $e\in M$, with probability
$\frac13$. If $e\notin M$, the edge of $F$ in $T_u$ at $e$ is determined by whether
$u$ is marked, and similarly at $v$. The edges of $M$ at $u$ and at $v$ are
different, so these two marks are independent fair coins given $M$, and each of
the two remaining pairings is used with conditional probability $\frac12$. Each
pairing therefore has probability $\frac13$, and complementing $F$ with
probability $\frac12$ gives a pair-uniform factor law.
\end{proof}

To treat squares of cycles we encode even sets of $C_n^2$, $n\ge5$, by
automata. Write $e_i=\{i,i+1\}$ and $f_i=\{i,i+2\}$. The labels passing over the
gap between $i$ and $i+1$ are $f_{i-1},e_i,f_i$; let $s_i\in\{0,1\}^3$ record their
membership in an edge set $A$. Consecutive words overlap, since the last bit of
$s_i$ and the first bit of $s_{i+1}$ both describe $f_i$, and the degree of $A$ at
$i+1$ is the sum of the first two bits of $s_i$ and the last two bits of $s_{i+1}$.
So $A$ is even exactly when the parity of $s_i$ is the same for all $i$. Replacing
$A$ by its complement flips this parity and preserves all classes, so we may
assume that it is odd. The four odd words are
\[
 \mathsf S=010,\quad\mathsf A=001,\quad\mathsf B=111,\quad\mathsf C=100,
\]
and the even sets with odd parity are exactly the closed walks of length $n$ in
the directed graph with the eight arcs below; the arc from $s_i$ to $s_{i+1}$
records the class of the star at $i+1$, in the terminology of
Proposition~\ref{prop:c72}.
\begin{center}
\begin{tabular}{c|cccc}
arc & $\mathsf{SS}$ & $\mathsf{SA}$ & $\mathsf{AB}$ & $\mathsf{BC}$\\
class at $i+1$ & same length & crossed & same side & same side\\ \hline
arc & $\mathsf{CS}$ & $\mathsf{CA}$ & $\mathsf{AC}$ & $\mathsf{BB}$\rule{0pt}{2.6ex}\\
class at $i+1$ & crossed & same length & empty & full
\end{tabular}
\end{center}
The simple directed cycles are $[\mathsf S]$, $[\mathsf B]$, $[\mathsf{AC}]$,
$[\mathsf{ABC}]$, $[\mathsf{SAC}]$ and $[\mathsf{SABC}]$, and the arc multiset of a
closed walk is a sum of simple cycles.

\begin{lemma}[Squares of cycles]\label{lem:squares}
For $n\ge5$ the graph $C_n^2$ is an atom. It has a pair-uniform factor law if and
only if $n\ne7$.
\end{lemma}

\begin{proof}
\emph{Atom.} Let $X$ be a shore of a proper cut. The number of edges $e_i$ in
the cut is even and positive. If it is two, $X$ and its complement are intervals
of at least two vertices, and the four edges $f_i$ over their two boundaries
cross. If it is four, an even number of edges $f_i$ cross, since they form one or two
cycles, and not zero, since otherwise $X$ would be invariant under $i\mapsto i+2$,
hence $n$ even and $X$ a parity class, and then all $n\ge6$ edges $e_i$ would
cross. If it is at least six there is nothing to prove.

\emph{Factor laws.} A $2$-factor corresponds to a closed walk avoiding the arcs
$\mathsf{AC}$ and $\mathsf{BB}$, so its simple cycles are $[\mathsf S]$,
$[\mathsf{ABC}]$ and $[\mathsf{SABC}]$, with multiplicities $s,t,u$ and
$s+3t+4u=n$. The numbers of vertices in the classes same length, same side and
crossed are $s+t$, $2t+2u$ and $2u$. A pair-uniform factor law gives each class
expected count $\frac n3$, so $\mathbb{E}u=\frac n6$, which is impossible for $n=7$
because $4u\le7$ forces $u\le1$. Conversely, for $n\ne7$ we have
$\frac n6\le\lfloor\frac n4\rfloor$. For $0\le u\le\lfloor n/4\rfloor$ the multiset
with $t=0$, $u$ copies of $[\mathsf{SABC}]$ and $s=n-4u$ copies of $[\mathsf S]$ is
the arc multiset of a closed walk, because all its cycles pass through $\mathsf S$.
Choose $u$ at random with mean $\frac n6$, rotate the resulting factor uniformly,
and complement with probability $\frac12$. Each class then has probability
$\frac13$ at every vertex, and each pair $\frac16$.
\end{proof}

\begin{lemma}\label{lem:seven}
Up to isomorphism the atoms with at most seven vertices are $K_5=C_5^2$, $C_6^2$,
$C_7^2$ and the complement $H_7'$ of the disjoint union of a triangle and a
$4$-cycle. The graph $H_7'$ has a pair-uniform factor law.
\end{lemma}

\begin{proof}
A simple $4$-regular graph on five, six or seven vertices is the complement of a
graph that is $0$-, $1$- or $2$-regular, that is, of the empty graph, a perfect
matching, a $7$-cycle, or a triangle and a $4$-cycle. These complements are $K_5$,
$C_6^2$, the complement of $C_7$, and $H_7'$. Relabelling $C_7^2$ by $i\mapsto2i$
turns it into the complement of $C_7$.

Let $T=\{t_1,t_2,t_3\}$ be the triangle and $1\,2\,3\,4$ the $4$-cycle, so that
$H_7'$ consists of all edges between $T$ and $Q=\{1,2,3,4\}$ and the diagonals
$13$ and $24$. A set of two or three vertices spans at most one or three edges, so
every proper cut has at least six edges and $H_7'$ is an atom. In a $2$-factor
the vertices of $T$ send six edges to $Q$, while $Q$ needs eight incidences, so
exactly one diagonal is used. With the diagonal $13$, let vertex $2$ miss $t_\alpha$
and vertex $4$ miss $t_\beta$ among its neighbours in $T$. Take $\alpha=1$,
$\beta=2$, and let $1$ use $t_1$ and $3$ use $t_2$. Then $t_1$ uses $t_14$ and
$t_11$, $t_2$ uses $t_22$ and $t_23$, and $t_3$ uses $t_32$ and $t_34$. This is a
$2$-factor $F_0$. At the vertices of $T$ it takes the pairings
$\{14|23\}$, $\{14|23\}$ and $\{13|24\}$ of the four labels to $Q$.

Apply to $F_0$ a uniformly random automorphism from the group generated by all
permutations of $T$ and all permutations of $Q$ preserving $\{13,24\}$, and
complement with probability $\frac12$. At a vertex of $T$ the pairing $\{13|24\}$ then
has probability $\frac13$, and the permutations of $Q$ fixing the diagonals and
exchanging $2$ and $4$ swap the other two pairings, which therefore have
probability $\frac13$ each. At a vertex $q$ of $Q$ with diagonal partner $q'$, the
three pairings are indexed by the vertex $t\in T$ for which $\{qq',qt\}$ is a block,
and this vertex is uniform under the permutations of $T$.
\end{proof}

\begin{proposition}\label{prop:classes}
Each of the following atoms has a pair-uniform factor law:
\begin{enumerate}
\item[(a)] atoms that are $4$-edge-colourable, in particular bipartite atoms and
planar atoms of even order;
\item[(b)] atoms with a perfect matching whose complement has no bridge;
\item[(c)] line graphs of simple $3$-edge-connected cubic graphs;
\item[(d)] the squares $C_n^2$, $n\ge5$, $n\ne7$;
\item[(e)] all atoms with at most seven vertices other than $C_7^2$.
\end{enumerate}
Consequently every atom with at most seven vertices satisfies the hypothesis of
Theorem~\ref{thm:intro-main}.
\end{proposition}

\begin{proof}
For (a), given a proper colouring with four colours, choose two of the four colours
uniformly; their union is a $2$-factor, and at each vertex the four labels have
distinct colours, so each pair is chosen with probability $\frac16$. A
$4$-regular bipartite graph is $4$-edge-colourable by K\H{o}nig's
theorem~\cite{Kon16}. Let $H$ be a planar atom of even order. Every cut
$\delta(X)$ with $|X|$ odd has at least four edges because $H$ is
$4$-edge-connected; that is, $H$ is a planar $4$-graph in the sense of Seymour, and
a theorem of Guenin states that such graphs are $4$-edge-colourable. Guenin's
proof is an unpublished manuscript~\cite{Gue05}; the result is discussed
in~\cite{DKK16,CES15}. Part (a) for planar atoms rests on it. Part (b) is Lemma~\ref{lem:matching-factor}, (c) is
Lemma~\ref{lem:line-graphs}, (d) is Lemma~\ref{lem:squares}, and (e) follows from
Lemma~\ref{lem:seven} and (d). The last sentence adds
Proposition~\ref{prop:c72}.
\end{proof}

Part (a) needs no condition on how the colours meet the six-edge cuts. Part (b)
connects Theorem~\ref{thm:intro-main} with the matching conjecture
of~\cite{Kur26Cubic}: every atom of even order satisfying that conjecture is
covered. Atoms of odd order have no perfect matching, and
Section~\ref{subsec:apex} shows that pair-uniform factor laws can fail on
infinitely many of them.

\subsection{The star-parameter curve}\label{subsec:curve}

For atoms without a pair-uniform factor law one can ask for a weaker star law.
Theorem~\ref{thm:quotient} was proved for every $\zeta\in[\frac{13}{21},\frac23]$,
and this gives the following conditional bound.

\begin{theorem}\label{thm:curve}
Let $\frac{13}{21}\le\zeta\le\frac23$ and fix a four-cut decomposition of
$H(x)$. Suppose every atom of the decomposition either satisfies the hypothesis
of Theorem~\ref{thm:intro-main}, or has at least seven vertices and a random even
set with star law $S(\zeta')$ at every vertex for some
$\zeta'\in[\zeta,\frac23]$. Then $x$ admits a random tour with ratio
\[
 \rho(\zeta)=\frac{8-7\zeta}{5-4\zeta}.
\]
\end{theorem}

\begin{proof}
Put $z=\frac{2-\zeta}{5-4\zeta}$ and $\beta=\frac{1-z}4$, so that $1+4\beta=2-z=\rho(\zeta)$
and $\frac12\le z\le\frac47$. For an atom of the second kind, symmetrize its law by
an independent fair complement, which preserves the star law, and mix it with $U$
to lower the parameter to exactly $\zeta$. Proposition~\ref{prop:atom-certificate}
gives a rooted $(z,\beta)$-certificate at each vertex.

For an atom $H$ of the first kind let $X_1$ be the even set used in the proof of
Theorem~\ref{thm:intro-main}; it has star law $S(\frac47)$ and satisfies the rooted
inequality with budget $\frac3{28}$. Let $\mu=14z-7\in[0,1]$ and take $X_1$ with
probability $\mu$ and $U$ otherwise. The star law is
$S(\frac47\mu+\frac12(1-\mu))=S(z)$, and by Lemma~\ref{lem:uniform-rooted} the
mixture satisfies the rooted inequality with budget
$\frac3{28}\mu+\frac18(1-\mu)=\frac{1-z}4=\beta$. Proposition~\ref{prop:completion}
gives a certificate. Doubled triangles have budget $\frac{1-z}4$ by
Lemma~\ref{lem:doubled-triangle}, and Proposition~\ref{prop:assembly} completes the
proof.
\end{proof}

Atoms of order five and six are covered by Theorem~\ref{thm:intro-main}, so the
restriction to seven vertices costs nothing. Sample values are
$\rho(\frac23)=\frac{10}7$, $\rho(\frac{32}{49})=\frac{56}{39}$,
$\rho(\frac{16}{25})=\frac{88}{61}$ and $\rho(\frac{13}{21})=\frac{77}{53}$;
see Figure~\ref{fig:ratio-landscape}.
Theorem~\ref{thm:curve} turns the question of a ratio below $\frac{77}{53}$ into a
question about one atom at a time: how large a symmetric star law its cycle space
supports. The next two results show that this quantity can be strictly below
$\frac23$, and that the answer is governed by global parity constraints rather
than by local structure.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[
  x=1cm,y=1cm,line cap=round,line join=round,font=\small,
  axis/.style={draw=black!75,line width=.7pt},
  grid/.style={draw=black!12,line width=.4pt},
  refline/.style={draw=black!50,dash pattern=on 2.5pt off 2pt,line width=.6pt},
  curve/.style={draw=teal!68!black,line width=1.6pt}]

  % Coordinate mapping:
  %   zeta in [0.614, 0.672]  -> X = (zeta - 0.614) * 124   (width 7.192 cm)
  %   rho  in [1.324, 1.474]  -> Y = (rho  - 1.324) * 40    (height 6.000 cm)
  % Total width including left y-axis label and right annotations <= 14.5 cm (< 6.2 in textwidth)

  % Subtle horizontal grid lines at 1.34, 1.36, ..., 1.46
  \foreach \r in {1.34,1.36,1.38,1.40,1.42,1.44,1.46}{
    \pgfmathsetmacro{\yy}{(\r - 1.324)*40}
    \draw[grid] (0,\yy)--(7.192,\yy);
    \draw[axis] (0,\yy)--(-0.10,\yy);
    \node[left=3pt,font=\footnotesize] at (0,\yy) {\r};
  }

  % Axes and plot frame
  \draw[axis] (0,0)--(7.192,0);
  \draw[axis] (0,0)--(0,6.000);
  \draw[black!22,line width=.5pt] (7.192,0)--(7.192,6.000)--(0,6.000);

  % X-axis rational ticks: 13/21, 16/25, 32/49, 2/3
  \foreach \zv/\zlab in {0.619048/{\tfrac{13}{21}},0.640000/{\tfrac{16}{25}},0.653061/{\tfrac{32}{49}},0.666667/{\tfrac{2}{3}}}{
    \pgfmathsetmacro{\xx}{(\zv - 0.614)*124}
    \draw[grid] (\xx,0)--(\xx,6.000);
    \draw[axis] (\xx,0)--(\xx,-0.10);
    \node[below=3pt,font=\footnotesize] at (\xx,0) {$\zlab$};
  }

  % Horizontal reference lines
  % 10/7 = 1.428571
  \pgfmathsetmacro{\yten}{(10/7 - 1.324)*40}
  \draw[refline] (0,\yten)--(7.192,\yten);
  \node[right,font=\footnotesize] at (7.30,\yten) {$10/7 \approx 1.4286$\enspace (rooted symmetric floor)};

  % 7/5 = 1.400000
  \pgfmathsetmacro{\ysev}{(7/5 - 1.324)*40}
  \draw[draw=black!72,line width=.85pt] (0,\ysev)--(7.192,\ysev);
  \node[right,font=\footnotesize] at (7.30,\ysev) {$7/5 = 1.4000$\enspace (bipartite-atom bound)};

  % 43/31 = 1.387097
  \pgfmathsetmacro{\yfg}{(43/31 - 1.324)*40}
  \draw[draw=teal!68!black,dash pattern=on 4pt off 2pt,line width=.85pt] (0,\yfg)--(7.192,\yfg);
  \node[right,font=\footnotesize,text=teal!68!black] at (7.30,\yfg) {$43/31 \approx 1.3871$\enspace (Theorem~\ref{thm:long-circuits})};

  % 4/3 = 1.333333
  \pgfmathsetmacro{\yft}{(4/3 - 1.324)*40}
  \draw[refline] (0,\yft)--(7.192,\yft);
  \node[right,font=\footnotesize] at (7.30,\yft) {$4/3 \approx 1.3333$\enspace (four-thirds conjecture)};

  % Curve rho(zeta) = (8 - 7*zeta)/(5 - 4*zeta) on [13/21, 2/3]
  \draw[curve] plot[domain=0.619048:0.666667,samples=60,smooth]
    ({(\x - 0.614)*124}, {((8 - 7*\x)/(5 - 4*\x) - 1.324)*40});

  % Key points on the curve
  % (13/21, 77/53)
  \pgfmathsetmacro{\xa}{(13/21 - 0.614)*124}
  \pgfmathsetmacro{\ya}{(77/53 - 1.324)*40}
  \fill[teal!68!black] (\xa,\ya) circle (2.2pt);
  \node[above right=2pt,font=\footnotesize] at (\xa,\ya) {$\bigl(\tfrac{13}{21},\,\tfrac{77}{53}\bigr)$};

  % (16/25, 88/61) -- A_9 parity ceiling
  \pgfmathsetmacro{\xb}{(16/25 - 0.614)*124}
  \pgfmathsetmacro{\yb}{(88/61 - 1.324)*40}
  \fill[teal!68!black] (\xb,\yb) circle (2.2pt);
  \node[below left=1pt,font=\footnotesize] at (\xb,\yb) {$A_9:\,88/61$};

  % (32/49, 56/39) -- C_7^2 ceiling
  \pgfmathsetmacro{\xc}{(32/49 - 0.614)*124}
  \pgfmathsetmacro{\yc}{(56/39 - 1.324)*40}
  \fill[teal!68!black] (\xc,\yc) circle (2.2pt);
  \node[above right=1pt,font=\footnotesize] at (\xc,\yc) {$C_7^2:\,56/39$};

  % (2/3, 10/7) -- pair-uniform endpoint
  \pgfmathsetmacro{\xd}{(2/3 - 0.614)*124}
  \pgfmathsetmacro{\yd}{(10/7 - 1.324)*40}
  \draw[draw=teal!68!black,fill=white,line width=1.1pt] (\xd,\yd) circle (2.8pt);

  % Curve label cleanly placed in open upper-right region
  \node[font=\footnotesize,text=teal!68!black] at (5.55,5.48) {$\rho(\zeta)=\dfrac{8-7\zeta}{5-4\zeta}$};

  % Axis titles
  \node[below=20pt] at (3.596,0) {Symmetric star parameter $\zeta$};
  \node[rotate=90,above=26pt] at (0,3.000) {Tour approximation ratio $\rho$};
\end{tikzpicture}
\caption{Ratios for half-integral points. The solid curve is the
symmetric-star ratio $\rho(\zeta)=(8-7\zeta)/(5-4\zeta)$ of Theorem~\ref{thm:curve} on its range
$\zeta\in[13/21,2/3]$. It passes through the points given by the parity ceiling $16/25$ for $A_9$
and by $\zeta_{\max}(C_7^2)=32/49$, and it reaches the floor $10/7$ of Theorem~\ref{thm:intro-floor} at
$\zeta=2/3$, the case of pair-uniform factor laws. Laws adapted to the joins lower the ratio on
decompositions with bipartite atoms to $7/5$, and to $43/31$ under the conditions of
Theorem~\ref{thm:intro-bipartite}.}
\label{fig:ratio-landscape}
\end{figure}

\subsection{The largest star law on \texorpdfstring{$C_7^2$}{C7 squared}}\label{subsec:c72-zeta}

For an atom $H$ let $\zeta_{\max}(H)$ be the largest $\zeta$ for which $H$ has a
random even set with star law $S(\zeta)$ at every vertex. The set of such $\zeta$
is an interval containing $\frac12$, by mixing with $U$, and $\zeta_{\max}(H)=\frac23$
exactly when $H$ has a pair-uniform factor law.

\begin{proposition}\label{prop:c72-zeta}
$\zeta_{\max}(C_7^2)=\frac{32}{49}$.
\end{proposition}

\begin{proof}
Use the automaton above with $n=7$, and let $\lambda,\sigma,\chi,\varepsilon$ be the
numbers of vertices of an even set in the classes same length, same side, crossed,
and empty or full. If the arc multiset of a closed walk contains the simple cycles
$[\mathsf S],[\mathsf B],[\mathsf{AC}],[\mathsf{ABC}],[\mathsf{SAC}],[\mathsf{SABC}]$
with multiplicities $s,b,c_1,c_2,c_3,c_4$, then
\[
 \chi=2c_3+2c_4,\qquad \varepsilon=b+c_1+c_3,\qquad
 s+b+2c_1+3c_2+3c_3+4c_4=7 .
\]
Hence $\chi-2\varepsilon=2c_4-2b-2c_1\le2c_4\le2$, because $4c_4\le7$. This holds for
every even set, both parities included. Under a law with star law $S(\zeta)$ at
every vertex, $\mathbb{E}\chi=7\cdot\frac\zeta2$ and
$\mathbb{E}\varepsilon=7(1-\frac32\zeta)$, so
$\frac72\zeta\le2+14-21\zeta$, that is, $\zeta\le\frac{32}{49}$.

For the lower bound take the closed walks
$\mathsf{SSSSABC}$, $\mathsf{SABCSAC}$ and $\mathsf{SABCABC}$ with probabilities
$\frac57,\frac17,\frac17$. Their counts $(\lambda,\sigma,\chi,\varepsilon)$ are
$(3,2,2,0)$, $(0,2,4,1)$ and $(1,4,2,0)$, with averages
$(\frac{16}7,\frac{16}7,\frac{16}7,\frac17)$. A uniform rotation and a fair complement
give each pairing probability $\frac{16}{49}=\frac\zeta2$ and each of the empty and
full stars probability $\frac1{98}=o(\frac{32}{49})$ at every vertex.
\end{proof}

The value lies strictly between $\frac{19}{29}$ and $\frac{11}{17}$; in particular
$C_7^2$ does not admit $S(\frac{19}{29})$. Were $C_7^2$ treated through
Theorem~\ref{thm:curve} instead of Proposition~\ref{prop:c72}, it would cost the
ratio $\rho(\frac{32}{49})=\frac{56}{39}$. The separate law of
Proposition~\ref{prop:c72} is what keeps it at $\frac{10}7$.

\subsection{Atoms that are bipartite after deleting a vertex}\label{subsec:apex}

\begin{definition}\label{def:apex}
An atom $H$ is \emph{apex-over-bipartite} if it has a vertex $v$ such that $H-v$ is
bipartite.
\end{definition}

\begin{theorem}\label{thm:apex}
Let $H$ be an apex-over-bipartite atom of odd order $n$, with $H-v$ bipartite.
\begin{enumerate}
\item[(a)] Both sides of $H-v$ have $\frac{n-1}2$ vertices, and each contains exactly
two neighbours of $v$.
\item[(b)] Let $a,b$ be the neighbours of $v$ on one side and $c,d$ those on the
other, and let $\pi^*=\{va,vb\,|\,vc,vd\}$. Every even set $A$ of $H$ satisfies
\[
 \mathbf{1}[A\text{ is in class }\pi^*\text{ at }v]\le
 \bigl|\{w\ne v:\ A\text{ is empty or full at }w\}\bigr| .
\]
In particular no $2$-factor of $H$ is in class $\pi^*$ at $v$, and $H$ has no
pair-uniform factor law.
\item[(c)] $\zeta_{\max}(H)\le\dfrac{2n-2}{3n-2}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $S,T$ be the sides and $p_S,p_T$ the numbers of neighbours of $v$ in them.
Counting the edges between $S$ and $T$ gives $4|S|-p_S=4|T|-p_T$ with
$p_S+p_T=4$, so $p_S-p_T\in\{-4,0,4\}$. If all four neighbours were on one side,
$H$ would be bipartite with sides of equal size, of even order. Hence
$p_S=p_T=2$ and $|S|=|T|$.

(b) Put $R=S\cup\{v\}$, where $S$ contains $a,b$. The only edges inside $R$ are
$va$ and $vb$, and there are none inside $T$. For an even set $A$ write
$\deg_A(w)=2+\delta_w$ with $\delta_w\in\{-2,0,2\}$. Summing degrees over $R$ and
subtracting the sum over $T$ cancels every edge between $R$ and $T$, so
\[
 2\bigl(\mathbf{1}[va\in A]+\mathbf{1}[vb\in A]\bigr)
 =2\bigl(|R|-|T|\bigr)+\sum_{w\in R}\delta_w-\sum_{w\in T}\delta_w
 =2+\sum_{w\in R}\delta_w-\sum_{w\in T}\delta_w .
\]
If $A$ is in class $\pi^*$ at $v$, then $\delta_v=0$ and the left side is $0$ or
$4$, so $\sum_{w\ne v}|\delta_w|\ge2$. Since $|\delta_w|=2$ exactly when $A$ is
empty or full at $w$, the inequality follows. A $2$-factor has all $\delta_w=0$.

(c) Under a law with star law $S(\zeta)$ the left side has mean $\frac\zeta2$ and
each indicator on the right has mean $1-\frac32\zeta$. So
$\frac\zeta2\le(n-1)(1-\frac32\zeta)$, which rearranges to the bound.
\end{proof}

The bound is $\frac{16}{25}$ for $n=9$ and $\frac{20}{31}$ for $n=11$, and it tends to
$\frac23$ from below. Exact linear programs over the even sets of the smallest
members of the family indicate that it is attained for $n=9$ and $n=11$; we do not
use this. Figure~\ref{fig:apex-bipartite-A9} shows the case $n=9$. The family is
infinite.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[
  x=.079\linewidth,y=.94cm,line cap=round,line join=round,font=\small,
  bip/.style={draw=black!38,line width=.55pt},
  portS/.style={draw=teal!68!black,line width=1.45pt},
  portT/.style={draw=black!85,line width=1.20pt},
  apex/.style={draw=teal!68!black,fill=white,circle,inner sep=0pt,minimum size=6.2pt,line width=1.1pt}]

  % --- Panel (a): Exact 9-vertex simple quartic atom A_9 ---
  \begin{scope}[shift={(-3.05,0)}]
    \node at (0,2.88) {(a)\enspace The $9$-vertex atom $A_9$};

    % Subtle shading for S and T
    \fill[teal!6,rounded corners=5pt] (-2.28,-2.12) rectangle (-1.02,1.18);
    \fill[black!5,rounded corners=5pt] (1.02,-2.12) rectangle (2.28,1.18);

    % Vertices: apex v; S = {a, b, s1, s2}; T = {c, d, t1, t2}
    \coordinate (v)  at (0,2.10);
    \coordinate (a)  at (-1.52,0.78);
    \coordinate (b)  at (-1.52,-0.02);
    \coordinate (s1) at (-1.52,-0.88);
    \coordinate (s2) at (-1.52,-1.68);
    \coordinate (c)  at (1.52,0.78);
    \coordinate (d)  at (1.52,-0.02);
    \coordinate (t1) at (1.52,-0.88);
    \coordinate (t2) at (1.52,-1.68);

    % Exact 14 bipartite edges of K_{4,4} - {ad, bc}
    \draw[bip] (a)--(c) (a)--(t1) (a)--(t2);
    \draw[bip] (b)--(d) (b)--(t1) (b)--(t2);
    \draw[bip] (s1)--(c) (s1)--(d) (s1)--(t1) (s1)--(t2);
    \draw[bip] (s2)--(c) (s2)--(d) (s2)--(t1) (s2)--(t2);

    % Four apex port edges: {va, vb} in teal, {vc, vd} in black
    \draw[portS] (v)--(a);
    \draw[portS] (v) .. controls (-0.65,1.25) and (-1.05,0.58) .. (b);
    \draw[portT] (v)--(c);
    \draw[portT] (v) .. controls (0.65,1.25) and (1.05,0.58) .. (d);

    % Draw vertices
    \foreach \p in {a,b,s1,s2,c,d,t1,t2} \fill (\p) circle (2pt);
    \node[apex] at (v) {};
    \node[above=3pt] at (v) {$v$};

    \node[left=3pt,font=\footnotesize] at (a) {$a$};
    \node[left=3pt,font=\footnotesize] at (b) {$b$};
    \node[left=3pt,font=\footnotesize] at (s1) {$s_1$};
    \node[left=3pt,font=\footnotesize] at (s2) {$s_2$};
    \node[right=3pt,font=\footnotesize] at (c) {$c$};
    \node[right=3pt,font=\footnotesize] at (d) {$d$};
    \node[right=3pt,font=\footnotesize] at (t1) {$t_1$};
    \node[right=3pt,font=\footnotesize] at (t2) {$t_2$};

    \node[font=\footnotesize,text=teal!68!black] at (-1.65,-2.45) {$S$ ($|S|=4$)};
    \node[font=\footnotesize] at (1.65,-2.45) {$T$ ($|T|=4$)};
    \node[font=\footnotesize] at (0,-2.98) {$A_9 - v \cong K_{4,4} - \{ad,\,bc\}$};
  \end{scope}

  % Vertical panel divider
  \draw[black!25] (0,-3.22)--(0,3.05);

  % --- Panel (b): Parity obstruction on R = S U {v} vs L = T ---
  \begin{scope}[shift={(3.05,0)}]
    \node at (0,2.88) {(b)\enspace Parity lock on $R=S\cup\{v\}$ vs.\ $L=T$};

    % Shaded region R = S U {v} (5 vertices) and L = T (4 vertices)
    \fill[teal!7,rounded corners=6pt] (-2.38,-1.35) rectangle (-0.36,2.15);
    \fill[black!5,rounded corners=6pt] (0.76,-1.35) rectangle (2.38,1.50);

    % R vertices
    \coordinate (rv)  at (-1.37,1.62);
    \coordinate (ra)  at (-1.88,0.62);
    \coordinate (rb)  at (-0.86,0.62);
    \coordinate (rs1) at (-1.88,-0.55);
    \coordinate (rs2) at (-0.86,-0.55);

    % L vertices
    \coordinate (lc)  at (1.57,1.02);
    \coordinate (ld)  at (1.57,0.34);
    \coordinate (lt1) at (1.57,-0.34);
    \coordinate (lt2) at (1.57,-1.02);

    % Schematic crossing band E(R,L) (16 edges: 14 in E(S,T) + vc, vd)
    \draw[portT] (rv) .. controls (-0.15,1.62) and (0.65,1.32) .. (lc);
    \draw[portT] (rv) .. controls (-0.05,1.28) and (0.72,0.68) .. (ld);
    \draw[black!35,line width=.7pt] (-0.36,0.18)--(0.76,0.18);
    \draw[black!35,line width=.7pt] (-0.36,-0.18)--(0.76,-0.18);
    \draw[black!35,line width=.7pt] (-0.36,-0.54)--(0.76,-0.54);
    \node[font=\scriptsize,align=center] at (0.20,-0.96) {$E(S,T)$\\[-1pt]cancels};

    % Two internal edges of E(R): va, vb
    \draw[portS] (rv)--(ra) (rv)--(rb);

    % Vertices in Panel (b)
    \foreach \p in {ra,rb,rs1,rs2,lc,ld,lt1,lt2} \fill (\p) circle (2pt);
    \node[apex] at (rv) {};
    \node[above=2pt,font=\footnotesize] at (rv) {$v$};
    \node[below=2pt,font=\footnotesize] at (ra) {$a$};
    \node[below=2pt,font=\footnotesize] at (rb) {$b$};
    \node[below=2pt,font=\footnotesize] at (rs1) {$s_1$};
    \node[below=2pt,font=\footnotesize] at (rs2) {$s_2$};
    \node[right=3pt,font=\footnotesize] at (lc) {$c$};
    \node[right=3pt,font=\footnotesize] at (ld) {$d$};
    \node[right=3pt,font=\footnotesize] at (lt1) {$t_1$};
    \node[right=3pt,font=\footnotesize] at (lt2) {$t_2$};

    % Region captions
    \node[font=\scriptsize,text=teal!68!black] at (-1.38,-1.70) {$R=S\cup\{v\}$ ($|E(R)|=2$)};
    \node[font=\scriptsize] at (1.58,-1.70) {$L=T$ ($E(L)=\varnothing$)};

    % Parity lock equations
    \node[font=\footnotesize] at (0,-2.35)
      {$|A\cap\{va,vb\}|-1 = \tfrac{1}{2}\Bigl(\sum_{w\in R}\delta_w - \sum_{w\in L}\delta_w\Bigr)$};
    \node[font=\footnotesize,text=teal!68!black] at (0,-2.98)
      {$I_{\pi^*}(A,v)\le \sum_{w\neq v}I_0(A,w)\;\Longrightarrow\;\zeta_{\max}(A_9)\le\tfrac{16}{25}$};
  \end{scope}
\end{tikzpicture}
\caption{The smallest odd apex-over-bipartite atom $A_9$ and its parity obstruction to
pair-uniform $2$-factors. In (a), deleting the apex $v$ leaves the bipartite graph
$K_{4,4}-\{ad,bc\}$ on $(S,T)$, with two apex ports $\{va,vb\}$ (teal) in $S$ and two
ports $\{vc,vd\}$ (black) in $T$. In (b), setting $R=S\cup\{v\}$ and $L=T$ leaves $E(L)=\varnothing$
and $E(R)=\{va,vb\}$; writing $\deg_A(w)=2+\delta_w$ cancels all edges of $E(R,L)$ and forces
any even subgraph selecting the pairing $\pi^*=\{\{va,vb\},\{vc,vd\}\}$ at $v$ to give at
least one other vertex degree $0$ or $4$, capping every symmetric star law at $\zeta\le 16/25$.}
\label{fig:apex-bipartite-A9}
\end{figure}

\begin{proposition}\label{prop:apex-examples}
Let $B$ be a bipartite atom and let $ac$ and $bd$ be two edges of $B$ without a
common end. Delete them and add a new vertex $v$ adjacent to $a,b,c,d$. The result
is an apex-over-bipartite atom of order $|V(B)|+1$. The graphs $K_{4,4}$ and
$C_4\square C_h$ with $h\ge4$ even are bipartite atoms. Consequently there are
apex-over-bipartite atoms of odd order $9$ and of every order $4h+1$ with $h\ge4$
even. Up to isomorphism, the one of order nine is the only apex-over-bipartite
atom of odd order less than eleven.
\end{proposition}

\begin{proof}
The new graph $H$ is simple and $4$-regular, and $H-v$ is $B$ minus two edges,
hence bipartite. Let $\delta_H(X)$ be a proper cut and $X'=X\setminus\{v\}$,
$Y'=V(B)\setminus X'$. Every edge of $B$ other than $ac,bd$ that crosses $(X',Y')$
crosses in $H$, and if $ac$ crosses $(X',Y')$, exactly one of $va,vc$ crosses in
$H$; the same holds for $bd$. Hence $d_H(X)\ge d_B(X')$, which is at least six when
$|X'|,|Y'|\ge2$. Otherwise one shore of the cut is $\{v,u\}$ for a vertex $u$, and
$d_H(\{v,u\})\ge8-2=6$.

In $K_{4,4}$ a set of $s\le4$ vertices spans at most $\lfloor s^2/4\rfloor$ edges, so
a proper cut has at least $4s-2\lfloor s^2/4\rfloor\ge6$ edges. In $C_4\square C_h$,
call the copies of $C_4$ rows and the four copies of $C_h$ columns; each label
lies in exactly one row or column, every row meets every column, and a cycle that
meets both shores of a cut contributes at least two edges to it. If no column meets
both shores, every row does, and the cut has at least $2h\ge8$ edges; if no row
does, all four columns do, giving eight. Otherwise at least one row and one column
meet both shores, and the cut has at least six edges unless exactly one row
$\varrho$ and one column $\gamma$ do. In that case all other rows and columns lie on
one side, because each of the other rows meets each of the other columns, so the
other side is the single vertex $\varrho\cap\gamma$. So proper cuts have at least six
edges.

Finally, let $H$ have odd order $n$. By (a) of Theorem~\ref{thm:apex} each side of
$H-v$ has $k=\frac{n-1}2$ vertices. Every vertex of $H-v$ has at least three
neighbours on the other side, so $k\ge3$, and then a vertex that is not a neighbour
of $v$ has four, so $k\ge4$. For $k=4$, the four vertices of $H-v$ that
are not neighbours of $v$ are adjacent to the whole other side, and the four
neighbours of $v$ each miss exactly one vertex of the other side, which is
therefore one of the two neighbours of $v$ there. So $H-v$ is $K_{4,4}$ minus a
perfect matching between the two pairs of neighbours of $v$, and $H$ is the graph
obtained from $K_{4,4}$ above.
\end{proof}

Although apex-over-bipartite atoms of odd order have no pair-uniform factor
law, they do not obstruct the ratio $\frac{10}7$ itself.
The obstruction in Theorem~\ref{thm:apex}(b) is a parity identity over all
vertices of $H$. Spreading the defect that it forces uniformly over all stars,
as Theorem~\ref{thm:curve} requires, costs the ratio
$\rho(\frac{2n-2}{3n-2})>\frac{10}7$. Section~\ref{sec:atom-tests} instead uses a
law that is exceptional only at the vertex $v$, and recovers $\frac{10}7$ for all
these atoms (Theorem~\ref{thm:atom-tests}).

\section{Compatible pairings and bipartite atoms}\label{sec:bipartite}

This section proves Theorems~\ref{thm:intro-bipartite}
and~\ref{thm:intro-floor}. We work with the reduced decomposition of
Section~\ref{subsec:decomposition}, whose pieces are atoms and doubled
cycles (Definition~\ref{def:doubled-cycle}) and in which every join
between two doubled cycles is transverse: their natural pairings
disagree. On bipartite atoms we replace the common symmetric star law by
laws that depend on the joins.

Colour the edges of each simple atom red and blue, with two of each
colour at every vertex. The \emph{type} of a vertex is its pairing into
like colours. A family of such colourings is \emph{compatible} if the
types agree at each direct join of atoms and the type differs from the
natural pairing at each join to a doubled cycle. Comparisons use the
bijection of the four labels at the join. No names of colours need be
transmitted.

\begin{theorem}[Bipartite atoms]\label{thm:bipartite}
If all simple atoms in the decomposition are bipartite, there is a
distribution on tours of $H$ with mean multiplicity at most $7/10$
on every label. The same conclusion holds for any compatible family
with no monochromatic triangle. The metric ratio is at most $7/5$.
\end{theorem}

\begin{theorem}[Long monochromatic circuits]\label{thm:long-circuits}
Suppose there is a compatible family in which every monochromatic
circuit has length at least five. Suppose also that no doubled triangle
in the reduced tree has three atom neighbours. Then the mean multiplicity
can be bounded by $43/62$ per label, giving ratio $43/31$.
In particular the circuit condition holds for bipartite atoms of girth
at least six.
\end{theorem}

\subsection{Transmitting a forbidden pairing}

\begin{lemma}\label{lem:two-offers}
In a bipartite quartic graph prescribe one forbidden type at each
vertex other than $v$. At least two types at $v$ extend to balanced
colourings avoiding all the prescriptions. One may therefore forbid
one type at every vertex.
\end{lemma}
\begin{proof}
Split every prescribed vertex into two visits of degree two, one for
each block of the forbidden pairing. Opposite colours at each visit
are precisely the required condition. Open the four ends at $v$.
The resulting circuits and the two paths between open ends have even
length, since each projects to a closed walk in the bipartite graph.
Alternate colours on them. The two ends of each path have opposite
colours. By choosing the first colours independently we obtain both
types different from the pairing of the path ends.
\end{proof}

Delete the cycle nodes from the tree, leaving a prohibition at each
incident atom vertex. Root each tree of atoms separately. From a child
to its parent send the set of types at the parent join that can be
realized throughout the child's subtree. A leaf offers at least two
types by Lemma~\ref{lem:two-offers}. If every child offers at least two,
each excludes at most one type at a distinct vertex. Add an arbitrary
prohibition wherever needed except at the outgoing join. The lemma
again gives two offers. At the root it gives a colouring satisfying all
incoming constraints. Choose witnessing colourings down the tree.
This induction places no bound on depth or on the number of direct
joins. Bipartiteness excludes monochromatic triangles. Conversely, on
an odd circuit, forbidding the type that pairs the circuit edges at
each vertex would force alternation around the circuit. Thus the
universal assertion of the lemma characterizes bipartiteness.

\subsection{The atom estimate}

Purchases are controlled by Proposition~\ref{prop:completion}: it is
enough to bound the expected component excess on every partition into
connected parts by $\beta$ times the number of crossing labels.
We give the calculation also for circuits of length at least three.
Write $Y$ for a fair choice between the colour classes. Take a mixture
$X=(1-y)U+yY$, where $U$ is uniform on $\mathcal C(H)$ within the
piece. The parameters are
\[
\begin{array}{c|cccc}
 g& y&z=(1+y)/2&\beta=(1-z)/4&\rho=2-z\\ \hline
 3&1/7&4/7&3/28&10/7\\
 4&1/5&3/5&1/10&7/5\\
 5&7/31&19/31&3/31&43/31
\end{array}
\]
Here $g$ is a lower bound on the lengths of both colours' circuits.

Fix a vertex $r$ and partition the graph off $r$ into connected parts.
Adjoin $\{r\}$ to obtain $P$, put $J=H/P$, $p=|V(J)|$ and
$m=|E(J)|$. Write $D_\mu=\mathbb E_\mu[\kappa(P,A)-1]$.
There are $m-4$ crossing labels off $r$. If $c$ counts the projected
components off $r$, Lemma~\ref{lem:root-deletion} gives
$\mathbb E_X(c-1)\le D_X$.
The inner one-part test is automatic. For $p\ge3$ we prove
\begin{equation}\label{eq:colour-budget}
                         D_X\le\beta(m-4).
\end{equation}

There are $l$ light parts (singletons) and $t$ heavy parts. The
latter have even degrees $d\ge6$ by the atom cut condition. Pay $1/g$
at a light and, at a heavy of selected degree $f$, pay
\[
                     \max\{1/2,1-f/(2g)\}.
\]
A component consisting of lights is an original circuit. Two heavies
pay for a component between them. With just one heavy, its $f$ selected
incidences require at least $f/2$ lights, which supply the balance.
The two charges at a heavy for complementary colours sum to at most
$3/2$. Indeed, if both exceed $1/2$ their sum is $2-d/(2g)\le7/5$.
Consequently
\begin{equation}\label{eq:colour-factor}
                         D_Y\le l/g+3t/4-1.
\end{equation}

For $p\ge4$ we use the uniform bound of
Corollary~\ref{cor:uniform-quotient} in the form
\[
 D_U\le-5/16+\sum_{v\in V(J)}u'_{d_v},\qquad
 u'_4=3/16,\quad u'_6=5/32,\quad
 u'_d=d/32+2^{\lfloor d/4\rfloor-d}\quad(d\ge8).
\]
The following table multiplies the two estimates by $a,b$ so that
$(a+b)X=aU+bY$. The entries are costs per vertex and the constant
subtracted. The target is $c_g(m-4)$.
\[
\begin{array}{c|rr|ccc|cc}
g&a&b&4&6&d\ge8\ \text{(upper bound)}&5a/16+b&c_g\\ \hline
3&6&1&35/24&27/16&3d/16+27/32&23/8&3/4\\
4&4&1&1&11/8&d/8+13/16&9/4&1/2\\
5&24&7&59/10&9&3d/4+45/8&29/2&3
\end{array}
\]
Indeed the last degree column uses isolation probability at most
$1/64$. Each cost is at most $c_gd/2$, with at least $1/24$ to spare
per vertex in the first row. There $p/24\ge1/8$ covers the shortfall
in the constant. In the other rows the subtraction is at least $4c_g$.
Summing degrees proves \eqref{eq:colour-budget}. In particular the
degree-six charge in the last row uses the full allowance.

At $p=3$ the root is light and there cannot be three lights. The uniform
excess is at most the expected number of isolates. Their probabilities
are $1/8$ at lights and at most $1/32$ at heavies, by parity routing
to the components of the exterior. With two lights, each reaches the
heavy in either colour since the lights share at most one edge.
Thus $(D_U,D_Y)\le(9/32,0)$ coordinatewise and $m\ge7$. With one
light the bounds are $(6/32,1)$ and $m\ge8$. Substitution gives
$aD_U+bD_Y\le c_g(m-4)$ in all three rows.

\subsection{Filling the cycles}

For a complement-invariant even star let $q_i$ be the probability of
odd parity on a block of pairing $i$. Both blocks have the same parity.
The probability of selecting a block of $i$ is
$(q_1+q_2+q_3)/2-q_i$, counting its two blocks together. The remaining
mass goes to the empty and full patterns. Complementation halves each
class, so the triple determines the entire law. For $X$ the entry at
the type is $1-z$, and the others are $z$.

Give the natural pairing at every cycle position the value $z$.
Write $a_i,b_i$ for the two transverse entries at position $i$, in an
arbitrary fixed order. At an atom join use $z,1-z$ in the order
specified by the atom. At a surviving vertex use $1/2,1/2$. At a
cycle join assign $z$ to both natural pairings and $1/2$ to the third.
These prescriptions agree across every join.

All links of a doubled cycle have the same parity in an even set.
With probability $1-z$ make every link full or empty. Both transverse
bits then indicate a change of status. With probability $z$ select
one label per link. The transverse bits are now opposite. The necessary
conditional probabilities of a change in the first case and of a one
in the first transverse bit in the second case are
\[
        d_i=\frac{a_i+b_i-z}{2(1-z)},\qquad
        f_i=\frac{a_i-b_i+z}{2z}.
\]
The changes must sum to zero modulo two. In the odd case number the
labels at each link by $0,1$. The first transverse bit is the sum of
the two neighbouring choices modulo two plus a fixed bit. Thus just
one total parity is prescribed in either case. Once it is met, a fair
initial choice propagates around the cycle and gives complement symmetry.

For three bits with even total and means $x_1,x_2,x_3$, give the
outcome supported on $i,j$ mass $(x_i+x_j-x_k)/2$ and the zero vector
mass $1-\sum_i x_i/2$. Flipping one bit and its target mean treats
odd total. These masses are nonnegative for either parity if all means
lie in $[1/3,2/3]$, or if $\sum_i|x_i-1/2|\le1/2$. For a longer list
use the first two means with a fair auxiliary bit, then that bit with
the remaining means. Prescribe parities whose sum is the required parity,
couple on the auxiliary bit and discard it. Iterating gives triples
with at most two original entries each.

For $g=3,4$ the changes have probabilities $1/2$ or $1/[4(1-z)]\le5/8$.
The deviations of $f_i$ from $1/2$ are at most $(2z-1)/(2z)\le1/6$.
For $g=5$, $1/2\le d_i\le31/48$ and the deviations are $7/38$ at an
atom, $7/76$ at a cycle and zero at an actual vertex. On a doubled
triangle their sum is at most $35/76$ by hypothesis. In the longer
cycles each auxiliary triple has sum at most $14/38$. This proves
feasibility, including the parity determined by the label identifications.

\begin{proof}[Completion of the two theorems]
Root the decomposition at a piece with a surviving vertex and use it
as local root. Elsewhere use the parent join as root. On atoms the
completion of Proposition~\ref{prop:completion}, applied to \eqref{eq:colour-budget} off the
root buys each inner label with probability at most $\beta$. Double
the purchases. The resulting mean load is at most $1/2+2\beta=\rho/2$.
On a cycle the inner links form a path. Double a fair label on each
empty inner link. Its mean load per label is
$1/2+(1-z)/2=1-z/2$.

Sample down the tree conditional on the exact four selected bits at
each join. Equality of star laws preserves the marginal law of each
piece. Keep the parent multiplicities on the shared labels and the
child multiplicities on its inner labels. Substitution of a connected
interior preserves connectivity off the top root, and all added copies
occur in pairs. The top root is empty with probability $(1-y)/8$ on
an atom and $(1-z)/4$ on a cycle. In that event double one fair root
label, giving mean load at most $1/2+1/16$ there. This yields a connected
spanning even multiset. Summing over the $2x_e$ copies of an edge gives
mean multiplicity at most $\rho x_e$. Some outcome has cost at most
$\rho c^\top x$, and shortcutting its Euler tour gives the metric claim.
\end{proof}

\subsection{Sparse joins between atoms}

Bipartiteness was used only to transmit prohibitions through an atom.
When an atom has few joins this can be done without it.

\begin{proposition}[Sparse joins]\label{prop:sparse-joins}
Suppose that in each atom of the reduced decomposition, splitting all join
vertices into two visits of degree two along any prescribed pairings
leaves a connected graph. Then the ratio is at most $10/7$, and at most
$7/5$ if every atom is triangle-free. The hypothesis holds for an atom
with at most two joins, and for an atom whose join vertices are pairwise
nonadjacent and have a connected complement.
\end{proposition}
\begin{proof}
Split each child join along a forbidden pairing as above, and try the
three splittings of the parent join in turn. The resulting graph is
connected and Eulerian with $2|V(H)|$ edges for an atom $H$. Alternate
colours along an Euler circuit. This gives a balanced colouring in which
the type at every split vertex differs from the pairing used there. The
type obtained at the parent differs from the splitting tried, so the three
trials give at least two types. At the root one trial suffices. The
transmission argument above now gives a compatible family. Monochromatic
circuits have length at least three, and at least four in triangle-free
atoms, so the rows $g=3$ and $g=4$ apply.

If the join vertices are pairwise nonadjacent with connected complement,
each visit has its neighbours in that complement. If there are at most two
joins, their deletion leaves a connected graph, as noted after
Definition~\ref{def:atom}, and each visit has two distinct neighbours, at
most one of which is the other join vertex.
\end{proof}

\subsection{The symmetric restriction}

\begin{theorem}[Sharp floor for symmetric stars]\label{thm:symmetric-floor}
Consider rooted constructions using a common base star law $S(z)$,
agreeing on shared labels, and connecting each punctured piece by
additions in pairs. A guarantee valid on arbitrary decomposition trees
under these restrictions requires $\rho\ge10/7$. The obstruction is
sharp already on a doubled triangle.
\end{theorem}
\begin{proof}
On a doubled triangle the odd sector has probability $z$. At a position
the transverse entries sum to $2z$. The odd sector contributes $z$ to
this sum, so a change of full or empty status has unconditional probability
$z/2$. There are at most two changes in the even sector. Hence
$3z/2\le2(1-z)$, or $z\le4/7$. After removing the root, the remaining
link must carry at least one copy in the odd sector and at least two
in the even sector. Its two label bounds therefore give
$\rho\ge2-z\ge10/7$.

At equality choose independent fair labels on the links in the odd
sector. In the even sector choose two change positions uniformly and
start fairly. Both transverse entries are then $2/7+(3/7)(2/3)=4/7$.
Doubling as above attains the bound on the inner link. The same
symmetric law can be used throughout the decompositions admitting the
pair-uniform construction. The lower bound concerns this local
completion rule only.
\end{proof}

\section{Uniform excess and necklaces}\label{sec:uniform-excess}

This section proves Theorem~\ref{thm:intro-uniform} and then uses the
uniform estimates for a class of points on which the ratio $10/7$ holds
with no condition on the atoms. We use the bundles, necklaces and reduced
partitions of Definition~\ref{def:bundle}. We say a bundle survives if both
labels cross $P$, even if their ends are separated within a shore.
Write $J=H/P$, $p=|V(J)|$, $m=|E(J)|$, and
\[
 D_U(P)=\mathbb E_U[\kappa(P,A)-1],\qquad
 H_U(H)=\sup_{P}\frac{D_U(P)}m ,
\]
where the supremum uses nontrivial reduced partitions, with
value zero if there are none.

\begin{theorem}[Reduced uniform excess]\label{thm:reduced-uniform}
For every loopless quartic $4$-edge-connected multigraph and every
reduced partition with $p\ge3$,
\[
                    D_U(P)\le\frac{13}{128}m-\frac{13}{32}.
\]
If $J$ has a four-cut with two nonsingleton shores, the subtraction
can be increased to $15/32$. The supremum of $H_U(H)$ is $13/128$,
even over simple graphs.
\end{theorem}

In a \emph{flat simple necklace} the beads form a path of single
vertices joined consecutively by doubled links, with an end bundle
into a hub at each end. There is at least one doubled link. The hubs
are the connected components after removing the beads, and each end
bundle enters a single hub. We call the instance flat when all its
necklaces have this form with disjoint bead paths. In the single-atom
flat case every four-cut with nonsingleton shores cuts off an interval
of beads of one necklace.

\begin{theorem}[Flat cases]\label{thm:flat-uniform}
If at most two bundles of each necklace survive and $p\ge3$, then
\[
                     D_U(P)\le\frac{37}{384}m-\frac9{32}.
\]
This applies to every reduced partition of a flat instance.
In the single-atom flat case such a partition satisfies
\[
          D_U(P)\le\frac3{32}m-\frac5{16}
                     -\sum_{v:\ d_v\ge6}\frac{d_v-2}{64},
              \qquad d_v=\deg_J(v).
\]
All three slope bounds hold without the subtractions for $p=2$.
\end{theorem}

\subsection{What a join preserves}

By Lemma~\ref{lem:projection}, contraction of connected parts sends $U$ to
the uniform law on $\mathcal C(J)$. In particular $D_U(P)=2^{1-m}$ for two
parts, proving the assertions for $p=2$. For any graph $G$ under
consideration let $C(G)$ denote the uniform expected number of components
containing an edge. At a degree-four vertex $v$ condition on all four
ports being selected. After deletion of $v$, each component meeting
these ports receives an even number of them. Let $s_{G,v}(\pi)$ be the
conditional probability of two such components with the specified
pairing $\pi$ of the ports. Write $s_*(G)$ for the maximum over $v,\pi$,
or zero if there is no degree-four vertex.

\begin{lemma}\label{lem:uniform-join}
If $G$ is the join of Eulerian $4$-edge-connected graphs $G_1,G_2$
at degree-four vertices $v_1,v_2$, then, identifying port names,
\[
 C(G)=C(G_1)+C(G_2)-\frac78+
                  \frac18\sum_\pi s_{G_1,v_1}(\pi)s_{G_2,v_2}(\pi).
\]
\end{lemma}
\begin{proof}
Each punctured graph is connected, since two components would need
eight exits. Thus the eight even traces have equal numbers of completions
on either side. Given the trace, the interiors are independent and
uniform. The empty trace costs no component. Each nonempty trace
replaces two components at the caps by one, except when the trace is
full and both sides split it in exactly the same way. In that case
two components remain.
\end{proof}

On a doubled cycle $2C_h$ the odd sector gives one component. In the
even sector the links are independently full or empty with equal
probabilities. Count starts of runs of full links, adding one for the
all-full outcome. Thus
\begin{equation}\label{eq:cycle-count}
 C(2C_h)=\frac12+\frac h8+2^{-h-1},\qquad
 s_{2C_h,v}(\text{natural})=1-2^{2-h}.
\end{equation}
Indeed a full star forces two full links, and a split occurs precisely
when some other link is empty. No other pairing can split.

\subsection{A chain of doubled squares}\label{subsec:square-chain}

Place $L\ge2$ layers of two vertices each between two copies of $K_4$.
Join successive layers by $K_{2,2}$. At each end divide the clique into
two pairs and join the two members of each pair to the corresponding
vertex of the end layer. Equivalently, take two $K_5$ caps and $L$
doubled squares. Use opposite vertices of each square for the joins,
identifying the natural pairings transversely between successive
squares. This gives the stated graph $G_L$, which is simple, quartic
and $4$-edge-connected by the join construction. Its singleton
partition is reduced by simplicity. Each square contributes four
equivalent bundles by lifting its cuts. Its two remaining vertices are
opposite, so reduction need not remove any of these bundles.

There are $2L+8$ vertices and $4L+16$ labels. By
\eqref{eq:cycle-count}, $64C(2C_4)=66$, and $64C(K_5)=63$ since
every nonzero even set there has just one nonempty component. Omitting
the nonnegative pairing terms at the $L+1$ joins gives
\[
 64C(G_L)\ge126+66L-56(L+1)=70+10L.
\]
Add the isolates, each of probability $1/8$, and subtract one. We get
\begin{equation}\label{eq:square-chain}
  \frac{D_U(P)}m\ge\frac{26L+70}{64(4L+16)}
        =\frac1{10}+\frac{4L-324}{640(4L+16)}.
\end{equation}
The lower bound exceeds $1/10$ from $L=82$ onwards and tends to
$13/128$. Thus $H_U\le1/10$ fails in general.

The omitted terms are easy to evaluate. Attach the pieces in order along
the chain. A square whose vertices next to the join are intact splits only
along its natural pairing. Successive natural pairings differ, so a join
of two squares contributes nothing. At either end join $K_5$ splits along
each pairing with probability $1/8$, by
Appendix~\ref{subsec:small-certificates}, and the square splits along its
natural pairing with probability $3/4$, by \eqref{eq:cycle-count}. At the
last join this probability is unchanged: conditioning on a full exposed star
leaves four equally likely full/empty choices on the other two links of the
last square (by equal completion counts in the prefix), of which three force a
split, while in the all-full fourth choice the prefix beyond the last square
could only split along a transverse pairing because $L\ge2$. Each end join
therefore adds
$8\cdot\frac18\cdot\frac34=\frac34$, and for every $L\ge2$
\begin{equation}\label{eq:square-chain-exact}
 64C(G_L)=10L+\frac{143}2,\qquad
 \frac{D_U(P)}m=\frac{52L+143}{512(L+4)} .
\end{equation}
The exact ratio exceeds $1/10$ if and only if $L\ge78$, that is, from $164$
vertices on. An exact transfer-matrix computation, compared with full
enumeration for $L=2,3$, gives the same values; the proof does not use it.
Figure~\ref{fig:doubled-square-chain} shows the construction.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[
  x=.079\linewidth,y=.92cm,line cap=round,line join=round,font=\small,
  edge/.style={draw=black!72,line width=.65pt},
  hi/.style={draw=teal!68!black,line width=1.35pt},
  cut/.style={draw=black!55,dash pattern=on 2.5pt off 2pt,line width=.55pt},
  capv/.style={draw=black,fill=white,circle,inner sep=0pt,minimum size=5.6pt,line width=.85pt}]

  % --- Panel (a): The transverse doubled-square chain G_L ---
  \node at (0,2.78) {(a)\enspace Transverse doubled-square chain $G_L$ ($2L+8$ vertices, $4L+16$ edges)};

  % Subtle highlight around layer 2
  \fill[teal!6,rounded corners=4pt] (-1.75,-0.22) rectangle (-0.70,1.82);

  % Left K_4 cap
  \coordinate (L1) at (-5.20,1.45);
  \coordinate (L2) at (-5.20,0.15);
  \coordinate (L3) at (-4.15,1.65);
  \coordinate (L4) at (-4.15,-0.05);
  \draw[edge] (L1)--(L2)--(L4)--(L3)--(L1) (L1)--(L4);
  \draw[edge,preaction={draw=white,line width=2.8pt}] (L2)--(L3);

  % Layers 1, 2, ..., L-1, L
  \coordinate (u1) at (-2.75,1.45);
  \coordinate (v1) at (-2.75,0.15);
  \coordinate (u2) at (-1.10,1.45);
  \coordinate (v2) at (-1.10,0.15);
  \coordinate (u3) at (1.10,1.45);
  \coordinate (v3) at (1.10,0.15);
  \coordinate (u4) at (2.75,1.45);
  \coordinate (v4) at (2.75,0.15);

  % Right K_4 cap
  \coordinate (R1) at (4.15,1.65);
  \coordinate (R2) at (4.15,-0.05);
  \coordinate (R3) at (5.20,1.45);
  \coordinate (R4) at (5.20,0.15);
  \draw[edge] (R1)--(R2)--(R4)--(R3)--(R1) (R1)--(R4);
  \draw[edge,preaction={draw=white,line width=2.8pt}] (R2)--(R3);

  % Left cap attachments: {L1,L3} -> u1, {L2,L4} -> v1
  \draw[edge] (L1) .. controls (-4.40,1.98) and (-3.35,1.88) .. (u1);
  \draw[edge] (L3)--(u1);
  \draw[edge] (L2) .. controls (-4.40,-0.38) and (-3.35,-0.28) .. (v1);
  \draw[edge] (L4)--(v1);

  % K_{2,2} between layer 1 and layer 2 (highlighted teal on layer 2)
  \draw[hi] (u1)--(u2) (v1)--(v2) (u1)--(v2);
  \draw[hi,preaction={draw=white,line width=2.8pt}] (v1)--(u2);

  % Stubs toward ellipsis from layer 2 and layer L-1
  \draw[hi] (u2)--(-0.42,1.45) (u2)--(-0.42,1.02) (v2)--(-0.42,0.15) (v2)--(-0.42,0.58);
  \draw[edge] (u3)--(0.42,1.45) (u3)--(0.42,1.02) (v3)--(0.42,0.15) (v3)--(0.42,0.58);
  \node at (0,0.80) {$\cdots$};

  % K_{2,2} between layer L-1 and layer L
  \draw[edge] (u3)--(u4) (v3)--(v4) (u3)--(v4);
  \draw[edge,preaction={draw=white,line width=2.8pt}] (v3)--(u4);

  % Right cap attachments: {R1,R3} -> u4, {R2,R4} -> v4
  \draw[edge] (u4)--(R1);
  \draw[edge] (u4) .. controls (3.35,1.88) and (4.40,1.98) .. (R3);
  \draw[edge] (v4)--(R2);
  \draw[edge] (v4) .. controls (3.35,-0.28) and (4.40,-0.38) .. (R4);

  % Vertical dashed 4-cuts framing layer 2
  \draw[cut] (-1.92,-0.45)--(-1.92,2.10);
  \draw[cut] (-0.55,-0.45)--(-0.55,2.10);

  % Vertices
  \foreach \v in {L1,L2,L3,L4,u1,v1,u2,v2,u3,v3,u4,v4,R1,R2,R3,R4}
    \fill (\v) circle (2pt);

  % Labels in Panel (a)
  \node[above=3pt,font=\footnotesize] at (u1) {$u_1$};
  \node[below=3pt,font=\footnotesize] at (v1) {$v_1$};
  \node[above=3pt,font=\footnotesize,text=teal!68!black] at (u2) {$u_2$};
  \node[below=3pt,font=\footnotesize,text=teal!68!black] at (v2) {$v_2$};
  \node[above=3pt,font=\footnotesize] at (u3) {$u_{L-1}$};
  \node[below=3pt,font=\footnotesize] at (v3) {$v_{L-1}$};
  \node[above=3pt,font=\footnotesize] at (u4) {$u_L$};
  \node[below=3pt,font=\footnotesize] at (v4) {$v_L$};
  \node[font=\footnotesize] at (-4.68,-0.62) {$K_4$ cap};
  \node[font=\footnotesize] at (4.68,-0.62) {$K_4$ cap};
  \node[font=\footnotesize,text=teal!68!black] at (-1.10,-0.62) {layer $2$};

  % Excess formula line
  \node[font=\footnotesize] at (0,-1.28)
    {$\dfrac{\mathbb{E}_U[\kappa(G_L)-1]}{4L+16} \ge \dfrac{13L+35}{128(L+4)}
     \quad\Bigl(>\tfrac{3}{32}\text{ for }L\ge 14,\quad >\tfrac{1}{10}\text{ for }L\ge 82,\quad \to\tfrac{13}{128}\Bigr)$};

  % Horizontal divider
  \draw[black!25] (-5.55,-1.88)--(5.55,-1.88);

  % --- Panel (b): Single doubled square 2C_4 and transverse join ---
  \node at (0,-2.35) {(b)\enspace Single doubled-square piece $2C_4$ and transverse $4$-cut splice};

  % Left subdiagram: single 2C_4
  \begin{scope}[shift={(-3.15,-4.22)}]
    \coordinate (wL) at (-1.35,0);
    \coordinate (wR) at (1.35,0);
    \coordinate (ut) at (0,0.92);
    \coordinate (vb) at (0,-0.92);
    \draw[hi] (wL) to[bend left=16] (ut);
    \draw[hi] (wL) to[bend right=16] (ut);
    \draw[hi] (ut) to[bend left=16] (wR);
    \draw[hi] (ut) to[bend right=16] (wR);
    \draw[hi] (wL) to[bend left=16] (vb);
    \draw[hi] (wL) to[bend right=16] (vb);
    \draw[hi] (vb) to[bend left=16] (wR);
    \draw[hi] (vb) to[bend right=16] (wR);
    \fill (ut) circle (2pt);
    \fill (vb) circle (2pt);
    \node[capv] at (wL) {};
    \node[capv] at (wR) {};
    \node[above=3pt,font=\footnotesize] at (ut) {$u_i$};
    \node[below=3pt,font=\footnotesize] at (vb) {$v_i$};
    \node[left=3pt,font=\footnotesize] at (wL) {$w_L$};
    \node[right=3pt,font=\footnotesize] at (wR) {$w_R$};
    \node[font=\footnotesize] at (0,-1.78) {$64\,C(2C_4)=66$};
  \end{scope}

  % Arrow between left and right
  \draw[->,line width=.75pt] (-0.88,-4.22)--(0.45,-4.22);
  \node[above=2pt,font=\scriptsize,align=center] at (-0.22,-4.18) {transverse\\splice};

  % Right subdiagram: two layers spliced transversely into K_{2,2}
  \begin{scope}[shift={(3.15,-4.22)}]
    \coordinate (lu) at (-1.55,0.88);
    \coordinate (lv) at (-1.55,-0.88);
    \coordinate (ru) at (1.55,0.88);
    \coordinate (rv) at (1.55,-0.88);
    \draw[cut] (0,-1.20)--(0,1.22);
    % Natural left pairing: {top two} from lu, {bottom two} from lv
    % Transverse matching: one edge from lu to ru, one from lu to rv; same for lv
    \draw[hi] (lu)--(ru) (lv)--(rv) (lu)--(rv);
    \draw[hi,preaction={draw=white,line width=3pt}] (lv)--(ru);
    % Outer stubs
    \draw[edge] (lu)--(-2.15,1.08) (lu)--(-2.15,0.68);
    \draw[edge] (lv)--(-2.15,-0.68) (lv)--(-2.15,-1.08);
    \draw[edge] (ru)--(2.15,1.08) (ru)--(2.15,0.68);
    \draw[edge] (rv)--(2.15,-0.68) (rv)--(2.15,-1.08);
    \foreach \v in {lu,lv,ru,rv} \fill (\v) circle (2pt);
    \node[above=3pt,font=\footnotesize] at (lu) {$u_i$};
    \node[below=3pt,font=\footnotesize] at (lv) {$v_i$};
    \node[above=3pt,font=\footnotesize] at (ru) {$u_{i+1}$};
    \node[below=3pt,font=\footnotesize] at (rv) {$v_{i+1}$};
    \node[font=\footnotesize] at (0,-1.78) {bundles cross $\Rightarrow K_{2,2}$ (simple)};
  \end{scope}
\end{tikzpicture}
\caption{The chain $G_L$, whose uniform excess per label tends to the supremum $13/128$.
In (a), two $K_4$ caps bound $L$ two-vertex layers linked by $K_{2,2}$ interfaces. Omitting
the end-join terms gives the lower bound $(13L+35)/(128(L+4))$, which exceeds $1/10$ for
$L\ge 82$; the exact value \eqref{eq:square-chain-exact} exceeds $1/10$ for $L\ge78$. In (b),
$G_L$ arises by joining $L$ doubled squares $2C_4$ transversely, so that the natural pairings
disagree at each inter-square join. The graph is simple and its singleton partition is reduced.}
\label{fig:doubled-square-chain}
\end{figure}

This is a failure of the uniform test and not of the ratio. For example, choose
independently a fair perfect matching at each layer interface and one fair
attachment from each end pair to give two paths between the cliques. In each
clique join their ends by a spanning path, ordering the other two vertices
fairly and independently. This produces a Hamilton cycle
with every label fair. Each within-pair edge occurs in one of the two
orders, and the four cross-pair edges are symmetric with total mean two.

\subsection{The quotient tree}

Work in the Eulerian $4$-edge-connected graph $J$. Split at four-cuts
with two nonsingleton shores. Each shore is connected, since otherwise
it needs eight exits. The two contractions have smaller order and
preserve the cut bound. The joins form a tree, each existing cap
surviving in just one daughter. Combine doubled cycles with agreeing
natural pairings as in Section~\ref{sec:bipartite}. Before combination
the only quartic terminal piece of order three is a doubled triangle.
Call the remaining pieces other than doubled cycles \emph{cores}.
Every four-cut of a core isolates a degree-four vertex. A quartic core
is a simple atom, since a parallel pair would give a cut of size at most
four around its ends. In a core, light means degree four and heavy means
degree at least six. A position reserved for a join is virtual, and all
other positions are real.

Contracting the punctured branches incident with a cycle recovers
that cycle with all labels distinct. Any two links form a cut there.
Hence all its bundles lift to surviving members of one necklace in $H$.
The hypothesis on surviving bundles in Theorem~\ref{thm:flat-uniform}
excludes cycle pieces altogether. In the flat case reduction puts all
beads of each path together, leaving only the two end bundles as
possibilities. Under general reduction two real positions cannot be
consecutive. Thus for a cycle of length $h$ and tree degree $d$,
\begin{equation}\label{eq:cycle-degree}
                        d\le h\le2d,\qquad d\ge2 .
\end{equation}

In the single-atom flat case a nontrivial four-cut of $J$ would lift
to an interval of beads on one shore. Since the whole path lies in one
part, this shore consists of one part, a contradiction. Thus $J$ itself
is a core. With $l$ lights, the expansion in
Lemma~\ref{lem:app-expansion} gives
$C(J)\le(l+\sum_{d_v\ge6}d_v/2)/16+11/16$.
At degree $d$ the deletion exterior has at most $\lfloor d/4\rfloor$
components. There is one parity equation per such component, so
isolation has probability at most
$i_d=2^{\lfloor d/4\rfloor-d}$. Adding $1/8$ per light and at most
$1/32$ per heavy yields
\[
 D_U(P)\le3l/16+\sum_{d_v\ge6}(d_v+1)/32-5/16 .
\]
This is the asserted single-atom estimate by the degree sum.

\subsection{Accounting for a specified split}

For a slope $b$ put
\[
 w_d=32bd-64i_d,\qquad
 B_b(G)=64C(G)-\sum_{v\in V(G)}w_{\deg_G(v)}-46.
\]
The isolation bound and Lemma~\ref{lem:uniform-join} give
\begin{align}
 64D_U(P)&\le64bm+B_b(J)-18,\label{eq:potential-count}\\
 B_b(G)-B_b(G_1)-B_b(G_2)&=-10+2w_4+q,\qquad
 q=8\sum_{\pi}s_1(\pi)s_2(\pi).\label{eq:potential-join}
\end{align}
Here $s_j$ denotes the split law at the cap on side $j$. In particular
$q\le8s_*(G_j)$ on either side, since the other probabilities sum to
at most one. We apply this to a piece at the instant it is attached,
before adding its children.

\begin{lemma}\label{lem:core-charges}
Every core $Q$ satisfies
\begin{align*}
 B_{13/128}(Q)&\le-8,&
 B_{13/128}(Q)+8s_*(Q)&\le-6,\\
 B_{37/384}(Q)&\le0,&
 B_{37/384}(Q)+8s_*(Q)-4/3&\le0 .
\end{align*}
\end{lemma}
\begin{proof}
On a simple atom of order $n$, Lemma~\ref{lem:app-count} gives
$B_b\le-3-(w_4-4)n$. Here $w_4$ equals $5$ and $13/3$ respectively.
For the split estimates it suffices that $8s_*\le n-3$ and
$8s_*\le(13+n)/3$. Lemma~\ref{lem:app-split} gives the first.
It implies the second up to order eleven, after which $8s_*\le8$
suffices.

Suppose there is a heavy and $|V(Q)|\ge4$. The tree expansion of
Lemma~\ref{lem:app-expansion} and contraction give
\[
 B_b(Q)\le-3-(w_4-4)l
             -\sum_{d_v\ge6}(w_{d_v}-2d_v+4).
\]
The summands are at least $19/2$ and $17/2$ respectively, using
$i_d\le1/32$. For the first bound with one heavy there are at least
three lights. Thus even $s_*\le1$ suffices in both rows.
At order three $C(Q)\le1$. If two or more vertices are heavy, use
$w_6=35/2,33/2$ respectively and $w_d\ge w_6$ for $d\ge6$.
With one heavy it has at least three labels to each light by their
equal degrees. No light can split since three ports have the same end.
Now $B_b\le18-2w_4-w_6$ proves both rows.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:flat-uniform}]
There are only cores. Start from any one and attach children in tree
order. At $b=37/384$ the increment in \eqref{eq:potential-join} is
$q-4/3$. Each child pays its increment by Lemma~\ref{lem:core-charges},
so $B_b(J)\le0$. Apply \eqref{eq:potential-count}.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:reduced-uniform}]
Set $b=13/128$. A single piece must be a core and has $B_b\le-8$.
Otherwise root at a leaf core, possible by \eqref{eq:cycle-degree}.
The increment is now $q$. We assign each increment so that a piece
$Q$ of tree degree $d$ satisfies
\begin{equation}\label{eq:piece-cost}
               B_b(Q)+\text{assigned costs}\le6(d-2).
\end{equation}
Charge an incoming join to a core entirely to that core. On a join
from a nonroot core to a cycle charge $\min(q,6)$ to the core and
the rest to the cycle. For a cycle child of the root, charge all of
$q$ to the root, which is still an unattached core at this first join.
Lemma~\ref{lem:core-charges} gives \eqref{eq:piece-cost} for every
core. Charge a join between cycles to the parent cycle.

Consider a cycle parent of length $h$. To contribute at a join to a
cycle child the parent side must split on a transverse pairing.
Both neighbouring positions must already be expanded, since an intact
neighbour identifies the two ports of one natural block. Moreover all
$h-2$ other links must be full. Indeed, contract the connected branches
at the other positions. A missing link breaks the path between the
two blocks even after this contraction. Conditional on the full star
the projection to the parent cycle is uniform subject to that star.
Consequently $q\le\eta=8\cdot2^{2-h}$ at such a join.

There are $a=2d-h$ links with both ends virtual, by counting the
$2(h-d)$ links incident to real positions. Each possible outgoing
transverse split requires one of the $a$ forward links at its position.
By \eqref{eq:cycle-count},
\[
 B_b(2C_h)=3h-14+\eta,\qquad 6(d-2)-B_b(2C_h)=3a+2-\eta .
\]
An incoming join from a core costs the cycle at most $(2-\eta)_+$,
since the unexpanded cycle splits with probability $1-\eta/8$.
For $h\ge4$, $\eta\le2$, so outgoing costs at most $2a$ fit.
For $h=3$ there is no incoming cost. When $d=2$ no position has
two virtual neighbours, and the allowance is one. When $d=3$ only
the last attachment can find both neighbours expanded. Its cost at
most four fits the allowance seven. This proves \eqref{eq:piece-cost}.

Summing gives $B_b(J)\le-12$ since $\sum_Q(d_Q-2)=-2$. A split
cannot have disappeared into a single doubled cycle by reduction.
Thus a nontrivial four-cut gives the stronger subtraction in
\eqref{eq:potential-count}. In the one-core case the subtraction is
$26/64$, attained on the singleton partition of $K_5$ by
Appendix~\ref{sec:technical-appendix}. Finally
\eqref{eq:square-chain} proves sharpness of the slope.
\end{proof}

\subsection{Flat instances with cubic skeleton}\label{subsec:flat-cubic}

We return to flat instances, in the sense defined after
Theorem~\ref{thm:reduced-uniform}. The skeleton $G$ has a vertex for each
hub and an edge for each necklace. Assume it is cubic and nonempty. The
number of necklaces, the number of beads on each and the structure of the
hubs are arbitrary. Let $b_e$ denote the common parity on
the bundles of necklace $e$. A law uniform on the fibres first draws
the vector $b$ and then chooses uniformly among its even realizations.

\begin{theorem}\label{thm:flat-cubic}
There exists a law $\nu$ uniform on the fibres with
$\Pr_\nu(b_e=1)=2/3$ for every $e$. For every such law,
$X=(4U+3\nu)/7$ admits completion to tours with expected multiplicity
at most $5/7$ per label. Hence every half-integral point whose quartic
multigraph is a flat instance with cubic skeleton has ratio at most $10/7$.
\end{theorem}

A bridge of $G$ would give a two-cut of $H$, and a loop at a cubic
vertex would force a bridge. A two-cut would make internal bundles
of its two necklaces equivalent, by lifting the cut along the paths
to those bundles. Thus $G$ is loopless and $3$-edge-connected.
Deleting a vertex leaves it connected by counting exits.
The possible $b$ form $\mathcal C(G)$. Necessity follows by parity
at each hub. Conversely choose patterns of the indicated parity
on the bundles and route the remaining demands within the connected
hubs. The fibres have equal size. Under $U$ the four even states at
each cubic vertex are therefore equiprobable. Conditional on $b$,
different hubs with their own end bundles are independent, as are
the internal doubled links. Complementation preserves every fibre.

By the matching lemma in Appendix~\ref{sec:technical-appendix},
$G$ has a perfect matching law with marginals $1/3$. Its complement
gives the required $b$. Conversely the three means $2/3$ force two
odd ends at every vertex almost surely. Thus the even edges form a
perfect matching $M$ with these marginals. Every three-cut meets $M$
exactly once almost surely, by parity and expectation.

\begin{lemma}\label{lem:independent-deletion}
On a connected graph of minimum cut at least $k\ge2$, delete edges
independently with probabilities $q_e$. The expected component excess
$F(q)$ satisfies
\[
                        F(q)\le\frac2k\sum_e q_e^{k/2}.
\]
\end{lemma}
\begin{proof}
The partial derivative $\partial_e F$ is the probability that the
ends are disconnected with $e$ removed. Thus $\sum_e q_e\partial_e F$
counts in expectation edges between distinct surviving components.
When there are $c>1$ components their boundaries sum to at least $kc$.
Hence $\sum_e q_e\partial_e F\ge aF$ for $a=k/2$. Put
$x_e(t)=\min(1,tq_e)$ and $f(t)=F(x(t))$. Since $\partial_e F\le1$,
away from the finitely many breakpoints
\[
 (t^{-a}f(t))'\ge-t^{-a-1}\#\{e:tq_e\ge1\}.
\]
Integrate from one to infinity. The left endpoint contributes $-F(q)$
and the limit vanishes by boundedness. Each edge on the right costs
$q_e^a/a$.
\end{proof}

\subsubsection*{Counting through the hubs}
Fix a reduced partition. For each hub $h$ take its internal labels and
its six end labels, representing the three bead paths by three named
terminal vertices. Contract the connected components of the labels
internal to parts of $P$ in this local graph, retaining every name
on its image. Denote the result by $F_h$ and its edge count by $m_h$.
A global part may have several local components. Identifying the two
copies of each terminal name across the skeleton recovers precisely
the global component calculation, since all within-part labels are
free for connectivity and the beads of a path lie in one part.
In particular $\sum_h m_h=m$. Locally, given $b$, we have a uniform
parity law with demands at the odd names, summed modulo two at
coincident names. This follows by routing inside the contracted parts.

Call a terminal \emph{pure} if its original vertex was contracted with
nothing. It has two distinct neighbours, since reduction forbids both
labels running to one other part. No pure terminals are adjacent.
Each $F_h$ is connected and Eulerian. Its only possible two-cuts
isolate a pure terminal. Indeed, before contraction a cut keeping
all names on one side lifts to $H$. Otherwise orient a two-cut so
that just one name $i$ is on its shore. Extending through the beads
of $i$ gives a four-cut consisting of the local pair and the far end
bundle of $i$. Equivalence forces the local pair to be the original
near bundle, the only pair of that necklace in the hub graph. The hub
is connected, so the shore is just $i$. Cuts after contraction lift.

For names $i,j,k$ at $h$ let $d_{hi}$ be the probability that $i$
is separate from both other names when $j,k$ are odd. Let $d^0_{hi}$
be the same probability at zero demand. The odd names always lie in
one component. We have $d^0_{hi}\ge d_{hi}$. Indeed, to specify the
component of $i$ missing $j,k$, fix its vertices, its selected edges
and its absent boundary. Its internal demands are the same in both
tests. The exterior has either zero completions or as many as for
zero demand, and the initial fibre sizes are equal. This also handles
coincident names, with separation impossible if $i$ coincides with
another name. The same reasoning shows that zero demand maximizes
the expected number of components missing all names. Such components
are confined to single hubs. Since $\nu$ averages the three nonzero
states equally while $U$ averages all four, their expected total
cannot increase under $\nu$.

Let $\Delta$ be the increase from $U$ to $\nu$ in the expected number
of components meeting beads. At the two ends of $e$ write $x_e,y_e$
for the corresponding $d_{hi}$ and put $q_e=x_e+y_e-x_ey_e$.
Conditional on $M$, contract each circuit of odd edges in $G$.
Its terminals are connected through the hubs. Every cut of the
contraction consists of matching edges, so its size is at least four
by the three-cut property. A matching edge connects its two circuits
if attached at both ends, failing with probability $q_e$. These
failures are independent since matching edges use disjoint hubs.
A terminal detached at both ends gives one additional class even if
the edge became a loop. Lemma~\ref{lem:independent-deletion}, followed
by averaging, bounds the expected number of bead classes by
\[
                      1+\frac16\sum_e q_e^2+\frac13\sum_e x_ey_e .
\]
Under $U$, given the bits with $b_e=0$, the probability of detachment
at both ends is at least $x_ey_e$ by independence and the zero-demand
comparison. This accounts for at least $\sum_e x_ey_e/2$ singleton
classes in expectation. Whenever a fixed edge is odd, its name joins
a different name, giving a further class with probability at least $1/2$.
Consequently, for $g(t)=\max(t^2,t/2)$,
\begin{equation}\label{eq:bead-change}
 \Delta\le\frac12+\frac16\sum_e(q_e^2-x_ey_e)
       \le\frac12+\frac16\sum_h\sum_i g(d_{hi}).
\end{equation}
Indeed $(x+y-xy)^2-xy-x^2-y^2=xy(1-2x-2y+xy)$ is nonpositive
if either argument is at least $1/2$. On $[0,1/2]^2$ subtract
$(x+y)/2$ from $(x+y-xy)^2-xy$ and use separate convexity and
the four corner values $0,0,0,-3/16$.

\begin{lemma}[Three terminals]\label{lem:three-terminals}
At each hub $\sum_i g(d_{hi})\le5m_h/32$.
\end{lemma}
\begin{proof}
Write $D=m_h$ and $d_i=d_{hi}$. Under fixed demands any set of labels
whose deletion leaves the graph connected has independent fair bits
by parity routing. Thus up to three labels are free unless they contain
a pure terminal pair.

If all names coincide there is nothing to pay. If two coincide only
the third can separate. For $D\ge7$ the bound one suffices. Otherwise
successive distance balls from the third name to the joined vertex
give disjoint cuts of size at least four except possibly the initial
two at a pure terminal. The distance is at most two, and distance two
requires $D\ge6$. A shortest path is free, giving costs at most $1/4$
at distance one ($D\ge2$) and $9/16$ at distance two.

Suppose the names are distinct. Let $a$ be the number of pure terminals,
$s$ the number of unnamed vertices and $L_i$ the distance to the nearer
other name. Degree sums and the same distance cuts give
\begin{equation}\label{eq:local-distance}
           D\ge2s+6-a,\qquad D\ge4L_i-2\mathbf1_{\{i\ {\rm pure}\}}.
\end{equation}
The exterior of each ball before the first hit contains both other
names. A shortest path of length at most three has no internal name,
so $d_i\le1-2^{-L_i}$. If $L_i=2$ and there are two distinct such
paths, each succeeds with probability $1/4$ and their intersection
has probability at most $1/8$. For paths sharing an edge, the three
labels are free unless they contain a pure pair. A pure pair at the
start cannot lead to a common middle vertex, and using both labels
at an odd pure end is impossible. For disjoint paths take three of
their labels avoiding a pure pair. If this is impossible the four
labels comprise two pure pairs and one is an odd end. Thus the costs
at distances $1,2,3$ and with the two-path improvement are bounded by
\[
              u_1=16/64,\quad u_2=36/64,\quad
              u_3=49/64,\quad v=25/64 .
\]

For $D\le5$ all distances are one. This requires $D\ge5$, since three
pure names cannot be adjacent, and two pure names with only one
nonpure name require a further neighbour, giving $D\ge6$ by
\eqref{eq:local-distance}. Thus $3u_1$ suffices. At $D=6$ an adjacent
pair forces the third distance to be one, since the adjacency lies
outside the first two distance cuts from a third name at distance two.
For $7\le D\le9$ an adjacency costs at most $2u_1+u_2$ in total,
and for $D\ge10$ at most $2u_1+1$. Each meets the bound.

Assume now that no names are adjacent. Let $E$ count the terminal
labels, so $E\ge12-2a$. For $D\le8$ and $a=3$, the distinct feet of
each terminal and \eqref{eq:local-distance} give $s=2$, $D\ge7$.
All terminals have the same neighbours. When both labels at the tested
terminal are selected, it reaches an odd terminal, so $d_i\le1/2$.
For $a=2$ necessarily $D=8$ and $s=2$. Both pure terminals have
the same neighbours, so they again have $d_i\le1/2$, and the third
costs at most $u_2$. Smaller $a$ is impossible.

For $D\ge9$ let $r$ count length-two paths between names, including
parallel choices. Call an unnamed neighbour private if it meets just
one name. If $i$ has private neighbours and sends $b_i$ labels to
shared neighbours, the cut around $i$ and all its private neighbours
requires at least $4-b_i$ exits from the latter to other unnamed
vertices. These requirements sum to at most $2(D-E)$.
\begin{itemize}
\item If $r=1$, the three requirements are $3,3,4$. Thus $D\ge E+5$,
giving $D\ge13$ for $a\le2$. For $a=3$ there are at least five
unnamed vertices, giving the same bound.
\item If $r\ge2$ and only one name has two or more paths, the counts
are $2,1,1$. The two end names require three exits each, so $D\ge E+3$.
This gives $D\ge11$ for $a\le2$. For $a=3$ the two sharing sites
are distinct and $s\ge4$, again giving $D\ge11$.
\item If $r=0$ the three private groups require twelve exits, giving
$D\ge E+6$. In fact $D\ge15$. This follows for $a\le1$ immediately
and for $a=3$ from $s\ge6$. At $a=2,D=14$ equality forces $s=5$
with all unnamed degrees four. The nonpure terminal then exhausts
its sole neighbour, leaving no exit.
\end{itemize}
For clarity the remaining bounds with $r>0$ are listed in units of
$1/64$. Each entry is at most $10D$.
\[
\begin{array}{l|c|r}
\text{path counts}&D&64\sum g(d_i)\ \text{at most}\\ \hline
\text{two names with at least two each}&9&2(25)+36=86\\
\text{two names with at least two each}&10\text{--}13&2(25)+49=99\\
2,1,1&11\text{--}13&25+2(36)=97\\
1,1,0&13&2(36)+49=121\\
r>0&\ge14&2(36)+64=136
\end{array}
\]
Here \eqref{eq:local-distance} bounds the third distance by two at
$D=9$ and by three through $D=13$.

It remains to consider $r=0$ and $15\le D\le19$, since $D\ge20$
allows the trivial bound three. If all distances are at least four,
there are no edges between the three neighbour groups, so $D\ge E+12$.
This forces $a=3$. Their six distinct neighbours require at least
24 incidences. Twelve exits leave at most one extra nonterminal edge,
so these vertices have at most $6+(D-6)+1\le20$ incidences. Hence
a pair is at distance three, giving $2u_3+1$ for $D\ge17$.

For $D=15,16$, if $L_i\ge4$ its group needs four exits outside all
three groups. The other two need at least four more edges, giving
$D\ge E+8$. For $a=3$ the six neighbours and an outside vertex
contradict \eqref{eq:local-distance}. The only remaining possibility
is $D=16,a=2$. At least five neighbours and one outside vertex force
equality in \eqref{eq:local-distance} for the degree sum. Again the
nonpure name exhausts its sole neighbour. Thus all distances are three
and $3u_3=147/64\le75/32$. This proves the lemma.
\end{proof}

\subsubsection*{The uniform term and completion}
For reduced $P$ with $p\ge3$ we need the slight improvement
\begin{equation}\label{eq:flat-tight}
                    D_U(P)\le43m/448-21/64.
\end{equation}
Take $b=43/448$ in \eqref{eq:potential-count}--\eqref{eq:potential-join}.
There are only cores, $w_4=4+2/7$, and the join increment is $q-10/7$.
For a core $Q$ we claim
\[
              B_b(Q)\le-3,\qquad B_b(Q)+8s_*(Q)-10/7\le0 .
\]
With a heavy, the expansion bound (even allowing $d/2$ vertices per
heavy) gives $B_b\le-3-2l/7-\sum_{d_v\ge6}(w_{d_v}-2d_v)$,
where each summand is at least $15d_v/14-2\ge31/7$. This suffices.
For a simple atom it suffices that $8s_*\le5+2(n-2)/7$.
Through ten vertices use Lemma~\ref{lem:app-split}, and from thirteen
on use $s_*\le1$.

For $n=11,12$ consider the cap exterior with the two terminal groups
of a proposed split. As in Lemma~\ref{lem:app-split}, a path of length
at most three between the groups succeeds with probability at least
$1/8$. Otherwise their nonterminal neighbour sets are disjoint,
have at least two members each and have no edges between them.
Every intermediate distance layer has at least two vertices since
there is no cut vertex. There are at most seven nonterminals, so the
distance is four. At least two vertices lie outside both neighbour
sets to separate them, and one set therefore has size two. Both its
vertices meet both terminals on that side. Vary the first edge of a
shortest path by using the other terminal. Neither path contains a
three-cut, and they cannot both be four-cuts since their symmetric
difference has size two. One path thus has free bits, giving
$8s_*\le15/2\le5+18/7$. Attaching fresh cores now gives $B_b(J)\le-3$
and proves \eqref{eq:flat-tight}.

\begin{proof}[Proof of Theorem~\ref{thm:flat-cubic}]
By \eqref{eq:bead-change} and Lemma~\ref{lem:three-terminals},
$\Delta\le1/2+5m/192$. The expected number of components missing
beads cannot increase. Thus by \eqref{eq:flat-tight} the mixture costs
at most
\[
 \frac{43m}{448}-\frac{21}{64}
       +\frac37\left(\frac{5m}{192}+\frac12\right)
       =\frac{3m}{28}-\frac{51}{448}.
\]
With two parts the empty-cut probabilities are at most $1/8$ and
$1/2$ under $U$ and $\nu$ respectively. The mixture costs at most
$2/7\le3m/28$. One part costs zero.

Under $X$ each necklace bundle is odd with probability $4/7$. If it
joins the same two parts with both labels, merge them. The excess drops
by at most one and only if both labels are absent, of probability
$3/14$ by complementation. At least two crossing labels disappear,
so the inequality pulls back through every merge. The spanning-tree
completion of Proposition~\ref{prop:completion} with $\beta=3/28$ now
gives load at most $1/2+2\beta=5/7$ on every label, and
Lemma~\ref{lem:loads-to-gap} gives the ratio.
\end{proof}

\section{Exceptional stars and tests for atoms}\label{sec:atom-tests}

A pair-uniform factor law can fail to exist because of a single vertex, as
Theorem~\ref{thm:apex} shows. In this section we allow an exception at one
fixed vertex of each atom and compensate for it in the uniform part of the
mixture. This extends the ratio $\frac{10}7$ to planar atoms in mixed
decompositions, to apex-over-bipartite atoms, and to all atoms of small
order, and it reduces the ratio $\frac{10}7$ at all half-integral points to a
question about perfect matchings in atoms of even order. Section~\ref{sec:plane-couplings}
lowers the planar-support bound to $\frac{87}{61}$ without edge-colouring
theorems, Section~\ref{sec:further-tests} treats further nonplanar classes and
order $20$, and Appendix~\ref{sec:weighted-rank} proves the unconditional bound
$\frac{677}{468}$ for all half-integral points. We close this section with open
questions.

\subsection{Correcting one star}\label{subsec:one-star}

At any vertex, class $0$ consists of the empty and full stars.
Class $i$, for $1\le i\le3$, consists of the two blocks of pairing
$i$. Suppose a complement-invariant law $Y$ on $\mathcal C(H)$ in an
atom $H$ has pair-uniform stars off $w$ and at $w$ has class masses
\begin{equation}\label{eq:exceptional-masses}
             (1/3,b_1,b_2,b_3),\qquad
             b_i\ge0,\qquad \sum_i b_i=2/3 .
\end{equation}
We call $Y$ an \emph{exceptional-star law} at $w$. The extreme masses
$(1/3,2/3,0,0)$ are allowed. Let $L_i$ be the parity on
one block of pairing $i$ at $w$. Define
\begin{equation}\label{eq:corrected-uniform}
 U'=\sum_i\frac{3b_i}{2}\,U(\,\cdot\mid L_i=1),\qquad
 X=\frac{4U'+3Y}{7}.
\end{equation}

\begin{lemma}\label{lem:one-star}
The law $X$ has stars $S(4/7)$ everywhere. On every connected-parts
partition $P$, writing $D_\mu=\mathbb E_\mu[\kappa(P,A)-1]$, we have
$D_{U'}\le D_U$.
\end{lemma}
\begin{proof}
Deleting any two vertices of an atom leaves a connected graph, as noted
after Definition~\ref{def:atom}. Fix the star at another vertex. At $w$ the remaining
bits are uniform subject to evenness and the possible common edge,
by parity routing on the connected remainder. Thus $L_i$ stays fair.
At $w$ it vanishes exactly on classes $0,i$. Consequently $U'$ has
class masses zero at $0$ and $1/2-3b_i/4$ at $i$. Mixing gives
$(1,2,2,2)/7$ at every star, with each class split equally.

Count the components other than the one containing the part of $w$.
For a specified nonempty collection of other parts to form one whole
component its boundary must be absent, and connectivity inside is
an interior event. Given these conditions the exterior is uniform
even. There $L_i$ is a homogeneous linear form, so the conditional
probability of one is zero or $1/2$. Conditioning on one therefore
cannot increase the probability of this component. Sum over collections
and average over $i$.
\end{proof}

\begin{lemma}\label{lem:exceptional-budget}
For a connected partition $P$ with $p=|P|\ge3$ and $m=|E(H/P)|$, the corrected law satisfies
\[
                          7D_X\le3(m-4)/4 .
\]
\end{lemma}
\begin{proof}
As before, lights are original singletons and heavies have even degrees
at least six. Any three labels of $H$ are independent fair bits under $U$,
since deleting them leaves a connected graph. Their joint absence is a
homogeneous linear condition, on which each $L_i$ is fair or zero, so $U'$
misses all three with probability at most $1/8$.

Let $p=3$, so that there are at most two lights. We use $D_{U'}\le D_U$ and
bound $D_U$ by the expected number of isolated vertices, with probability
$1/8$ at a light and at most $1/32$ at a heavy.
\begin{itemize}
\item \emph{No light.} Here $m\ge9$ and $D_U\le3/32$. The selected part of a
fixed spanning tree with two labels has expected size one and is a forest,
so $D_Y\le1$. Thus $7D_X\le27/8\le15/4$.
\item \emph{Two lights.} Here $m\ge7$. By simplicity and evenness an active
light reaches the heavy, so $D_X$ is at most the expected number of empty
lights. This is $2/14$, and $7D_X\le1\le9/4$.
\item \emph{One light.} Here $m\ge8$ and it suffices that $D_X\le3/7$.
Suppose the light sends two labels to each heavy. Both labels of such a pair
are absent under $X$ when the star is empty or is the other pair, with
probability $1/14+1/7=3/14$. The two pairs together contain a spanning tree
when each is represented, so $D_X\le3/7$. Otherwise the light sends at least
three labels to one heavy, and the heavies share at least five labels by
their degrees. The three labels are absent only at an empty star, with
probability $1/14$. The labels between the heavies are all absent with
probability at most $\frac47\cdot\frac18+\frac37\cdot\frac12=\frac27$. So
$D_X\le5/14$.
\end{itemize}

For $p\ge4$ merge two parts joined by $a\ge3$ labels, or by $a=2$
if one end is light. Undoing the merge costs at most one component,
only if all joining labels are absent. For $a\ge3$ the cost in $7D_X$ is
at most $4/8+3/2=2\le3a/4$. For a pair at a light the mixed miss probability is $1/14+1/7=3/14$,
again sufficient. All merges keep the same original laws. We may thus
assume multiplicity at most two and four distinct neighbours at every
light.

For a $Y$-sample put charge $1/4$ on every light. At a heavy with
residual (unselected) degree $r$ put
\[
 h(r)=r/6+\gamma(r)/12,\qquad
 \gamma(0)=1,\quad \gamma(2)=\gamma(4)=1/2,\quad
 \gamma(r)=0\quad(r\ge6).
\]
Let $T$ be the total charge. Since $\gamma(r)+\gamma(d-r)\le1$ at
each heavy, complementation gives
\begin{equation}\label{eq:exceptional-charge}
                   \mathbb E_Y T\le l/4+\sum_{d\ge6}(d/12+1/24),
\end{equation}
with one summand per heavy. We show that
$\mathbb E_Y(\kappa-T)\le5/12$.

An active all-light component has charge at least one unless it is
a triangle, which has charge $3/4$. Consider a component with $q\ge1$ heavies, $s$ lights and
boundary at least six. Write $R$ for its total heavy residual degree.
All its lights are active, so $2s+R\ge6$. The basic charge $s/4+R/6$
suffices unless $2s+R=6$ and $1\le s\le3$, when the deficit is $s/12$.
A sole heavy would have at least $2s$ selected incidences but at most
$s$ contacts with the lights. Two heavies would have at least $6+2s$
selected incidences but at most $4+2s$, counting the two possible
mutual edges twice. For $q\ge3$ the bonuses in twelfths are at least
$q,q-1/2,q-1$ for $s=3,2,1$ respectively. These cover the deficit.

On a triangle the number of agreements between consecutive membership
bits is one or three. At an ordinary corner the agreement probability
is $1/3$. Thus an all-ordinary triangle cannot be fully selected.
If $w$ is inside a heavy, a disconnected sample now pays for every
component, since a four-cut would require an isolated light. In a
connected sample $\kappa-T\le1-p/12\le2/3$. When both complementary
samples are connected their charges sum to at least $p/2\ge2$ by
the charge formula. Pairing complements therefore bounds the mean
deficit by $1/3$.

Suppose $w$ is light, so $p\ge5$. Isolation at $w$ costs
$(3/4)(1/6)=1/8$ in expectation. A component with just that isolated
light outside it has $2s+R\ge4$, hence charge at least $1/2$ and
expected shortfall at most $1/12$. This exhausts the four-cuts.
For a triangle through $w$ whose corner there belongs to class $i$,
the agreement probability there is $1/3+b_i$. Hence three agreements
have probability $b_i/2$, and all three edges are selected with
probability $b_i/4$. Each class occurs on at most two possible corners
at $w$. Charging $1/4$ per such triangle costs at most
$\sum_i2b_i/16=1/12$, and costs zero if $l<3$.

It remains to bound the contribution from connected samples. Recall that
$p\ge5$.
For $l\ge3$ the minimum charge is at least $3/4+2/12=11/12$.
For $l=2$ it is at least $3/4$, and pairing complements bounds
the connected contribution by $1/8$, retaining negative deficits
when both samples are connected. For $l=1$ the minimum is $7/12$.
If $l=1$, all neighbours of $w$ are heavy. At selected degree two one of them
therefore has positive residual degree,
improving this by at least $h(2)-h(0)=7/24$. The full star has
probability $1/6$. Thus the total bounds, including disconnected
samples, are
\[
\begin{array}{c|c}
 l&\mathbb E_Y(\kappa-T)\ \text{at most}\\ \hline
 \ge3&1/8+1/12+1/12+1/12=3/8\\
 2&1/8+1/12+1/8=1/3\\
 1&1/8+1/12+1/8+7/144=55/144
\end{array}
\]
All are at most $5/12$. We can therefore subtract $7/12$ from
\eqref{eq:exceptional-charge} to bound $D_Y$.

By Corollary~\ref{cor:uniform-quotient} the uniform coefficient at a heavy
is at most $d/32-1/32$. In $4D_U+3D_Y$ the light coefficient is
$3/2$, the heavy coefficient at most
$4(d/32-1/32)+3(d/12+1/24)=3d/8$, and the constant is
$-4(5/16)-3(7/12)=-3$. Sum degrees and use Lemma~\ref{lem:one-star}.
\end{proof}

\begin{proposition}\label{prop:exceptional-certificate}
An atom with an exceptional-star law has a rooted
$(\frac47,\frac3{28})$-certificate at each of its vertices.
\end{proposition}
\begin{proof}
Let $r$ be the root and $P$ a partition of $V(H)\setminus\{r\}$ into at least
two connected parts. The law $X$ is complement-invariant, so
Lemma~\ref{lem:root-deletion} and Lemma~\ref{lem:exceptional-budget} for
$P^+$ give $\mathbb E_X(c_P-1)\le D_X(P^+)\le\frac3{28}m_P$. This is the
rooted inequality. By Lemma~\ref{lem:one-star} all stars are $S(\frac47)$, and
Proposition~\ref{prop:completion} supplies the certificate.
\end{proof}

\subsection{Matching and colouring tests}\label{subsec:tests}

\begin{lemma}\label{lem:near-matching}
Let $H$ be an atom of odd order and $w$ a vertex. If $H-w$ has a perfect
matching $M$ such that $H-M$ has no bridge, then $H$ has an
exceptional-star law at $w$.
\end{lemma}
\begin{proof}
Put $G=H-M$. The vertex $w$ has degree four in $G$ and all others have
degree three. A component of $G-w$ that contains neighbours of $w$ receives
at least two of the four labels at $w$, since a single one would be a bridge.
So there are one or two such components, and if there are two, each receives
two labels. We can therefore split $w$ into two adjacent cubic vertices with
two of the four labels each, so that some component of $G-w$ meets both
groups. The new link lies on a circuit through that component. Every other
edge lies on a circuit of $G$, which can be routed over the link if it
passes through $w$ from one group to the other. So the resulting cubic graph
has no bridge, and by Lemma~\ref{lem:app-matching} it has a random perfect
matching with all marginals $\frac13$.

Take the complement of this matching, contract the link, and replace the
resulting even set of $H$ by its complement in $H$ with probability $\frac12$.
At a vertex other than $w$ the set contains two of the three edges outside
$M$, each pair with probability $\frac13$ before the last step, so after it
the six pairs are equally likely. At $w$ all four labels are used before the
last step if the link was matched, with probability $\frac13$; otherwise one
label of each group is used. So class $0$ has mass $\frac13$ and the other
classes have total mass $\frac23$.
\end{proof}

\begin{lemma}\label{lem:one-colouring}
Let $w$ be a vertex of an atom $H$. Suppose that the edges of $H$ have a
colouring with four colours that is proper at every vertex other than $w$
and uses two colours twice each at $w$. Then $H$ has an exceptional-star
law at $w$.
\end{lemma}
\begin{proof}
Take the union of two colours chosen uniformly at random. At a vertex other
than $w$ the six pairs are equally likely. At $w$ the union is full or empty
for two of the six choices, and for the other four it is one of the two
pairs of equally coloured edges. The class masses are
$(\frac13,\frac23,0,0)$, up to the order of the pairings.
\end{proof}

\begin{theorem}[Tests for atoms]\label{thm:atom-tests}
Let $x\in\mathrm{SEP}(n)$ be half-integral and fix a four-cut decomposition
of $H(x)$. Suppose that every atom of the decomposition satisfies at least
one of the following conditions.
\begin{enumerate}
\item[(T1)] It has a pair-uniform factor law, or it is $C_7^2$.
\item[(T2)] It has odd order, and for some vertex $w$ there is a perfect
matching $M$ of $H-w$ such that $H-M$ has no bridge.
\item[(T3)] It is apex-over-bipartite.
\item[(T4)] It is planar.
\item[(T5)] It has even order at most $18$ or odd order at most $13$.
\end{enumerate}
Then $x$ admits a random tour $W$ with $\mathbb EW_e\le\frac{10}7x_e$ for
every edge $e$.
\end{theorem}
\begin{proof}
By Propositions~\ref{prop:atom-certificate}, \ref{prop:c72}
and~\ref{prop:exceptional-certificate} it suffices to show that every such
atom $H$ satisfies (T1) or has an exceptional-star law. All pieces then have
rooted $(\frac47,\frac3{28})$-certificates, and
Proposition~\ref{prop:assembly} and Lemma~\ref{lem:loads-to-gap} apply. For
(T2) this is Lemma~\ref{lem:near-matching}. By
Theorem~\ref{thm:small-orders}, an atom as in (T5) satisfies the condition
of Lemma~\ref{lem:matching-factor} or (T2).

\emph{Condition (T3).} Let $H-w$ be bipartite with sides $L,R$. If all
neighbours of $w$ lie on one side, $H$ is bipartite and
Proposition~\ref{prop:classes} applies. Otherwise, as in the proof of
Theorem~\ref{thm:apex}(a), counting edges shows that each side contains exactly two
neighbours of $w$.
Delete $w$ and join its neighbours in $L$ to those in $R$ by two disjoint new
edges $e,f$. The result is a $4$-regular bipartite multigraph. The graph
$H-w$ is connected, so a path in it between the ends of $e$ closes to an even
circuit through $e$ that avoids $f$. Perturb the constant vector $\frac14$
alternately along this circuit, increasing it on $e$. The perturbed vector is
a convex combination of perfect matchings, by Lemma~\ref{lem:app-matching} or
the theorem of Birkhoff and von Neumann, and its value on $e$ exceeds its
value on $f$. So some perfect matching contains $e$ but not $f$. The
remaining $3$-regular bipartite graph decomposes into three perfect
matchings~\cite{Kon16}. We obtain a proper colouring in which $e$ and $f$ have
different colours. Give the colour of $e$ to the two edges of $H$ at $w$ that
$e$ replaced, and similarly for $f$, and apply
Lemma~\ref{lem:one-colouring}.

\emph{Condition (T4).} A planar atom of even order is $4$-edge-colourable by
Proposition~\ref{prop:classes}. Let $H$ be a plane atom of odd order and $w$
a vertex with neighbours $a,b,c,d$ in cyclic order. Replace $w$ by two
vertices $w',w''$ joined by two parallel edges, with $w'$ adjacent to $a,b$
and $w''$ adjacent to $c,d$. The new graph is planar, $4$-regular and of even
order. A cut that keeps $w',w''$ together is a cut of $H$. A cut that
separates them contains the two parallel edges. If it does not isolate $w'$
or $w''$, it also splits $H-w$ into two nonempty sets, and at least three
edges of $H-w$ join these: a single vertex has degree at least three in
$H-w$, and if both sets have at least two vertices, one of them has at most
two neighbours of $w$ and at least six edges leaving it in $H$. So all cuts
have at least four edges. By Guenin's theorem~\cite{Gue05} the new graph is
$4$-edge-colourable. The parallel edges have two different colours, and the
other two colours both occur at $w'$ and at $w''$. Contracting the parallel
edges gives a colouring of $H$ as in Lemma~\ref{lem:one-colouring}.
\end{proof}

In the odd-order cases of (T3) and (T4), the colouring at $w$ realizes a single
pairing, so all of the mass $\frac23$ in \eqref{eq:exceptional-masses} lies on
one class. In (T4) every vertex of an odd-order atom may serve as $w$.

\subsection{Planar supports}\label{subsec:planar}

\begin{proposition}\label{prop:planar-atoms}
If a half-integral point $x\in\mathrm{SEP}(n)$ has planar support, then all atoms in every
four-cut decomposition of $H(x)$ are planar.
\end{proposition}
\begin{proof}
Drawing parallel labels next to each other shows that $H(x)$ is planar. Let
$G$ be a planar, $4$-regular and $4$-edge-connected multigraph with a proper
cut $\delta(X)$ of size four. Both shores induce connected subgraphs, since
two parts of a shore without edges between them would have at least eight
edges leaving them. So the graphs $G/\overline X$ and $G/X$ arise by
contracting connected subgraphs and are planar. By induction all atoms of the
decomposition are planar.
\end{proof}

So Theorem~\ref{thm:atom-tests} with (T4) gives the ratio $\frac{10}7$ for planar
supports. Theorem~\ref{thm:plane-improved} gives the smaller ratio $\frac{87}{61}$
by a different argument that uses neither Guenin's theorem nor the four-colour theorem.
Condition (T4) is still needed when planar atoms occur together with atoms of other kinds.

Condition (T4) uses Guenin's edge-colouring theorem~\cite{Gue05}, cited
here in manuscript form. A loopless planar $4$-regular multigraph of even order,
with parallel edges allowed, is $4$-edge-colourable if every odd-shore cut has
at least four edges. The published
papers~\cite{DKK16,CES15} on further cases of Seymour's
conjecture~\cite{Sey79} credit this case to Guenin.

Theorem~\ref{thm:plane-improved} compares a tour with the value $c\cdot x$ of the
relaxation. It is of a different kind from the approximation scheme of
Klein~\cite{Kle08} for shortest path metrics of planar graphs, which compares
with the cost of an optimal tour and gives no information about the
integrality gap. The familiar examples whose integrality ratio tends to
$\frac43$ are half-integral with planar support, so $\frac{87}{61}$ cannot be
replaced by a constant below $\frac43$ in Theorem~\ref{thm:plane-improved}. Indeed,
join two unit-edge triangles at corresponding vertices by three disjoint
unit-edge paths of length $k\ge2$, assigning weight $1$ to the path edges and
weight $\frac12$ to the triangle edges; this planar point is feasible in
$\mathrm{SEP}$ of cost $3k+3$. In any spanning Eulerian walk the path
multiplicities have constant parity along each path and the three parities sum
to zero modulo two, so at least one path has even multiplicity and can omit at
most one edge, forcing cost at least $4k-2$ (even after expanding metric
shortcuts).

\subsection{A reduction to even order}\label{subsec:matching-reduction}

The matching conjecture of the companion paper
\cite[Conjecture~1.5]{Kur26Cubic} states that every atom of even order has a
perfect matching whose complement is $3$-edge-connected. We need only a
weaker property.

\begin{conjecture}\label{conj:bridgeless}
Every atom of even order has a perfect matching whose complement has no
bridge.
\end{conjecture}

\begin{theorem}\label{thm:matching-conditional}
If Conjecture~\ref{conj:bridgeless} holds, then every half-integral point
$x\in\mathrm{SEP}(n)$, whether or not it minimizes a metric cost, admits a
random tour $W$ with $\mathbb EW_e\le\frac{10}7x_e$ for every edge $e$. In
particular the conclusion follows from~\cite[Conjecture~1.5]{Kur26Cubic}.
\end{theorem}

Under Conjecture~\ref{conj:bridgeless}, atoms of even order satisfy (T1) by
Lemma~\ref{lem:matching-factor}. So the theorem follows from
Theorem~\ref{thm:atom-tests} and Proposition~\ref{prop:odd-reduction}, which
gives (T2) for atoms of odd order.

\begin{proposition}\label{prop:odd-reduction}
Let $H$ be an atom of odd order $n$ and $uv$ an edge of $H$. Suppose that
every atom of order $4n-2$ has a perfect matching whose complement has no
bridge. Then for some $w\in\{u,v\}$ the graph $H-w$ has a perfect matching
$M$ such that $H-M$ has no bridge.
\end{proposition}
\begin{proof}
Let $B=H-\{u,v\}$. Three edges join $u$ to $B$ and three join $v$ to $B$. We
call them $U$-ports and $V$-ports. The ends in $B$ of the three $U$-ports are
distinct, and so are those of the three $V$-ports.

\emph{Construction.} Take four copies $B_1,\dots,B_4$ of $B$ and six further
vertices $a,a_{12},a_{34}$ and $b,b_{13},b_{24}$, called junctions. In each
copy $B_i$ attach one $U$-port to $a$ and the other two to the junction
$a_{jk}$ with $i\in\{j,k\}$, and attach one $V$-port to $b$ and the other two
to the junction $b_{jk}$ with $i\in\{j,k\}$. The resulting graph $R$ is
simple and $4$-regular, and has the even order $4(n-2)+6=4n-2$. The junctions
are pairwise nonadjacent. Two copies that share the junction $a_{jk}$ do not
share a junction $b_{jk}$.

\emph{$R$ is an atom.} Let $X$ be a nonempty proper vertex subset of $R$ whose
cut $\delta(X)$ has at most four edges. We show that it isolates a vertex. If a
copy $B_i$ is split into nonempty sets $Z,Z'$, then
$d_H(Z)+d_H(Z')=2e(Z,Z')+6$. So $e(Z,Z')\ge3$ if both have at least two
vertices. If one is a single vertex with $q\le2$ ports, then
$e(Z,Z')=4-q\ge2$. Thus
\begin{equation}\label{eq:block-split}
 \parbox{.82\linewidth}{a split copy contributes at least two edges, and
 exactly two only if one of $Z,Z'$ is a single vertex with port counts
 $(1,1)$ and the other side has port counts $(2,2)$.}
\end{equation}
So at most two copies are split.

Suppose no copy is split. If all copies lie on one side, each junction on the
other side contributes four edges, so the cut isolates a junction. If one copy
is separated from the other three, $a$ and $b$ contribute at least one edge
each and the two other junctions at this copy two each, at least six in total.
If two copies are separated from the other two, $a$ and $b$ contribute at
least two each, and at least two of the other junctions see a copy on each
side and contribute two each, at least eight in total.

Suppose exactly one copy $B_i$ is split. If the other three are not on one
side, one of them, $B_j$, is separated from the other two. Then $a$ and $b$
contribute at least one edge each, and one of the two copies sharing a
junction with $B_j$ is intact and on the other side, which contributes two
more edges. With \eqref{eq:block-split} this is at least six. So the three
intact copies are on one side, say outside $X$. A junction in $X$ contributes
its edges to intact copies. There are three at $a$ and at $b$, four at a
junction not seeing $B_i$, and two at the other two junctions. So $X$ contains
at most one junction. If it contains one, this junction sees $B_i$ through two
ports of one type, no other edge between $B_i$ and the junctions crosses, and
$B_i$ contributes exactly two edges. The part of $B_i$ in $X$ then has these
two ports and no others, contrary to \eqref{eq:block-split}. If $X$ contains
no junction, $X$ is a set of vertices of $B_i$ with $d_H(X)\le4$, a single
vertex.

Suppose two copies are split. Each contributes exactly two edges and nothing
else crosses. So $a$, $b$ and the two intact copies are on one side, say
outside $X$. A split copy shares a junction with an intact copy, since its two
partners are different. This junction is outside $X$, so all three ports of
the corresponding type end outside $X$, contrary to \eqref{eq:block-split}.

\emph{Extraction.} Let $N$ be a perfect matching of $R$ such that $G=R-N$ has
no bridge. The six junctions are matched to six ports, and each copy contains
an odd number of their ends because $n-2$ is odd. So three copies have one
matched port and one copy has three. In the latter copy the three matched
ports are not all of one type, because the ports of one type lead to only two
junctions.

For a copy $B_i$ and $Z\subseteq V(B_i)$ let $q_i(Z)$ be the number of edges of
$G$ in $B_i$ between $Z$ and its complement, plus the number of unmatched
$U$-ports of $B_i$ ending outside $Z$ and of unmatched $V$-ports ending in
$Z$. Let $q_i$ be the minimum of $q_i(Z)$. Choosing a minimizing set $Z_i$ in
every copy, we see that $\sum_iq_i$ is the size in $G$ of the cut around
$\{a,a_{12},a_{34}\}\cup\bigcup_iZ_i$, so it is not one. In the copy with
three matched ports the three unmatched ports, of which one or two are
$U$-ports, end in the same component of its part of $G$, since otherwise a
component with exactly one of them would be cut off by a bridge. So $q_i\ge1$
there, and taking $Z$ empty or full shows $q_i=1$. Hence some copy with one
matched port has $q_i\ge1$.

Suppose the matched port of this copy is a $U$-port. Transfer the edges of $N$
inside the copy to $B$ and add the edge of $H$ at $u$ corresponding to the
matched port. This is a perfect matching $M$ of $H-v$. A cut of $H-M$ that
keeps $u$ and $v$ together has the same size as a cut of $G$, hence not one. A
cut that separates them contains the edge $uv$ and at least $q_i\ge1$ further
edges. So $H-M$ has no bridge. If the matched port is a $V$-port, exchange $u$
and $v$.
\end{proof}

By Theorems~\ref{thm:small-orders} and~\ref{thm:twenty} a smallest counterexample to
Conjecture~\ref{conj:bridgeless} has at least $22$ vertices. The companion
paper~\cite[Lemma~6.2 and Section~6.4]{Kur26Cubic} reports a computer search
over small atoms, exhaustive through order $12$ and extended by the author's
own runs through order $15$, which found no counterexample to its stronger
conjecture in even order or to the existence, for each prescribed vertex, of a
matching missing only it with $3$-edge-connected complement in odd order. We
mention this as evidence only; no result of this paper depends on that search.

\subsection{Open questions}\label{subsec:questions}

\emph{Planar four-thirds.} For a plane atom $H$ with diagonal graphs $G_B,G_W$
as in Section~\ref{sec:plane-couplings}, let $\Psi(H)$ be the polytope of joint
distributions on pairs of cuts $(D_B,D_W)$ of $G_B,G_W$ with cut marginals
$\frac23$ on every edge and joint probability $\frac49$ on each dual crossing
pair, combined with independent fair flips; every law in $\Psi(H)$ has star
$P(\frac23,\frac49)$. Does every plane atom $H$ and root $r\in V(H)$ admit a law
$\nu\in\Psi(H)$ satisfying the rooted inequality $\mathbb E_\nu(c_P-1)\le\frac1{12}m_P$
for every connected partition $P$ of $V(H)\setminus\{r\}$? By
Lemma~\ref{lem:plane-assembly} a positive answer gives the ratio $\frac43$ for
every half-integral point with planar support, again without the four-colour
theorem. Section~\ref{sec:plane-couplings} shows that arbitrary product laws in
$\Psi(H)$ cannot even pass $\frac{17}{12}$, because of the family $T_p$. On the
other hand, floating-point linear-programming column generation over $\Psi(H)$ (recorded
here as computational evidence only and not used in any proof) matches, to within
$10^{-12}$, the isolated-vertex lower bound $\frac{n-1}{36(n-2)}$ at every root of $T_3$
($\frac{13}{450}<\frac1{12}$) and of the $24$-vertex medial graph of the
cuboctahedron ($\frac{23}{792}<\frac1{12}$).

\emph{Matchings.} Does Conjecture~\ref{conj:bridgeless} hold? By
Theorem~\ref{thm:matching-conditional} a positive answer gives the ratio
$\frac{10}7$ at every half-integral point. The condition on proper cuts cannot
be dropped: there are $4$-regular $4$-edge-connected graphs of even order
without two disjoint perfect matchings~\cite{Riz99,MS22}, while the complement
of a matching as in the conjecture contains a second perfect matching, by
Petersen's theorem~\cite{Pet91}. The examples we are aware of have proper cuts
with four edges and are therefore not atoms; for related results
see~\cite{Maz13,MMSW23,MMSW24}.

\emph{Odd order.} In an atom of odd order, is there always a vertex $w$ and a
perfect matching $M$ of $H-w$ such that $H-M$ has no bridge and the four
neighbours of $w$ lie in one component of $(H-M)-w$? This is more than (T2)
asks for.

\emph{Smoothings.} At a vertex of a plane atom of odd order, a smoothing joins
the two neighbours in each block of a noncrossing pairing directly. Can one
choose the vertex so that each of the two planar smoothings has a proper
colouring with four colours that gives different colours to its two new edges?

\emph{Entropy.} For an atom let $\mu_*$ maximize entropy on $\mathcal C(H)$ subject
to the full set of star constraints $S(4/7)$.
Feasibility follows by mixing the law of Lemma~\ref{lem:rank-input}
with $U$, since $1/2<4/7<8/13$.
Strict concavity gives uniqueness and hence complement
symmetry. Does the aggregate inequality
\[
           \mathbb E_{\mu_*}\kappa(P,A)\le\mathbb E_U\kappa(P,A)
\]
hold for every connected-parts partition? Even for the simpler tilt
$\mu_\theta(A)\propto\exp(\theta N_2(A))$, where $N_2$ counts vertices
of selected degree two, the first derivative alone gives little
control at positive $\theta$. Indeed $2N_2=\sum_{v,i}L_{v,i}$, where
$L_{v,i}$ is the parity on a block of pairing $i$ at $v$. For each
summand count components away from the part of $v$. Prescribing any
one of them leaves the exterior uniform even, so $L_{v,i}$ is then
zero or fair. Since it was fair unconditionally, summation gives
\[
 \left.\frac{d}{d\theta}\mathbb E_{\mu_\theta}\kappa(P,A)
       \right|_{\theta=0}
       =\operatorname{Cov}_U(\kappa(P,A),N_2)\le0 .
\]
The single parameter need not calibrate the individual stars.

For a different constraint, mark a pairing at each of $d$ vertices
and record its block parity. If the bit map is onto $\mathbb F_2^d$, the
maximum-entropy law with common marginal $p$ is the product law on the
bits lifted uniformly inside fibres. Indeed the fibres have equal
size, and the entropy deficit on the bits is the relative entropy
from the product measure. Adding independent marks can increase the
rooted excess for a fixed partition. In $K_5$ with root $r$ and other
vertices $x,y,z,w$,
use $\{z\},\{x,y,w\}$ and mark the triangle pairs at $x,y$. The
six inner bits are free. The two marks are
$A_{xy}+A_{xz},A_{xy}+A_{yz}$ modulo two. Given the marks, isolating
$z$ has probability $1/4$ if they agree and zero otherwise. The
expectations with zero, one and two biased marks are therefore
$1/8,1/8,(1+(2p-1)^2)/8$.

There is a further limitation to estimates based only on single parity
constraints. Write $y=2p-1>0$. Under the product law, requiring $q+1$
bits to agree multiplies the uniform probability by
$\big((1+y)^{q+1}+(1-y)^{q+1}\big)/2$. Even for arbitrary dependence,
if $\mu$ has these marginals and $\widehat\mu(S)$ denotes the mean
of $(-1)^{\sum_{i\in S}b_i}$, then
\[
           \sum_{|S|\ge2}\widehat\mu(S)=2^d\mu(0)-1+dy .
\]
For $dy>1$ some parity-zero event must gain mass.

Even aggregate bounds need information beyond first moments. Fix
$0<u<M$ and let $Z=\sum_i(-1)^{b_i}$. Under the uniform bit law
the event $A=\{|Z|\ge d^{3/4}\}$ has probability $\alpha\le d^{-1/2}$
by the second moment. Put $g=M$ there and $g=(u-M\alpha)/(1-\alpha)$
elsewhere. For large $d$, $0\le g\le M$, its uniform mean is $u$,
and its first Fourier coefficients vanish by bit complementation.
Yet $\mathbb E_\mu Z=-yd$ implies
$\mu(A)\ge(yd-d^{3/4})/(d-d^{3/4})$, so
$\liminf_{d\to\infty}\mathbb E_\mu g\ge(1-y)u+yM$.
The function need not be a component count. The question is which
additional constraints follow from the graph.

\section{Asymmetric couplings on planar supports}\label{sec:plane-couplings}

\begin{theorem}\label{thm:plane-improved}
Let $x\in\sep(n)$ be half-integral with planar support. There is a random
tour $W$ supported on the support of $x$ such that, for every edge $e$,
\[
       \E W_e\le\frac{87}{61}x_e
           =\left(\frac{10}{7}-\frac1{427}\right)x_e .
\]
\end{theorem}

The earlier proof of the planar $10/7$ bound used Guenin's
edge-colouring theorem~\cite{Gue05}. Here the only matching or colouring
theorem needed is Edmonds' description of the perfect matching
polytope~\cite{Edm65}. We distinguish the crossing pairing of a plane
star from its two noncrossing pairings. This distinction survives a
four-cut split and lets us charge less for a passage between opposite
labels than for a turn.

\subsection{Plane stars and four-cuts}
Draw the labels of $H(x)$ in parallel above each support edge. By
Lemma~\ref{lem:support} this gives a plane quartic multigraph with
minimum cut four. A four-cut is a bond, since each component on either
shore needs four exits. Its dual is a simple circuit. Indeed the dual
set is even by parity along face boundaries, and any simple circuit in
it separates a cut, hence the whole bond. The order along this circuit
gives the same cyclic order up to reversal at the two contraction
vertices. All surviving rotations are preserved. Thus the splitting of
Section~\ref{subsec:decomposition} ends in plane doubled triangles and
plane atoms. The latter have order at least six.

Write $P(z,t)$ for the complement-invariant law on the even subsets of
a star for which the probabilities of odd parity on a block are $z,z,t$
in the two noncrossing pairings and the crossing pairing, respectively.
In the notation of Section~\ref{subsec:star-laws} the class masses, in
order starting with class zero, are
\[
             1-z-t/2,\qquad t/2,\qquad t/2,\qquad z-t/2 .
\]
Indeed a pair gives odd parity in each of the other two pairings.
These equations determine the law whenever the masses are nonnegative,
since each mass is divided equally between complements. Each label is
fair.

Use a rooted certificate $(A,D)$ as in Definition~\ref{def:certificate},
with the star law replaced at \emph{every} vertex by $P(z,t)$ and
$\Pr(\ell\in D)\le\beta=(1-z)/4$ off the root. Here $A$ is even,
$D\subseteq E(H-r)$, and $A\cup D$ connects all vertices after deletion
of $r$. We use two copies of each label of $D$.

\begin{lemma}\label{lem:plane-assembly}
If the terminal pieces have these certificates at every choice of root,
then $H(x)$ has a random tour of ratio $2-z$.
\end{lemma}
\begin{proof}
At a split root the first daughter at the prescribed root on its shore
and the second at its contraction vertex. Sample the common four bits
once and then sample the two conditional certificates independently.
The two laws agree on these bits by the rotation property and uniqueness
of $P(z,t)$. Keep the common base labels once and all purchases. Only
the first daughter can buy a common label. Every surviving star keeps
its law, and the graph off the root stays connected since a connected
shore replaces the first contraction vertex with the prescribed
incident multiset. This proves the assertion about certificates by
induction, interchanging the daughters as necessary.

At the last root keep its base labels and, if the star is empty, double
one uniformly chosen incident label. This gives a connected spanning
even multiset. The maximum load is at most
\[
 \max\left\{\tfrac12+2\beta,\ \tfrac12+(1-z-t/2)/4\right\}=1-z/2 .
\]
\end{proof}

\subsection{Two independent cuts}

\begin{lemma}[Two-thirds even-subgraph law]\label{lem:plane-edmonds}
Every loopless bridgeless multigraph $K$ has a random even set
containing each label with probability $2/3$.
\end{lemma}
\begin{proof}
Discard isolated vertices. Every remaining vertex has degree $d\ge2$.
Replace it by a cycle of length $d$, allowing a digon, and attach each
port at a different cycle vertex. The resulting cubic graph is
bridgeless. The new edges lie on cycles, and a bridge among the old
labels would remain a bridge on contracting the cycles. Every odd shore
therefore has odd boundary of size at least three. By
Edmonds~\cite{Edm65}, $\one/3$ is a convex combination of perfect
matchings. Take the complement of a matching with these marginals
and restrict to the old labels. The degree at the contracted cycle is
$2d$ less twice the number of retained cycle edges, hence even.
\end{proof}

Let $H$ be a terminal piece. Its dual $Q$ is bipartite since every
simple dual circuit crosses an even cut. It has neither a loop nor a
parallel pair by the cut bound. The graph $H-v$ is connected for every
$v$, since two components would require eight labels at $v$. Hence
face boundaries are cycles, possibly digons, and the four sectors at
$v$ are distinct. In each quadrangle of $Q$ join the two black corners
and, in a separate drawing, the two white corners. The diagonal graphs
$G_B,G_W$ are connected because $H$ is connected. Consecutive vertices
of a walk in $H$ give diagonals sharing a corner of each colour. The
faces of one drawing surround the vertices of the other, with one
crossing of dual edges per quadrangle. Thus the two graphs are dual,
loopless and consequently bridgeless.

Apply Lemma~\ref{lem:plane-edmonds} to $G_W$. Its even set gives a cut
of $G_B$, since it meets every primal cycle evenly. Use either of the
two complementary black bit functions giving this cut with equal
probability. Independently obtain white bits in the same way, reversing
the roles. Denote by $Z_E$ the law selecting a label of $H$ when the
two incident bits differ. More generally we allow any independent cut
laws of marginal $2/3$ with these fair flips. Around a star the
differences telescope, and flipping the black bits complements the
set. Writing $b,w,b',w'$ for the sector bits, the block parities are
\[
 b\oplus b',\qquad w\oplus w',\qquad
 (b\oplus b')\oplus(w\oplus w').
\]
The first two are independent of mean $2/3$, giving $P(2/3,4/9)$.
In particular the empty and full patterns each have probability
$1/18$, each consecutive pair has probability $1/9$, and each
opposite pair has probability $2/9$.

On a triangle of either diagonal graph let $p_i$ be the probability
that bit $i$ differs from both others. Then
\[
        p_0+p_1=p_1+p_2=p_2+p_0=2/3 .
\]
Thus $p_0=p_1=p_2=1/3$ uniquely. Constant triples have zero mass
and the fair flip makes the six nonconstant triples equiprobable.

\begin{remark}
The four-colour theorem gives an alternative $36$-outcome law $Z$ with
identical local triangle statistics by taking the membership bits of
independent uniform two-subsets of the four colour names in fixed proper
colourings of the two diagonal graphs, whereas $Z_E$ requires only
Edmonds~\cite{Edm65}.
\end{remark}

For $0\le\lambda\le1$ put $F_\lambda=(1-\lambda)U+\lambda Z_E$.
By Lemma~\ref{lem:local} its parameters are
\begin{equation}\label{eq:plane-mixture}
 z=\tfrac12+\lambda/6,\qquad t=\tfrac12-\lambda/18,\qquad
 \beta=\tfrac18-\lambda/24 .
\end{equation}
On a doubled triangle each link is consecutive at either end, as the
third vertex lies on one side of the digon. The link off the root is
empty with probability $(1-z)/2$ by complementation. In that event
buy a uniform label of the link, giving the required marginal $\beta$.

On an atom take a connected partition $P$, put $J=H/P$, $p=|P|$,
$m=|\delta P|$, and write $D_L=\E_L(\kappa(P,A)-1)$ for a law $L$.
We will prove, with $F=F_{27/61}$,
\begin{equation}\label{eq:plane-full}
                 D_F\le\beta(m-4)\qquad(p\ge3).
\end{equation}
Indeed adding the root as a singleton to a nontrivial partition off
the root adds four crossing labels. Deleting it changes the component
count by $-1,0$ or at most $1$ at degrees $0,2,4$, respectively,
since each piece left by an active root receives a positive even
number of its labels. Empty and full have equal probability, so
\eqref{eq:plane-full} implies \eqref{eq:rooted}. The one-part case is
automatic. Proposition~\ref{prop:completion} on $H-r$ gives the
purchases with the stated marginals.

\subsection{The cut-law estimate}
Use the lights and heavy vertices of Section~\ref{subsec:quotients}.
Put
\[
 L=53/18,\qquad B(d)=d+\tfrac12-\eta_d/36,\qquad
 \eta_8=7,\quad\eta_d=d+1\quad(d\ne8).
\]
\begin{proposition}\label{prop:plane-cut}
For every choice of the independent cut laws above and $p\ge3$,
\begin{equation}\label{eq:plane-cut}
       12D_{Z_E}\le Ll+\sum_{\text{heavy }v}B(d_v)-41/6 .
\end{equation}
\end{proposition}

\begin{proof}
We first coarsen the partition for this estimate alone. The uniform
estimate will be applied to the original quotient.
Use either of the following mergers whenever the resulting order is at least three.
\begin{enumerate}
\item Merge a connected set of $q\ge2$ heavies spanning $a\ge3(q-1)$ labels.
\item Merge a light and a heavy sharing $a\ge3$ labels or sharing two labels
consecutive at the light.
\end{enumerate}
Delete the internal labels. The resulting vertex is heavy. For the first
merger, fix a spanning tree on the merged vertices. Its expected number of
selected labels is $(q-1)/2$, and those labels form a forest. Thus the
expected increase in component excess on undoing the merger is at most
$(q-1)/2$. Indeed identifying the $q$ vertices decreases the component count
by at most $q-1$ minus the number of selected tree labels. Write
\[
                 B(d)=(35d+17+2\one_{d=8})/36 .
\]
The degree-eight terms of the original heavies only increase the gain. Only
the merged vertex can contribute $-2/36$. The gain on the right of
\eqref{eq:plane-cut} on undoing is at least
\[
 \frac{70a+17(q-1)-2}{36}\ge\frac{227(q-1)-2}{36}>6(q-1),
\]
which pays the cost. For the second merger the gain is at least
$L+[35(2a-4)-2]/36$. The excess increases by at most the indicator of missing
all mutual labels. With $a=2$ this probability is $1/6$, and with $a\ge3$ it
is $1/18$, by evenness at the light. Again the gain suffices.

Repeat until no such step remains. At order at least four all multiplicities
are now at most two, and two labels from a light to the same heavy are
opposite in the rotation. We will also use the exclusion of larger first-type
mergers when at least two vertices lie outside the proposed group.

At order three there are at most two lights by simplicity. With two, each active light
reaches the heavy and $D_{Z_E}\le2/18$. With one, the heavies share at least
four labels by summing their degrees. Charge the empty light and the event of
missing all heavy-heavy labels, giving $D_{Z_E}\le1/18+1/2$. With none, a
fixed two-edge tree retains one edge in expectation, giving $D_{Z_E}\le1$.
Substitution of $B(6)=6+11/36,\ L=53/18$ proves \eqref{eq:plane-cut} in all
three cases.

Suppose from now on that $p\ge4$ and no merger applies. We count
in units of one twelfth of a component. The rotations at surviving
lights are those of the atom. All selections are projections of the
original sample, including after a merger.

\subsubsection*{Charges and two exceptional events}

A selected light of degree two is a \emph{turn} if its labels are consecutive
and a \emph{crossing} if they are opposite. A \emph{diamond edge} is a
light-light edge $xy$ with two distinct common light neighbours $a,b$ in the
atom. Every triangle in a plane atom is facial. Otherwise the three vertices
would supply at least eight exits into the two sides, with only six available.
There cannot be a $K_4$, since it would have a proper four-cut. In particular
the two triangles at a diamond edge are facial, the other two vertices are
nonadjacent, and there are no further common neighbours. A facial triangle
cannot have all labels selected under $Z_E$. The three other faces across its
sides are pairwise adjacent in the opposite diagonal graph, so the triangle
law excludes equal bits on them in every outcome of positive probability.

Call a light \emph{special} if it is incident with at least three triangular
faces all of whose vertices are lights. For a turn at $y$ count a mark for
each unselected diamond edge $yx$ whose other endpoint $x$ is a crossing.
Write $j\le2$ for the mark count. Give each light the indicated charge.
\[
\begin{array}{c|c}
\text{light status}&\text{charge}\\ \hline
\text{isolated}&12\\
\text{full}&1-\one_{\text{special}}\\
\text{turn}&3-j/2\\
\text{crossing}&2
\end{array}
\]
A heavy with $u$ unused incidences receives
\[
 h(u)=\min\{12,\ 2u+\tfrac{11}{18}\gamma(u)\},\qquad
 \gamma(0)=1,\quad\gamma(2)=\gamma(4)=1/2,\quad\gamma(u)=0\ (u\ge6).
\]
Residual degrees are even. A heavy with $u\ge6$ pays a whole component on its own.

Add two event charges.
\begin{enumerate}
\item Add two for each diamond edge whose two triangles have their four
perimeter edges as an entire selected component, with the common edge absent.
\item Add one for an isolated light surrounded by a selected component that is
a simple five-cycle of lights, with the four spokes going to four distinct
crossings on that cycle in a disc otherwise empty of the quotient. Count at
most once per centre. Its neighbours determine the surrounding component if
present.
\end{enumerate}

Let $T$ be total charge. We claim
\begin{equation}\label{eq:plane-mean}
 \E_{Z_E} T\le L l+\sum B(d).
\end{equation}
For $d=6,8$ pairing complementary outcomes gives mean heavy charge at most
$d+11/36$, since $\gamma(u)+\gamma(d-u)\le1$. This is at most $B(d)$. For
$d=10$ the sum of the two $\gamma$-values is at most $1/2$ unless one residual
is zero, when the cap more than offsets the extra. The mean is at most
$10+11/72<10+7/36=B(10)$. For $d\ge12$ the cap suffices.

Here is the exact mark calculation. At a diamond edge $xy$ let $b,w$ be the
two triangular faces and write the incident dual quadrangles in either
direction as
\[
 b,w,b_1,w_1,\qquad b,w,b_2,w_2 .
\]
The two quadrangles at the other corners are $b,w_1,b_3,w_2$ and $w,b_1,w_3,b_2$. Hence
$b,b_1,b_2$ and $w,w_1,w_2$ form triangles in the respective diagonal graphs.
The event that $x$ crosses with $xy$ absent has probability $2/9$. Given this,
the bits of $b,w$ agree, and $b_1,w_1$ have opposite bit to them. Given the
common bit, the triangle law makes the remaining bits at $b_2,w_2$ independent
and fair. Their conditional law is independent of that common bit.
Consequently at $y$ we have isolation, crossing and turn with probabilities
$1/4,1/4,1/2$. Each direction thus gives a mark with probability $1/9$. The probability that both ends cross with $xy$ absent is $1/18$.
This is necessary for the first event charge, since the two perimeter
labels flank the absent label at each end. The expected discounts of the two directions therefore pay the entire
first event charge.

A centre for the second event is special. Exactly three sectors are
triangular. One cycle vertex has no spoke, so exactly one sector is a
quadrilateral. Triangles of lights here are actual triangles in the atom,
hence facial there. The event probability is at most $1/18$ per special light
and the full-star discount returns $1/18$ per special light. The mean light
charge per vertex, with all these expenses included in aggregate, is bounded
by
\[
 \frac{12+1+8\cdot3+8\cdot2}{18}
 =53/18.
\]
This proves \eqref{eq:plane-mean}.

\subsubsection*{Components with a large exterior cut}

Fix an outcome. Work with the drawing of a single connected selected component
$K$, omitting all other vertices and edges. Isolates are paid for. First
suppose some connected component of the \emph{underlying} graph $J-V(K)$ has
at least six labels to $K$. We show that $K$ receives at least twelve. Assign the two event
charges to the perimeter or surrounding component, respectively.
In particular the extra unit for the second event is assigned to
the five-cycle, while the centre keeps its twelve units.

Each unused label with both ends in $K$ is called a chord, and contributes a
packet of two residual incidences in one face of $K$. Each connected component
of $J-V(K)$ gives one more packet consisting of all its labels to $K$, also in
one face by connectedness. Each such exterior packet has even size at least
four. Size four means a single outside light since $K$ has at least two
vertices. At a crossing the two unused incidences lie in \emph{distinct}
faces. Indeed a connected even graph has no bridges, so a selected edge
through this degree-two vertex lies on a simple circuit separating the two
sides. At a turn they lie in the same face.

Two facts control the discounts.
\begin{itemize}
\item At a marked turn $y$ both unused labels are chords. For a mark from $x$,
the two edges from $x$ to the tips of the diamond are selected. At $y$ exactly
one of its two edges to those tips is selected, since they flank the absent
$yx$ and the selected pair is consecutive. Thus $y$ is in the component of
$x$, and its other unused edge goes to a tip in the same component.
\item A full special light forces at least three distinct chords. The other
edge of each of its light triangles is unused by the triangle observation and
has both ends in the component.

\end{itemize}
Let $s$ count degree-two lights, $c$ the crossings among them, $f$ the full
lights and $q$ the heavies of $K$. Put $R=\sum u$ over its heavies and
$r=2s+R$, its total residual incidence count. We may assume every heavy has
$u\le4$, else the claim holds. Each degree-two light pays at least $2$. Thus
for $r\ge12$ the charge is at least $2r-2s\ge r$, giving the claim. For
$r\le10$ there are at most two chords by the exterior hypothesis. Full lights
then pay one. Write $\Gamma=\sum\gamma(u)$. Before event charges,
the total on $K$ is
\begin{equation}\label{eq:plane-residual}
 2r-s-c+f+\tfrac{11}{18}\Gamma-\tfrac12\sum j.
\end{equation}
The possible packet sizes are $6$ for $r=6$, $8$ or $6+2$ for $r=8$, and $10$, $8+2$,
$6+4$ or $6+2+2$ for $r=10$. Call the $f+q$ vertices other than degree-two
lights the hubs of this component.

\smallskip\noindent\emph{Residual six.}

There is one packet, so $c=0$, with no marks. We need
\[
                         f+\tfrac{11}{18}\Gamma\ge s .
\]
The case $s=0$ is immediate. Assume $s\ge1$. Each turn sends at most one
selected label to any particular hub by the merger restrictions. Without hubs
there would be a selected light triangle.

First suppose all hubs are heavy. Their selected degrees sum to at least
$6q-R=6(q-1)+2s$, with at most $2s$ incidences going to turns. For $q=1$ the
capacity at turns is only $s$, impossible. For $q\ge2$ there are at least
$3(q-1)$ internal heavy labels. Even if this heavy subgraph is disconnected,
some connected component of order $b\ge2$ spans at least $3(b-1)$ labels, by
summing over components. There is a turn and an exterior vertex outside it.
The first merger would apply, a contradiction.

Now $f\ge1$. With at least five hubs, or four hubs including at least two full
lights, the inequality holds. Indeed $R=0,2,4$ for $s=3,2,1$, so the reduction
of $\Gamma$ from $q$ is at most $0,1/2,1$, respectively. With four hubs and
$f=1$ only $s=3$ needs checking. With three hubs only $s=3$ or $s=2,f=1$ needs
checking.

In these outstanding three- and four-hub cases a full light cannot have a
doubled edge to a heavy. Such a digon would be opposite at the full light and
the other two selected labels there would point to opposite sides. All turns
must lie on the side of the unique exterior packet. On the other side at most
two further hubs are available. If there is just one, it receives at most one
label from the full light and at most two from the heavy, but needs selected
degree at least four. If there are two, we are in the four-hub case, both are
heavy and each needs six selected incidences. Together they can receive at
most four mutual incidences, four from the heavy on the digon and one from its
light. This is insufficient.

With three hubs the number of hub-hub edges is at least $q+3$, by summing
their degrees, deducting $R$ and at most $2s$ contacts with turns, and
dividing by two. With $q=1,2$ the maximum is $3,4$, respectively, by the
preceding exclusion. With $q=0$ the three full lights already pay the bonus.

It remains to exclude $f=1,q=3,s=3$. The hub degree sum is at least 22,
requiring at least eight hub-hub edges. There are at most five edges among the
three heavies by the first merger, since six would force a connected triple,
and at most three to the full light. Equality throughout follows. The heavy
multiplicities are $2,2,1$, the full light is adjacent to all three, and each
turn joins two distinct hubs. The hub drawing alone is $K_4$ with two edges
doubled. Every face is a triangle or digon. Indeed in a plane $K_4$ every face
is a triangle by Euler's formula, and either added parallel edge splits a
triangular face into a digon and triangle.

All three paths through turns must be drawn in a single face of this hub
drawing since every turn sees the unique exterior packet. No two of these
paths can have the same pair of ends. Otherwise the two paths bound a lens
inside the face, and the only face that can touch both their interiors is
between them. The third path cannot touch this face from outside the lens. If
inside, it must join the same two ends, since no other hub is inside, and
separates the first two paths. Thus the three paths use the three different
pairs of a triangular face. Each incident hub receives two new contacts,
impossible since the full light requires exactly one beyond its three direct
contacts. If the full light is not a corner of this face it receives no
contact, which is also impossible since it needs exactly one.

Finally suppose there are at most two hubs. A sole full light would need
four neighbours among at most three. Two full
lights suffice for $s\le2$, and for $s=3$ equality in the capacity $2+2s=8$
would force a selected light triangle. With one heavy and one full light the
requirement is at least $10-R=4+2s$ and the capacity at most $4+2s$. Equality
forces a double edge between them and every turn adjacent to both. The full
light has degree four, so $s=2$. The double edge is opposite at the light and
separates the two turns into distinct sides of its digon. Both turns have
residual incidences, contradicting the single packet.

\smallskip\noindent\emph{Residual eight.}

With no chord there is a single packet, no crossing and no discount, so
$2r-s\ge12$. Otherwise there is a six-packet in a face $F_0$ and one chord.
There are no marks. If the chord is in $F_0$ again there are no crossings.
Otherwise $c\le2$. We need the bonuses in \eqref{eq:plane-residual} to cover
$s+c-4$. For $s\le2$ there is nothing to cover. For $s=3$, $R=2$ and there is
a heavy. Three or more hubs give $f+\tfrac{11}{18}\Gamma\ge1$, as does a full
light alone. For $s=4$, $R=0$ and four or more hubs give at least two, as do
two full lights or one full light and two heavies. Thus the only outstanding
cases with at least two hubs have $c=2$, with
\[
              (s,f,q)=(3,0,2),\ (4,0,2),\ (4,1,1),\ (4,0,3).
\]

In these cases the chord joins the two crossings. Both crossings see $F_0$ and
the same second face, that of the chord. The subgraph of selected edges
directly between hubs is connected. Indeed the minimum selected hub degree
sums are respectively $10,12,10,18$. Deducting at most $2s$ contacts and
dividing by two gives at least $2,2,1,5$ direct hub edges respectively, which
proves connectivity by the bound of two per pair.

Every chain of degree-two lights between hubs, possibly returning to the same
hub, is an arc inside a face of that connected hub drawing. Here a chain is
maximal, with its internal vertices all degree-two lights. Two different
chains cannot border the same two distinct faces of $K$. To prove this, insert
the first chain and then the second before inserting the rest. The second is
inside just one face after the first insertion. The first chain already has
distinct faces on its two sides, since its ends are joined in the connected
hub drawing, or it is itself a circuit. Further insertions only subdivide
faces. Thus the second chain cannot see faces on both sides of the first.

The two crossings are therefore on the same chain. They cannot be consecutive,
since their unselected chord would duplicate a light-light label. Thus at
least two selected edges run between degree-two lights. This lowers the
possible hub contacts from $2s$ to $2s-4$, raising the four lower bounds on
direct hub edges to $4,4,3,7$, respectively. Each exceeds capacity.

Consider the remaining cases with one hub and positive shortfall. For $s=3$ we
must have $c=2$. For $s=4$ both chord ends are degree-two lights, and each
must have its other unused incidence in $F_0$, so again $c=2$. Thus
\emph{every} degree-two light is incident to $F_0$. The selected component
with the hub removed consists of paths, each forming a circuit through the hub
on restoration. There are at least two such circuits since the hub has
selected degree at least four. None can be a digon. Indeed its degree-two
light would have to be a crossing by the merger restrictions. On the side away
from $F_0$ there cannot be any other circuit, since its lights must see $F_0$.
The chord there would have to join the light to the hub, giving a forbidden
third parallel label. Every circuit thus uses at least two lights. This leaves
only $s=4$ with two triangles through the hub. The face meeting all four
lights is their common exterior on the sphere, and each other face is a
triangle. A chord in either triangle between its two lights would duplicate
their edge. This is impossible.

With no hub the component is a four-cycle. A chord joins opposite vertices,
making a diamond, and the two-unit event charge pays the shortfall.

\smallskip\noindent\emph{Residual ten.}

If there is a mark, the two chords share the marked turn and the other ends
supply at most two crossings, since all other incidences belong to a single
six-packet. There is only one marked turn, as two distinct light-light chords
from it go to distinct lights. Hence $s+c+\sum j/2\le5+2+1=8$. This suffices
in \eqref{eq:plane-residual}.

Otherwise $c\le4$ since at least six incidences are in a single face. Only
$s=5,c=4$ can need a bonus. Here $R=0$, so a full light or two heavies
suffice. A sole heavy would give a union of at least three circuits through
that hub, internally disjoint, by splitting the component at the hub. Each
circuit uses at least one light. The four crossings each have an incidence in
the large face and one outside it. The latter four incidences form either a
single packet of four or two chords. In this bouquet of circuits, two distinct
faces share degree-two vertices on at most one circuit. To see this, each
circuit separates its own two sides and has one face along each side away from
the common hub. Any other circuit lies on just one side of it and cannot
border both those faces. A single four-packet would therefore require four
lights on one circuit, leaving only one for at least two other circuits. With
two chords, each chord joins two lights on a common circuit by the same
argument. Those lights must be nonadjacent by simplicity. If the circuits are
distinct they each require at least three lights, and if the same it requires
four. Both are impossible.

Without hubs this is a five-cycle. Each of four crossings has one unused
incidence on the side away from the large packet. These exhaust the other four
incidences. Two chords there would have disjoint ends, impossible since any
two diagonals of a pentagon with disjoint ends intersect inside the disc. Thus
the four incidences go to a single outside light. That disc contains only the
light and its spokes by connectedness and exhaustion of the incidences. The
second event charge pays the missing unit.

\subsubsection*{The first component and small exteriors}

We prove $\E_{Z_E}(12\kappa-T)\le5$. In a disconnected sample an unpaid
component must be nontrivial, and by the preceding count all components of its
underlying exterior are singleton lights. Those lights are selected isolates.
Thus there is at most one possible exception. Say it has $k\ge1$ such outside
lights. Its residual count is at least $4k$. A heavy with residual at least
six already pays twelve. Otherwise at residual at least eight the bound
$2r-2s\ge r$ gives at least eight, and at residual at least twelve there is no
deficit. At residual six there is one four-packet and a single chord. There
are at most two crossings, no marks and no full special light. Consequently
the charge is at least $12-s-c\ge7$. At residual four all incidences are in a
single packet, so there are no crossings or marks, and no full special vertex.
With $s\le1$ the charge is at least seven. With $s=2$ we have $R=0$, and need
one hub bonus. Without a hub there could only be a light digon. Two hubs
suffice, and a single full light would also suffice. A single heavy would need
at least six selected contacts with two turns and can have at most two. Thus
disconnected deficit is at most five, and is nonpositive if $k\ge3$.

Pair complementary samples. If both samples are disconnected, the joint
deficit is at most $5+5=10$. In a connected sample a single degree-two light pays at
least two. If none exists, no full special light is possible, since its forced
light-light chords have endpoints which cannot be full. Every vertex then pays
at least $11/18$. Thus the connected deficit is at most ten. This suffices if
its complement has no deficit. If both are connected, each light has degree
two in both, paying at least four jointly. Each heavy pays at least twelve
jointly, by the cap if one residual is at least six and by $2d\ge12$
otherwise. Thus joint charge is at least $4p\ge16$, enough for joint deficit
at most ten.

It remains that the sample is connected and its complement is disconnected
with positive deficit. The complement has the exceptional component and
$k=1$ or 2 isolated lights. After paying the isolates' twelve units each, the
joint charges have at least four from every other light and twelve from every
heavy, as above. This is at least fourteen. Indeed with a heavy there are at
least $p-k\ge2$ remaining vertices, and without heavies $p\ge6$ by planarity
and simplicity of the atom. The joint deficit is again at most ten. This
proves the expected bound. Subtracting twelve and using \eqref{eq:plane-mean}
gives the stronger constant $-7$ in place of $-41/6$ on quotients of
order at least four admitting no merger. Undoing the mergers and using
the order-three check proves \eqref{eq:plane-cut}.

\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:plane-improved}]
For $p\ge4$ Corollary~\ref{cor:uniform-quotient} gives
\[
 D_U\le-5/16+3l/16+\sum u_d,\qquad
 u_d=(d/2-1)/16+2^{\lfloor d/4\rfloor-d}.
\]
For even $d\ge6$, $u_d\le(d-1)/32$, with a saving of $1/64$ at $d=8$. Put
$a=7/3-1/\lambda$. In
\[
 \frac{12}{\lambda}\{\beta(m-4)-(1-\lambda)D_U\},
 \qquad m=2l+\tfrac12\sum d ,
\]
the lower bound from this estimate has constant term $-7+9a/4$, light
coefficient $3-3a/4$, and heavy coefficients at least
\[
            d+1/2-3(d+1)a/8 ,
\]
with the additional $12(1/\lambda-1)/64$ at degree eight. At $\lambda=27/61$
we have $a=2/27$. Thus the constant is $-41/6$, the light coefficient is
$53/18=L$ and the heavy coefficients dominate $B(d)$, including the adjusted
degree eight. Thus \eqref{eq:plane-cut} gives \eqref{eq:plane-full}.
Both the light and degree-six comparisons require $a\le2/27$.

For $p=3$, the two-light case has $m\ge7,\ D_U\le2/8,\ D_{Z_E}\le2/18$. The
one-light case has $m\ge8,\ D_U\le1/8+1/8,\ D_{Z_E}\le1/18+1/2$, by charging
an isolated light and the absence of three specified heavy-heavy labels, which
have independent uniform bits under $U$ by the cut bound. With no lights
$m\ge9,\ D_{Z_E}\le1$, and $D_U\le3/32$ since the excess is at most the number
of isolates on three vertices and each heavy has isolation probability at most
$1/32$. In the three rows respectively,
\[
 34D_U+27D_{Z_E}\le
 \begin{cases}
 23/2 & (l=2),\\
 47/2 & (l=1),\\
 483/16 & (l=0).
 \end{cases}
\]
Each bound is at most $13(m-4)/2$ at the indicated minimum, proving
\eqref{eq:plane-full}. By \eqref{eq:plane-mixture},
$(z,t,\beta)=(35/61,29/61,13/122)$. The rooted construction and
Lemmas~\ref{lem:plane-assembly} and~\ref{lem:loads-to-gap} give the result.
\end{proof}

\subsection{An obstruction for arbitrary cut laws}
For the mixture \eqref{eq:plane-mixture}, a guarantee uniform in the
choice of the two cut laws requires $\lambda\le1/2$ in the rooted
test and $\lambda\le207/431$ in the full test. We give the examples
explicitly. Both use cuts from fixed colourings, hence are admissible
also in the larger class of cut laws.

Take $p\ge3$ internally disjoint paths of length three with the same two ends,
drawn in cyclic order on the sphere. Denote the resulting bipartite plane
graph by $S$. Each of its $p$ faces is a hexagon. Fill every face as follows.
Write its boundary as $v_0,\ldots,v_5$, with $v_0$ black. Insert a concentric
hexagon $u_0,\ldots,u_5$, the six edges $v_i u_i$, and a new black centre
joined to $u_0,u_2,u_4$. Indices are cyclic. The resulting simple plane
bipartite graph $Q$ has six annular and three central quadrangles per old
face.

All four-cycles are facial. None lies in $S$, whose cycles have length six.
Entering a patch and leaving it at a different boundary vertex uses at least
three edges, with equality only through two consecutive ring vertices. Thus a
four-cycle meeting the boundary and the patch is an annular face. Inside the
ring a four-cycle must use the centre and a length-two ring arc between its
neighbours, a central face. Hence $T_p=Q^*$ is a plane atom of order $9p$.
Indeed it is loopless and quartic, and any primal cut gives an even dual set.
A nonempty such set has at least four edges, with equality only on a facial
square isolating one primal vertex. Parallel primal labels would contradict
this cut property.

On both sides give all old vertices colour 0. In every patch give
$u_0,u_2,u_4$ the three colours $1,2,3$ in any order, the other ring vertices
colour 1 and the centre colour 0. Every annular diagonal joins an old vertex
to a ring vertex. Each central face has diagonals between two differently
coloured even-index ring vertices and between the centre and an odd-index ring
vertex. These are proper colourings. For $p\ge3$ one may even vary the
odd-index ring colours among $1,2,3$ to use all four names on each side.

Contract each patch's nine primal vertices to a part. They form a connected
set since the annular faces make a cycle of adjacencies and each central face
meets the annulus. The quotient is a $p$-cycle with each link tripled, with
$m=3p$. Under $Z$ every crossing label compares the black bit of
colour zero with the white bit of colour zero. Thus all have the
same fair bit and
\[
                   D_Z=(p-1)/2,\qquad
      \lim_{p\to\infty}D_Z/(m-4)=1/6 .
\]
By Lemma~\ref{lem:projection} the uniform projection has the same
parity on every link, fair between odd and even, with
independent uniform patterns of that parity conditional on it. Odd connects
the cycle. In the even sector the number $B$ of empty links is binomial with
parameters $p,1/4$, and the excess is $(B-1)_+$. Hence
\[
                D_U=p/8-1/2+\tfrac12(3/4)^p .
\]

For the rooted test delete a vertex corresponding to a central quadrangle and
leave its eight patch mates together. This is still a connected part and no
crossing label is deleted. The component count on the quotient is unchanged
for each sample, and $m'=3p$. In particular
\[
 D_{F_\lambda}-\beta m'
      =\frac{(2\lambda-1)p}{4}-\frac12
             +\frac{1-\lambda}{2}(3/4)^p .
\]
For every $\lambda>1/2$ this is positive for sufficiently large $p$, for
instance $p=10$ at $3/5$. The full test has the smaller budget $\beta(3p-4)$
and also fails. At $\lambda=1/2$ the rooted difference stays negative. At
$p=3$ the \emph{full} test already fails at this weight. We have $D_U=11/128,\
D_Z=1$, so the full inequality is
\[
 \frac{11+117\lambda}{128}\le 5(1/8-\lambda/24)
 \quad\Longleftrightarrow\quad \lambda\le207/431 .
\]
For these partitions the rooted threshold is exact, since the rooted
difference increases in $\lambda$ and is negative at $1/2$. For the
full test it remains to check that no $p\ge4$ lowers the threshold
from $p=3$. At $\lambda=207/431$ the full difference is the rooted
difference plus $4\beta$. It decreases with $p$ and vanishes at three.
Thus the corresponding ratios $2-z$ are bounded below by $17/12$
and $612/431$, respectively. With the analytic bound $u_6 = 5/32$ in place of
the exact $D_U$, the threshold is $\lambda \le 7/15$, that is, $64/45$.
This argument leaves open the effect
of choosing the cut laws to suit the atom.

\subsection{Four thirds}
\begin{proposition}\label{prop:plane-octahedra}
The ratio $4/3$ holds for plane decompositions with only octahedra
and doubled triangles, and for arbitrary decompositions consisting
solely of doubled triangles.
\end{proposition}
\begin{proof}
Take $\lambda=1$. The dual of the octahedron is the cube and both
diagonal graphs are $K_4$. Each bit class on each side has size two
by the triangle law. The dual edges of the unselected crossing labels
therefore lie in two disjoint copies of $K_{2,2}$. Their cycle-space
dimension is $\kappa(P,A)-1$. Indeed even dual sets correspond to
primal cuts, and these cuts are precisely the bit functions constant
on parts and on selected components, modulo the common flip.

Every cycle in these two copies is a facial square of the cube and
contributes one to the dimension. The square at a vertex survives
the crossing restriction exactly when that vertex is a singleton
part, since a connected nonsingleton part contains a neighbour of
each vertex in it. Its star is empty with probability $1/18$. Thus
\[
 D_{Z_E}=l/18\le(2p-4)/12\le(m-4)/12\qquad(p\ge3).
\]
Apply the rooted construction with $\beta=1/12$.

For the second assertion no rotation system is given. At every vertex
assign odd-block probability $2/3$ to the natural pairing and to one
chosen transverse pairing, and $4/9$ to the remaining pairing. At a
join with different natural pairings choose both natural pairings for
the value $2/3$. When they agree choose the same transverse pairing
on both sides. These choices are independent at distinct join vertices.

On each doubled triangle use the following two cases. With probability
$1/3$ take whole links or empty links, starting fairly and changing
status at two uniformly chosen corners. With probability $2/3$ take
one label per link. In this case the three odd-block indicators for
the chosen transverse pairings are successive binary differences of
the three link choices, each shifted by a fixed bit. Their sum modulo
two is prescribed, and every triple of this parity has two complementary
lifts. For even parity take two ones uniformly. For odd parity take
three ones with probability $1/2$ and each singleton with probability
$1/6$. Lift fairly. Each indicator has conditional mean $2/3$, and
the other transverse indicator is its complement in this case. In
the whole-link case both transverse indicators record a change.
Thus the required probabilities are $2/3$ and
$(1/3)(2/3)+(2/3)(1/3)=4/9$. Each link is empty with probability
$1/6$, so the same purchase rule works. The proof of
Lemma~\ref{lem:plane-assembly} uses only agreement of the labelled
star laws and applies at every join.
\end{proof}

\section{Further tests for atoms}\label{sec:further-tests}

We say that an even atom satisfies \emph{Condition $E$} if it has a
perfect matching $M$ such that $H-M$ has no bridge. We call such a
matching good. The complement may be disconnected. In odd order we
use the same convention for a matching missing just one vertex.
By Lemmas~\ref{lem:matching-factor} and~\ref{lem:near-matching},
a good matching gives (T1) or (T2) of Theorem~\ref{thm:atom-tests}.
In particular these tests may be used on different atoms of the
same decomposition.

\subsection{The extension to order twenty}

\begin{theorem}[Finite check at order twenty]\label{thm:twenty}
Every even atom of order at most $20$ satisfies Condition $E$.
Consequently, if the even atoms in a four-cut decomposition of $H(x)$
have order at most $20$ and the odd atoms have order at most $13$,
there is a random tour with $\E W_e\le(10/7)x_e$ for every edge $e$.
\end{theorem}

Theorem~\ref{thm:small-orders} proves the assertions through even order
$18$ and odd order $13$ by hand. Only the extension to order $20$
uses enumeration. We give the reduction first, then specify the census
and the two independent checks of the remaining matching patterns
(archived in \texttt{verifiers/order20\_condition\_e/}).

\begin{lemma}\label{lem:twenty-blocks}
Suppose $H$ is a counterexample of order $20$. For every perfect
matching $M$, the graph $G=H-M$ is connected with just one bridge.
Its shores have orders $7,13$ or $9,11$. Only the smaller shore has
a Hamilton cycle.
\end{lemma}
\begin{proof}
A perfect matching exists by Lemma~\ref{lem:app-matching} applied
to $\one/4$. Fix one and delete the bridges of $G$, calling the
remaining components blocks. Suppose there are at most four bridges
and every block has a Hamilton cycle. Their union $F$ is a $2$-factor,
so $N=E(G)\setminus F$ is a perfect matching. A bridge of
$H-N=F\cup M$ would cut off a union of whole cycles. Only this bridge
and at most four old bridges could cross that cut in $H$, since all
other edges of $N$ are internal to blocks. Both shores have at least
three vertices, a contradiction. This argument also applies to
disconnected $G$.

At least one bridge exists. Contracting the blocks gives a forest.
Each leaf represents an odd number of vertices, at least five by
simplicity and the degree sum. Five is excluded by
Lemma~\ref{lem:five-shore} and Theorem~\ref{thm:small-orders}.
Thus there are just two leaves, since $3\cdot7>20$. The nontrivial
tree is a path. An isolated block is cubic and has even order at
least six, since a $K_4$ has boundary $4\cdot4-2\cdot6=4$ in $H$.
An internal block of the path has two vertices of degree two and
all others of degree three, hence even order at least four. Indeed,
a nonsingleton bridgeless block has minimum degree two, and a singleton
would be incident with three bridges.

A disconnected $G$ can therefore have only two end blocks of order
seven and one cubic component of order six. With at least two bridges
the only paths, up to reversal, have orders $(7,4,9)$ and $(7,6,7)$.
All end blocks here have Hamilton cycles by
Lemma~\ref{lem:hamilton-shore}. The internal block of order four is
$K_4$ minus an edge. A simple cubic graph of order six is $K_{3,3}$
or the triangular prism, by taking complements. Each has a Hamilton
cycle avoiding any specified edge. In $K_{3,3}$ delete a perfect
matching through that edge. In the prism choose two rungs and join
their ends by the two-edge path in each triangle. To omit a rung use
the other two, and to omit a triangle edge use the rungs at its ends.

For an internal block of order six let $u,v$ have degree two. If
nonadjacent, add $uv$ and use a Hamilton cycle avoiding it. Otherwise
their other neighbours $x,y$ are distinct, since a common neighbour
would have a bridge to the remainder. The other four vertices induce
$K_4-xy$, giving a spanning $y,x$-path which closes through $u,v$.
The preceding block argument excludes all these cases. With one
bridge the two orders must be as stated, and the same argument
excludes a Hamilton cycle in the larger shore.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:twenty}]
Use Lemma~\ref{lem:twenty-blocks}, writing $S_1,S_2$ for the shores
in increasing order and $b_1b_2$ for the bridge. Write $d_J(C)$ for
the number of edges of $J$ leaving the vertex set of a cycle $C$.
Fix a Hamilton cycle $C_1$ in $S_1$. For each $2$-factor of $G[S_2]$
consisting of an odd cycle $C$ and an even cycle $C'$, put
\[
              M'=E(G)\setminus E(C_1\cup C\cup C').
\]
This is a perfect matching. Contract the three cycles in $H-M'$.
The contraction preserves bridges since each contracted edge lies
on a cycle. A loopless multigraph on three vertices has a bridge
exactly when some degree is one, since a bridge separates a singleton
from the other vertices on one side of a cut. The degree at the first cycle is
$|\delta_M(S_1)|\ge5$, and $d_M(C')$ is even. Consequently
\begin{equation}\label{eq:twenty-obstruction}
        H-M'\text{ has a bridge}\quad\Longleftrightarrow\quad d_M(C)=1 .
\end{equation}
An isolated contracted vertex causes no difficulty. In a counterexample
this equality must hold for \emph{every} such $C$.

\smallskip\noindent\emph{Census of shores.}
Suppress $b_i$ in $G[S_i]$ and mark the new edge. The base is a
connected bridgeless cubic multigraph. Only the marked edge may have
a parallel mate, and it has at most one. Conversely subdivision of the
marked edge recovers the shore. For base order $h$ enumerate connected
simple cubic graphs with each possible edge marked. For the double
case enumerate connected simple graphs with two adjacent vertices of
degree two and the rest of degree three, adding a marked copy of the
edge between those vertices. This is exhaustive since removing one of
two parallel copies preserves connectivity. After subdivision discard
graphs with a bridge and identify isomorphic shores preserving the
subdivision vertex. At orders $11,13$ discard Hamiltonian shores by
extending a simple path from the subdivision vertex in every possible
way and testing closure at full length. The counts, cross-checked by
simple graph generation and by generation allowing multiplicities, are
\[
\begin{array}{c|c|rr|r}
 |S_i|&h&\text{simple base}&\text{double base}&\text{total}\\ \hline
 7&6&3&1&4\\
 9&8&14&4&18\\
 11&10&2&0&2\\
 13&12&11&2&13
\end{array}
\]
Thus there are $18\cdot2+4\cdot13=88$ pairs of shores. The following
table specifies all the larger shores. Use zero-based graph6 numbering.
A star means that the encoded simple graph receives a second copy of
the indicated edge before subdivision. The last two columns give the
number of two-cycle factors and the minimum of $d_G(C)$ over them.
To reproduce them, delete from $G[S_2]$ in turn each perfect matching
of $G[S_2]-b_2$ and keep the results with two components. In computing
$d_G(C)$ include the bridge precisely when $b_2\in V(C)$.

\begin{center}
\small
\begin{tabular}{clcrr}
\toprule
$h$&graph6&marked edge&factors&minimum\\
\midrule
10&\verb!ICOf@pSb?!&$(0,3)$&4&5\\
10&\verb!ICQRD_kQ_!&$(2,8)$&4&3\\
12&\verb!K?AEEDcF@oF?!&$(5,8)$&8&3\\
12&\verb!K?`@E`gFCKEO!&$(0,4)$&5&3\\
12&\verb!K?`@E`gFCKEO!&$(0,10)$&6&3\\
12&\verb!K?`@E`gFCKEO!&$(2,6)$&6&3\\
12&\verb!K?`@E`gFCKEO!&$(2,8)$&4&5\\
12&\verb!K?`@EQgLAcAo!&$(3,11)$&6&3\\
12&\verb!K?`@EQK[?kEO!&$(1,5)$&4&3\\
12&\verb!K?`@CrGT@KEO!&$(1,5)$&4&3\\
12&\verb!K?`@CrGT@KEO!&$(3,9)$&4&3\\
12&\verb!K?`CRAWK`gGg!&$(2,10)$&6&3\\
12&\verb!K?`CPagWagAg!&$(2,9)$&4&3\\
12&\verb!K?`@C`oD`WHO!&$(0,7)^*$&4&5\\
12&\verb!K?`@C`SR@cDO!&$(0,7)^*$&8&3\\
\bottomrule
\end{tabular}
\end{center}

In twelve rows, accounting for $18+11\cdot4=62$ pairs, take $C$
with $d_G(C)=3$. Equation~\eqref{eq:twenty-obstruction} gives
$d_H(C)=3+1=4$, impossible for a proper cut.

\smallskip\noindent\emph{The remaining $26$ pairs.}
For each of the three remaining rows let $\mathcal O$ consist of the
odd vertex sets from its two-cycle factors. In each case these are
four distinct five-sets. The finite test uses only $|S_1|$ and the
larger shore. Let $T$ consist of vertices of $S_2$ matched to $S_1$
and $N$ of matching edges internal to $S_2$. Necessarily
\[
 |T|\text{ odd},\qquad 5\le |T|\le |S_1|,\qquad
 N\text{ a perfect matching of }\overline{G[S_2\setminus T]} .
\]
The lower bound follows from the cut of $S_2$ and the last condition
from simplicity. A pattern survives only if
\begin{equation}\label{eq:twenty-pattern}
       |T\cap O|+|\delta_N(O)|=1\qquad(O\in\mathcal O).
\end{equation}
Here $N$ is regarded as a matching on $S_2$ with $T$ uncovered.
Discarding all constraints inside $S_1$ can only enlarge the list.

The following are the counts of the exhaustive check. For each
admissible size take every subset $T$ of that size. On the remaining
set $R$ take its least vertex $a$ and branch once for each
$b\in R\setminus\{a\}$ nonadjacent to $a$ in $G[S_2]$, appending
$ab$ and removing $a,b$. At $R=\varnothing$ count one pattern and
test \eqref{eq:twenty-pattern}. Each matching occurs once, since
its partner of $a$ determines exactly one branch.
\[
\begin{array}{c|c|r|r|r}
 h&\text{marked edge}&\text{shore pairs}&(T,N)&\text{survivors}\\ \hline
 10&(0,3)&18&3\,087&0\\
 12&(2,8)&4&56\,952&0\\
 12&(0,7)^*&4&56\,950&0
\end{array}
\]
An independent Boolean satisfiability check using PySAT and CaDiCaL
also returned infeasibility on these three shores. Equivalently, use
one binary variable for each available matching edge, require exactly
one incident edge per vertex, at least five edges between the shores
and exactly one leaving each $O\in\mathcal O$. One may allow every
edge inside $S_1$ and between the shores, since any admissible $T$
can be matched injectively into $S_1$ and the remaining even number
of vertices paired arbitrarily. Thus the explicit enumeration and
the satisfiability check test the same necessary conditions when
the internal nonedges of $G[S_2]$ are used. No matching of an atom
can satisfy them. This proves Condition $E$ at order $20$, and the
tour assertion follows from Theorems~\ref{thm:small-orders}
and~\ref{thm:atom-tests} and Lemma~\ref{lem:matching-factor}.
\end{proof}

\subsection{Independent sets of size \texorpdfstring{$n/2-1$}{n/2-1}}

\begin{theorem}\label{thm:near-bipartite-four}
Let $H$ be an even atom of order $n$, let $Y$ be independent of size
$n/2-1$ and put $X=V(H)\setminus Y$. Delete isolated vertices from
$H[X]$ to obtain $\Gamma$. Then $H$ satisfies Condition $E$ for
eight of the eleven possible shapes of $\Gamma$. The only possible
exceptions are
\[
       P_4\sqcup K_2,\qquad P_3\sqcup 2K_2,\qquad 4K_2 ,
\]
where $P_j$ has $j$ vertices.
\end{theorem}
\begin{proof}
Since $|X|-|Y|=2$, summing degrees shows that $X$ spans four edges,
and each perfect matching uses exactly one. The uniform quarter
vector is a mixture of perfect matchings by
Lemma~\ref{lem:app-matching}. In particular every internal edge
can be prescribed.

Suppose two internal edges $e,f$ meet. There are disjoint perfect
matchings through $e$ and $f$, respectively. Indeed condition the
quarter law on its internal edge. The four conditional marginal
vectors sum to $\one$, as each condition has probability $1/4$.
Adding the vectors for $e,f$ gives degrees two, entries in $[0,1]$
and internal entries one on $e,f$ alone. On the bipartite edges
the residual degrees are integers. If fractional edges remain, their
subgraph has minimum positive degree two and contains an even cycle.
Perturb alternately around it until another entry is integral and
repeat. In the resulting $2$-factor the two internal edges are
consecutive on one circuit. Every circuit has even length, since
it has evenly many internal edges and evenly many edges across the
bipartition. Alternate on all circuits to obtain the two matchings.

Fix a perfect matching $M$ through $e$ and put $G=H-M$. We describe
exactly how a bridge can occur. For a shore $S$ of a one-edge cut
of $G$, write $a=|S\cap X|$, $b=|S\cap Y|$ and let $j$ count
internal $X$-edges in $S$. Then
\[
                     3(a-b)=2j\pm1 ,
\]
with plus sign if the exit starts in $X$. Since $0\le j\le3$,
either $j=1$ with plus sign or $j=2$ with minus sign. In the
latter case the opposite shore has $j=1$ with plus sign. Thus some
shore contains exactly one of the three remaining internal edges,
say $f$, has $a=b+1$ and has all neighbours of $S\cap Y$ inside
$S$. No perfect matching of $G$ can use $f$, since only $b-1$
available vertices in $S\cap X$ would remain.

If $\Gamma-e$ is a triangle or claw, a shore containing just one of
its edges has at least two exits. If it is a three-edge path, the
middle edge cannot be alone inside. Either end edge alone forces
the middle edge to be the bridge, so the complementary shore has
the other end edge alone and also exits from $X$. Thus a perfect
matching of $G$ through either end edge suffices. If there is an
adjacent pair and a disjoint edge $h$, a shore containing just one
of the pair forces its mate to be the bridge. Its complement then
contains $h$ alone and exits from $X$. A perfect matching of $G$
through $h$ suffices.

There are eleven simple four-edge graphs without isolates. For
connected graphs use the three trees on five vertices and the two
unicyclic graphs on four. For disconnected graphs split the four
edges as $3+1,2+2,2+1+1$ or $1+1+1+1$. The eight cases settled
above are as follows.
\begin{itemize}
\item In $K_{1,4}$, a triangle with a pendant edge, a claw with one
edge subdivided, $K_{1,3}\sqcup K_2$ and $K_3\sqcup K_2$, choose
$e$ leaving a claw or triangle.
\item In $C_4$ take any $e$, and in $P_5$ take an end edge. The path
left has an end edge $f$ meeting $e$.
\item In $2P_3$ take either edge $e$ of one path. Its mate $f$ is
the disjoint edge of the remaining three.
\end{itemize}
In the last two items choose the disjoint matchings through $e,f$
constructed above. The matching through $e$ is good.
\end{proof}

\subsection{Factors, Cayley graphs and products}

\begin{proposition}\label{prop:additional-factors}
An atom has a good matching in each of the following cases.
\begin{enumerate}
\item Its labels split into a Hamilton cycle and a $2$-factor with at
most one odd circuit. In particular this includes Hamilton decompositions.
\item It is a Cayley graph of a finite abelian group or a nontrivial
Cartesian product.
\item Its labels decompose into triangles.
\end{enumerate}
\end{proposition}
\begin{proof}
For a decomposition into factors $A,B$, alternate on the even circuits
of $A$ and, if there is just one odd circuit, match the path left on
deleting one vertex there. For the resulting matching $M$, contract
all circuits of $B$ in $H-M$. The bridges of $H-M$ are precisely
the labels that are bridges in this quotient, since a path through a contracted
circuit lifts and the circuit edges themselves are on cycles. This
proves the first assertion when $B$ is Hamiltonian.

\smallskip\noindent\emph{Abelian Cayley graphs.}
Use additive notation. If the symmetric connection set contains an involution,
its edges are a perfect matching. The remaining cubic abelian Cayley graph is
bridgeless. An edge in a direction of order at least three lies on that cyclic
orbit. An involution edge lies on a square with any other remaining direction,
using commutativity and distinct directions.

Otherwise the directions are $\pm a,\pm b$. Let $A,B$ be their respective
orbit factors. The $B$-cycles are indexed cyclically by the cosets of $\langle
b\rangle$, with addition of $a$ advancing one step, because $a,b$ generate.
Similarly the $A$-cycles are indexed by steps of $b$.

Let $n$ denote the group order and $q$ the number of $B$-cycles. If the group
has even order one generator, say $a$, has even order, since the product of
the two cyclic groups surjects onto the group. Take alternating matchings on
the $A$-cycles. For $q=1$ the quotient is trivial. For $q=2$ every retained
edge crosses and there are at least three such labels. If $q\ge3$ is odd, on
each $A$-cycle the $q$ cyclic boundaries occur in repeated rounds. Its length
is an even multiple of $q$, so either alternating half visits every boundary.
If $q\ge4$ is even, each alternating half visits every other boundary. With at
least two $A$-cycles, keep opposite parities on two of them, covering the
entire quotient cycle. With only one $A$-cycle, either half gives parallel
bundles of size $|\langle b\rangle|\ge3$ on alternate boundaries. In every
case the retained quotient is bridgeless.

Suppose now the order is odd. If one generator, say $a$, is spanning, match
alternately on $A-w$. When $q>1$ it is odd and the $A$-cycle runs through $q$
boundaries in $|\langle b\rangle|\ge3$ rounds. Index its edges starting at $w$
so that the retained indices are $0,2,\ldots,n-1$. Each residue modulo $q$
occurs, since $2$ is invertible modulo $q$ and $(n+1)/2\ge q$. If $q=1$ the
intact $B$ suffices.

It remains that both factors have at least three cycles. Let $p$ be the number
of $A$-cycles, and take representatives $g_i=i b$, $0\le i<p$, all lying on
the same $B$-cycle $B_0$. Match on each $A$-cycle with its representative
deleted. Add the edges $g_1g_2,g_3g_4,\ldots,g_{p-2}g_{p-1}$, leaving $g_0$
free. Every other $B$-cycle is intact. At each representative \emph{both}
$a$-edges survive.

Index the intact cycles $B_1,\ldots,B_{q-1}$ in order. To check the boundaries
between them, observe that on any $A$-cycle of length $r$, a multiple of odd
$q$, retained edge indices from its representative are $0,2,\ldots,r-1$. If
$r\ge3q$ they cover every residue. If $r=q$, this last argument alone covers
only alternate boundaries. In this case $A$ and $B$ intersect once per pair of
orbits, and every retained interior boundary has $p$ parallel links
upon contraction, since the representatives all start at index zero. Missing
interior boundaries in this case cause no bridges among intact cycles.
The deleted $B_0$-edges are pairwise disjoint. Each remaining path
has two distinct representative endpoints. Both endpoints have
surviving links to $B_1$ and to $B_{q-1}$. Going out and back via
either intact cycle puts the path and its endpoint links on cycles.
Any further link from that path to either neighbour has a return path
as well. When $r\ge3q$, the consecutive links between intact cycles
therefore lie on a circuit through the punctured $B_0$. When $r=q$
the parallel bundles already suffice. This proves bridgelessness.

\smallskip\noindent\emph{Cartesian products.}
A connected simple nontrivial Cartesian product of degree four has regular
connected factors, since the degree is the sum of the two degrees at
independently chosen coordinates. Collect factors into two groups. The
possibilities are cycles times cycles, covered above, and $K_2\prism D$ for a
cubic graph $D$. In the latter case $D$ is bridgeless whenever the product is
an atom, since a bridge would give a two-edge cut across the two layers.
Delete the matching between layers, leaving two bridgeless copies of $D$.

\smallskip\noindent\emph{Triangle decompositions.}
Every cut takes zero or two edges of each triangle and any matching
takes at most one of those two. Deleting any matching leaves at least
three edges of every proper cut and minimum degree at least three.
In even order use the quarter law. In odd order smooth a vertex $w$
by two disjoint new edges on its four neighbours. Every
cut of $H-w$ with at least two vertices on each shore has at least
$\max(6-j,2+j)\ge4$ labels, by placing $w$ on either side, where $j$
counts neighbours on the first shore. Singleton degrees return to
four. Thus the quarter law on the smoothing misses both new edges
with probability at least $1/2$, giving a perfect matching of $H-w$.
\end{proof}

\begin{remark}
The triangle-free toroidal case is contained in the abelian Cayley
case. Take a small closed regular neighbourhood of the connected drawing and
cap its boundary circles by discs. This gives a cellular embedding in an
orientable surface of genus at most one. Each facial walk has length at least
four, since there are no loops, immediate reversals at degree four, parallel
edges or triangles. With $n$ vertices and $2n$ edges there are at most $n$
faces, so Euler's formula forces genus one and length four everywhere. Each
such walk is a simple square by the same exclusions.

Give each face the unit Euclidean square metric. Four right angles meet at
each vertex, so this is locally the Euclidean plane even at the vertices. To
see the grid directly, start with a square and continue by reflection across
successive edges in the universal cover. The continuation is independent of
path. A backtrack cancels and going once around a vertex gives the identity,
and these moves generate homotopies of dual walks by filling the dual faces.
The resulting local isometry onto the plane is global on the cover. Indeed any
line segment lifts by extending through the charts, with no finite obstruction
since compactness downstairs gives a uniform positive chart radius. The same
small charts lift homotopies by subdividing the parameter square, so the
endpoint of a lift depends only on its endpoints in the simply connected plane
and its starting lift. This constructs the inverse by lifting paths.
Equivalently one can construct the cover by based paths modulo endpoint-fixed
homotopy, with charts given by extension in small discs.

Deck transformations therefore act freely by orientation-preserving plane
isometries preserving the square grid. Any such isometry with a nonidentity
rotational part has a fixed point, so these are integer translations. The
vertices downstairs are $\mathbb Z^2/\Lambda$ for the translation subgroup,
with directions the two unit vectors and their negatives. Simplicity and
degree four ensure four distinct nonzero directions.  The same face bound
rules out a triangle-free atom in the projective plane, where capping would
give Euler characteristic at least one.
\end{remark}

\subsection{One exceptional vertex and one crossing}

\begin{lemma}\label{lem:deleted-colouring}
Let $w$ be a vertex of an atom $H$. If $H-w$ has a proper four-edge-colouring,
then $H$ admits a rooted $(4/7,3/28)$-certificate at every root.
\end{lemma}
\begin{proof}
Restore the four ports in the missing colours at their neighbours.
For colour $i$ let $p_i$ count its ports. Then
$|V(H-w)|=2|E_i(H-w)|+p_i$. In even order of $H$ all four counts
are odd, hence one each. The colouring extends, and a uniform choice
of two colours gives a pair-uniform factor law. In odd order all
counts are even. If all ports have one colour, follow it and any
other colour in $H-w$. There are two paths with the four neighbours
as their ends. Exchange colours along one path and update the ports.
In odd order two colours now occur twice each at $w$.
Apply Lemma~\ref{lem:one-colouring} and
Propositions~\ref{prop:atom-certificate}
and~\ref{prop:exceptional-certificate}.
\end{proof}

\begin{theorem}\label{thm:one-crossing}
If the simple support of a half-integral $x\in\sep(n)$ has crossing
number at most one, then $x$ admits a random tour with
$\E W_e\le(10/7)x_e$ for every edge. Either or both crossed edges
may have value one.
\end{theorem}

We allow one crossing in the whole drawing.
This extension uses Guenin's $r=4$ theorem~\cite{Gue05}, including
the four-colour theorem at $r=3$. The published accounts
\cite{DKK16,CEKS15} record the quartic case. A loopless plane quartic
multigraph of even order with every odd shore of boundary at least
four has a proper four-edge-colouring. This input is confined here
to the crossing argument and the planar colouring test.

\begin{lemma}\label{lem:crossing-smooth}
At a vertex $z$ of a loopless quartic $4$-edge-connected multigraph
of order at least three, at most one port pairing fails to give a
loopless $4$-edge-connected smoothing.
\end{lemma}
\begin{proof}
In the punctured graph any proper nonempty shore with $j$ ports has boundary
at least $\max(j,4-j)$, by putting $z$ on either side. A failed cut must have
two ports on each side, exactly two old crossings, and no new crossing. A loop
also gives a failure by the singleton cut of its endpoint. Two distinct failed
pairings give two two-edge cuts whose four intersections contain one port
each. Each intersection therefore has boundary at least three in the punctured
graph. The sum of their boundaries is at most twice the sum of the two cut
sizes, hence at most eight, a contradiction.
\end{proof}

\begin{lemma}\label{lem:crossing-labels}
A loopless quartic $4$-edge-connected multigraph drawn with at most
one crossing has a proper four-edge-colouring in even order. In odd
order deletion of any vertex leaves a four-edge-colourable graph.
\end{lemma}
\begin{proof}
Use a drawing with no unnecessary crossings, so a genuine crossing has four
distinct endpoints. In even order the plane case follows from Guenin. Turn the
crossing into a new vertex $z$. The graph is still 4-edge-connected, since a
cut separating original vertices pays at least once per old crossing of the
cut, and the remaining cut isolates $z$. Of the two noncrossing smoothings at
least one is admissible by Lemma~\ref{lem:crossing-smooth}. Colour this plane
smoothing by Guenin.

At the boundary of the crossing disc write the four ends in cyclic order. Up
to relabelling, their colours are all equal or $1,1,2,2$. Equal colours
immediately restore the original crossing. Otherwise follow colours 1 and 2 in
the exterior, retaining the four stubs. The two paths are disjoint and thus
pair the stubs noncrossingly (alternating endpoints would force intersection
by plane separation). If they join like colours, exchange along one path to
make all four equal. If they join unlike colours their pairing is $14\mid23$
in position notation. Exchanging on the path joining positions 1 and 4 gives
$2,1,2,1$. In both cases opposite ends now agree. Restore the original edges.
This argument treats the stubs as edges to boundary leaves, so exchanges
preserve properness everywhere outside the disc.

In odd order first smooth the prescribed vertex inside a disc small enough to
avoid the crossing point, choosing an admissible noncrossing pairing by
Lemma~\ref{lem:crossing-smooth}. The new arcs follow the old edges outside the
disc. Even if one uses a previously crossed edge, the resulting drawing has at
most one crossing, and any crossing of adjacent edges can be removed. Apply
the even case and drop the two new edges.
\end{proof}

For an odd atom every smoothing is loopless and $4$-edge-connected
by the cut calculation in Proposition~\ref{prop:additional-factors}.
Thus one smoothing with at most one crossing suffices, by restricting
its colouring to the punctured atom.

\begin{proof}[Proof of Theorem~\ref{thm:one-crossing}]
The point is that a doubled edge can disappear inside a contracted part while
still forcing a crossing in its drawing. We need two more disc configurations.
Throughout, the graph outside the disc is drawn in the complementary disc of
the sphere. A port can be joined directly to another port in the exterior.
When using two colours there, the paths between boundary leaves give a
noncrossing pairing of their ends, since all interior incidences of those
colours have degree two. For a direct exterior edge its two leaves form a path
by themselves.

\emph{Six ports.} Suppose a simple atom has a plane exterior with six cyclic
ports $1,\ldots,6$. Inside, positions $1,2,4,5$ are to meet one vertex $w$,
and positions $3,6$ are to be joined as an edge $e$. If $e$ is incident with
$w$, the exterior arc joining a port of $w$ to an end of $e$ may be erased and
the other end attached directly to $w$, giving a plane graph. Otherwise the
exterior is $H-w-e$ with stubs. For odd order smooth $w$ by joining $12$ and
$45$ near the boundary. This leaves a planar smoothing since $36$ now fits.
Apply Lemma~\ref{lem:crossing-labels} and restrict to $H-w$.

In even order insert three vertices taking the respective consecutive groups
\[
                    12,\qquad 6,\qquad 345.
\]
Join the first and second by two edges, the second and third by one. This is
drawable in the disc, quartic and of even total order. A cut splitting the
exterior pays at least two there by the smoothing cut bound and the singleton
bound three before removing $e$. If it also splits the gadget it pays at least
one more, hence at least four by parity. If the gadget stays together, putting
$w$ with it and restoring $e$ costs no more than the new cut. If the exterior
stays together, every nonempty subset of the gadget has boundary at least four
by the displayed groups and link counts. Thus Guenin applies.

Remove the gadget, retaining the colours on the six stubs. Each colour occurs
an odd number of times since the exterior has odd order. There is one triple
and three singletons. Since $3,4,5$ meet one gadget vertex and $1,2$ another,
the triple contains $6$, one of $1,2$ and one of $3,4,5$. If it contains $3$
then the ends of $e$ agree and the other four ports are distinct. Otherwise
take its colour together with the singleton colour at $3$. In cyclic order on
these four positions the two ends of $e$ are opposite. Hence the path starting
at the singleton ends at one of the two other members of the triple. Exchange
along that path. Now 3 and 6 have the same colour and the four ports of $w$
are distinct. This colours $H$.

\emph{Eight ports.} Suppose the cyclic groups $A,B,C,D$ each have two ports.
Opposite groups $A,C$ must meet at $w$, and $B,D$ at a different vertex $z$.
In odd order smooth $w$ by pairing within $A$ and within $C$. The remaining
star fits in the disc, so again the smoothing is planar.

In even order insert a square in cyclic order, one vertex per group, receiving
its two stubs. This adds two vertices net. A possible old edge $wz$ becomes an
exterior link between adjacent square vertices, since its groups are of
different types. There is at most one such link by simplicity. Every nonempty
proper split of the exterior vertex set $H-\{w,z\}$ pays at least two internal
edges. A singleton has at least two surviving neighbours. For two nonsingleton
sides, add the two atom bounds and subtract at most eight ports to get twice
the internal boundary at least four. Splitting the square costs at least two
more. If it stays together the cut lifts with $w,z$ together. If the exterior
vertices stay together a subset of one, two, three or four square vertices
spans at most $0,2,3,5$ labels respectively, including the possible exterior
link. All these boundaries are at least four. Thus the replacement is plane,
loopless, quartic, 4-edge-connected and of even order. Apply Guenin.

A colour used once on the square occurs at exactly two adjacent groups of
exterior ports, hence once at each intended vertex. A colour used twice on the
square is absent outside at the ports, and a colour unused on the square
occurs once in each group. The number of doubled colours on the square equals
the number missing from it. Pair them bijectively. For each such pair of
colours the exterior has four relevant ends, one per group, all of the same
colour. A noncrossing pairing of these four joins adjacent groups. Swap on one
path. Both colours now occur once at each intended vertex. The exchanges use
disjoint colour pairs, so they do not interfere. This proves the eight-port
assertion also when an exterior link has no interior vertex.

\emph{Why this exhausts contractions.} In the original drawing there is at
most one crossing, between two simple support edges. Its multiplicities in the
labelled graph are one or two, since summing the two degree equalities and
applying the two-vertex cut gives $x_e\le1$. Each terminal atom is a loopless
quotient by connected parts of the original labelled graph, as follows by
composing contractions. Every such part has boundary four. Two labels parallel
in the original cannot run between distinct parts since the atom is simple.

Within a part, if a crossed support edge can be omitted while keeping the part
connected, discard that edge there, and contract spanning trees of the parts
in the now plane drawing. If both crossed edges are internal to the same part,
simply planarise their mutual crossing inside that part and contract it.
Otherwise each internal crossed edge still to consider is a bridge of the
\emph{simple induced part}. If its label multiplicity is $t$ and the part has
$j$ exits on one side, the two old cut bounds give
\[
                      j+t\ge4,\qquad 4-j+t\ge4.
\]
Thus $t=2,\ j=2$. It divides the four ports of that part two and two.

Contract spanning trees within all other parts and within each half of such a
split part, retaining a single drawn arc for the internal doubled connection.
These contractions are away from the crossing. If neither crossed edge was
internal, Lemma~\ref{lem:crossing-labels} applies. If one was internal, a thin
disc around its arc including the two ends and the crossing shows the six
ports above. If both were internal in different parts, a thin disc around the
two intersecting arcs and their ends shows precisely the four alternating
groups of the eight-port case. The cyclic orders follow by tracing the
boundary of a regular neighbourhood of the planarised cross. All remaining
exterior arcs are disjoint except at graph vertices. In all cases
Lemma~\ref{lem:deleted-colouring} gives the certificates.
Proposition~\ref{prop:assembly} and Lemma~\ref{lem:loads-to-gap} finish the
proof.
\end{proof}

\begin{remark}
The two excluded-minor tests reduce to planar atoms and
$K_5$. Indeed the clique-sum theorems of Wagner and Hall
\cite{CE10} give planar pieces and $K_5$ with sums of order at most
two for $K_{3,3}$-minor-free graphs, and planar pieces and the cubic
Wagner graph with sums of order at most three for $K_5$-minor-free
graphs. Edges in the joining cliques may be deleted. An atom stays
connected after any two vertex deletions. Discarding redundant sums,
the first case gives a planar atom or $K_5$, and $K_5-w=K_4$
is three-edge-colourable. In the second case induct on the order
of the atom. The cubic piece alone cannot contain the atom.
In a genuine last sum the separator $T$ has size three. No component off $T$
can be a singleton by simplicity. Each needs six exits and at most twelve are
available. Thus there are two components $A,B$, exactly six exits each, and no
edge inside $T$. For $t\in T$ the cut of $A+t$ gives $6+4-2d_A(t)\ge6$, so
$d_A(t)\le2$, and likewise for $B$. Hence every $t$ sends two edges each way.

Complete $T$ to a triangle separately on the two sides. Each completion is a
subgraph of the corresponding summand before clique edges were dropped, hence
still $K_5$-minor-free. Each is simple quartic and an atom. To lift a cut
place the omitted component with the majority of $T$. Its incidences replace
the triangle's zero or two crossings by exactly the same number, and
nonsingleton shores stay nonsingleton. The smaller completions are planar by
induction. In each, the triangle bounds an empty face on one side since its
exterior vertex set is connected. Glue along those faces and erase the
triangle.
Both exclusions pass from simple support to atoms by contraction.
Thus these two support classes follow from (T4) and the deletion
test, with the same colouring input for planar atoms.
\end{remark}

\subsection{The limit of the deletion test}

\begin{proposition}\label{prop:odd-no-colouring}
For every odd $k\ge3$ there is an atom of order $3k+36$ in which
no vertex deletion leaves a four-edge-colourable graph. The family
starts at order $45$. All these atoms admit good matchings.
\end{proposition}
\begin{proof}
Let $D$ be a simple cubic 3-edge-connected graph. In its line graph $L(D)$,
vertices are the edges of $D$, with adjacency for a common endpoint. The
triples at vertices of $D$ give the triangle decomposition and the graph is
simple quartic. To check the atom condition colour the edges of $D$ according
to the shores of a line graph cut. Its size is twice the number of vertices
seeing both colours. Deleting at most two vertices of $D$ leaves a connected
graph. For one deletion each component would require three exits. For two
deletions, two components would require that the deleted vertices be
nonadjacent and each component have three exits. One deleted vertex sends at
least two links to one of these components, and adding it there gives a cut of
size at most two, impossible. Thus if at most two vertices see both colours,
the remaining vertices are all incident only with the same colour by
connectivity. The other colour can occur only on the edge joining the deleted
vertices. Thus a proper cut has size at least six.

Identify four colours with the additive group $\F_2^2$. In a
properly four-edge-coloured line graph take a root vertex $t$ with its
triangle intact. At each of the three triangle corners sum the two incident
triangle colours. The three sums are the three different nonzero elements,
since the three triangle edge colours are distinct. At a corner with all four
incidences intact and properly coloured, the sum from either of its two
triangles is identical, since the sum of all four colours is zero. Thus intact
neighbouring root vertices agree on the colour of their common root edge. This
gives a proper three-edge-colouring on any intact cubic fragment, allowing the
three colours on its outgoing stubs to be read at their inner ends. In
$L(D)-w$ only the two root vertices incident with the root edge $w$ lose their
triangles. The argument for agreement needs only that the two triangles of the
common corner are intact.

Use the Petersen graph with outer pentagon $a_i a_{i+1}$, inner pentagram $b_i
b_{i+2}$ and spokes $a_i b_i$, indices modulo five. It is simple cubic of
girth five. Indeed each ring is a pentagon, and a short cycle using spokes
would require two indices consecutive by both step sizes. It is
3-edge-connected. For smaller shores of at most four vertices the induced
graph is a forest, and on five vertices it has at most five edges by girth, so
the degree sum proves the cut bound.

It has no proper three-edge-colouring. A perfect matching uses an odd number
of spokes. Three spokes would leave two indices adjacent by both step sizes.
Five leave two odd rings. With just spoke 0, up to rotation, the forced
further matching edges are $a_1a_2,a_3a_4,b_2b_4,b_1b_3$. The complement
contains the pentagon $a_0a_1b_1b_4a_4a_0$. In every possible case the
complement cannot alternate two colours. Delete any Petersen vertex, keeping
its three stubs. A proper three-edge-colouring of this fragment would use each
colour on an odd number of its stubs by counting its nine vertices. The three
colours would extend at the deleted vertex, impossible.

Replace three distinct vertices of a simple cubic 3-edge-connected base graph
by three disjoint such fragments, joining the old incidences bijectively to
the stubs. Each replacement preserves simplicity and 3-edge-connectivity. In
general joining two cubic 3-edge-connected graphs after deleting one vertex
each has this property. A cut splitting both punctured sides pays at least two
internal crossings on each, by putting each missing vertex on the side
minimizing its port crossings (at most one). A cut splitting only one lifts by
placing the missing vertex with the other graph. Separating the two intact
sides costs three.

For a base take the prism on two cycles of length $k\ge3$ joined at
corresponding positions. A cut splitting both rings costs at least four, one
splitting only one ring pays two there and at least one rung, and separating
rings costs $k$. After the three replacements the result has $2k+24$ vertices and $3k+36$ edges. Its line
graph $H$ thus has the parity of $k$. Deleting any line vertex damages at most
two of the three fragments. The remaining fragment would admit the impossible
stub colouring above. This excludes four colours at every deletion. For odd
$k$ this proves the assertion, since the triangle decomposition gives a good
matching by Proposition~\ref{prop:additional-factors}. Even $k$ likewise gives
even atoms with no proper four-edge-colouring.
\end{proof}

Thus the four-colouring test can fail at every possible exceptional
vertex while the matching test still gives the ratio $10/7$.

\begin{corollary}\label{cor:further-tests}
In Theorem~\ref{thm:atom-tests} one may also allow, independently
at each atom, any of the eight shapes of
Theorem~\ref{thm:near-bipartite-four}, any of the classes of
Proposition~\ref{prop:additional-factors}, or a proper four-edge-colouring
after deletion of one vertex. With the finite check of
Theorem~\ref{thm:twenty} one may further raise the even order in
\textup{(T5)} to $20$.
\end{corollary}
\begin{proof}
A good matching gives \textup{(T1)} or \textup{(T2)}. For the colouring
test use Lemma~\ref{lem:deleted-colouring}. All these certificates
have the common parameters $(4/7,3/28)$, so
Proposition~\ref{prop:assembly} applies.
\end{proof}

\appendix
\section{Certificates and auxiliary estimates}\label{sec:technical-appendix}

\subsection{The atom on five vertices}\label{subsec:small-certificates}

On $K_5$ use the twelve undirected Hamilton cycles with equal weights.
Each of the six pairs at a vertex occurs twice, by ordering the two
remaining vertices between the prescribed neighbours. This gives
$S(2/3)$. The even space has size $2^{10-5+1}=64$. Every nonzero
even set has just one nonempty component, since two disjoint circuits
would require six vertices. For the singleton partition the entire
calculation, in units of $1/64$, is
\[
\begin{array}{c|rrrr}
 &64C&64\,\mathbb E(\text{isolates})&64D_U&64(13m/128-13/32)\\ \hline
 K_5&63&40&39&39
\end{array}
\]
At a full star the exterior $K_4$ has eight edge sets in which all four
vertices are odd: the three perfect matchings, the four stars and $K_4$
itself. Only a perfect matching separates the four neighbours into two
pairs, so each pairing splits with probability $1/8$. The corresponding
certificates for $C_7^2$ are in Sections~\ref{subsec:c72}
and~\ref{subsec:c72-zeta}.

\subsection{A matching lemma}\label{subsec:matching-lemma}
We give the cut argument for the perfect matching polytope
\cite{Edm65}, since we need the conclusion also for disconnected
graphs and for graphs with parallel labels.
\begin{lemma}\label{lem:app-matching}
On a loopless multigraph a nonnegative vector with vertex sums one
and mass at least one on every odd-shore cut is a convex combination
of perfect matchings. In particular a bridgeless cubic graph admits
a perfect matching law with every marginal $1/3$.
\end{lemma}
\begin{proof}
Include the whole vertex set among the odd-set tests. Induct on order,
considering an extreme point of the bounded feasible polytope. A tight
odd cut with both shores of size at least three permits contraction
of either shore. The vertex sum at the contraction is one and odd
sets lift to odd sets. Couple the two smaller matching laws on their
unique crossing label, whose probabilities agree. This proves the
claim in that case.

Otherwise a dependence among the positive columns of the unoriented
incidence matrix allows a small perturbation in either direction,
since every nontrivial odd cut has slack. Thus each support component
has at most as many edges as vertices. A leaf forces a single edge of
weight one. Any other component has minimum degree two and hence is a
cycle. Even cycles permit alternating perturbation, and odd cycles
violate their odd cut. This proves integrality, including at order two.
In a bridgeless cubic graph every odd cut has odd size at least three,
so the constant third qualifies.
\end{proof}

\subsection{The additive constant for nonempty components}\label{subsec:additive}

Section~\ref{sec:uniform-excess} needs the bounds of
Proposition~\ref{prop:baseline} with the additive constants lowered by
$1/64$. The same induction gives this when it is started at order six.

\begin{lemma}\label{lem:app-count}
For a simple quartic atom $G$ of order $n$,
\[
          64C(G)\le4n+43,\qquad
          64C(G-e)\le4n+41\quad(n\ge6).
\]
\end{lemma}
\begin{proof}
For $K_5$ use the count above. At six vertices the atom is the
complement of a perfect matching. Only two disjoint triangles can
give two nonempty components. There are $2^3/2=4$ such pairs and
two avoid a fixed edge. The space sizes are $128,64$ before and
after deletion, so the expectations are $131/128,65/64$ respectively.

Let $n\ge7$ and $e=uv$. If a smoothing at $u$ or $v$ is an atom, then as
in the proof of Proposition~\ref{prop:baseline} the edge deletion of
Lemma~\ref{lem:delete} and suppression lead to the smaller atom minus one
edge at cost $1/16$. This gives
$64C(G-e)\le4(n-1)+41+4=4n+41$. Otherwise Lemma~\ref{lem:exceptional}
gives $64C(G-e)\le4(n-2)+43+4=4n+39$. Finally \eqref{eq:delete33} adds
at most $2/64$ to recover $C(G)$.
\end{proof}

\subsection{Expanding a core}

\begin{lemma}\label{lem:app-expansion}
Let $Q$ be a loopless Eulerian $4$-edge-connected graph of order at
least three in which every four-cut isolates a degree-four vertex.
Exclude the doubled triangle. With $l$ degree-four vertices and
the sum over higher degrees counted with multiplicity,
\[
                 64C(Q)\le4\left(l+\sum_{d\ge6}d/2\right)+43 .
\]
At order at least four one can replace each $d/2$ by $d/2-1$. In
particular, at these orders the uniform component excess is at most
\[
 -5/16+3l/16+\sum_{d\ge6}
                \left((d/2-1)/16+2^{\lfloor d/4\rfloor-d}\right).
\]
\end{lemma}
\begin{proof}
Let $m$ be the number of labels. At order three
$C(Q)=1-2^{2-m}$, and the expression in parentheses in the first bound is
$m-l$ with $l\le2$ and $m\ge7$. For $m=7$ it is at least five and
$64C(Q)=62$; for $m\ge8$ it is at least six and $64C(Q)<64$.
Let $Q$ have order at least four. By repeated application of
Lemma~\ref{lem:tree-expansion}, exactly as in the proof of
Corollary~\ref{cor:uniform-quotient}, each vertex of degree $d\ge6$ expands
into a tree on $d/2-1$ quartic vertices and the result is a simple atom.
Contracting the trees cannot increase the expected number of nonempty
components, by Lemma~\ref{lem:monotone}. Apply Lemma~\ref{lem:app-count},
add the isolation bounds $2^{\lfloor d/4\rfloor-d}$ and subtract one.
Rounding $43/64$ up to $11/16$ yields the last display.
\end{proof}

\subsection{Splitting four specified ports}

\begin{lemma}\label{lem:app-split}
At a full star in a simple quartic atom the conditional probability
of any specified split satisfies
\[
\begin{array}{c|ccccccc}
 n&5&6&7&8&9&10&\ge11\\ \hline
 s(\pi)\ \text{at most}&1/8&3/8&1/2&5/8&3/4&7/8&1
\end{array}
\]
\end{lemma}
\begin{proof}
In the exterior $R=G-v$ the two terminal groups $A,B$ have size two
each. The four terminals have odd demands, all other vertices even.
An active path between groups defeats the split. By the two lifts
of a cut, every nonsingleton-shore cut in $R$ has size at least four.
The only three-cuts isolate terminals. Thus up to three edges are
independent fair bits unless they contain a terminal star. In general
any set containing no cut has free bits by routing on the connected
remainder. Also $R-x$ is connected for every $x$. A singleton component
is impossible by simplicity and two larger ones would need twelve
exits from $v,x$. In particular every nonterminal has uniform even star.

At five vertices the only successful split of the prescribed type
is its matching in $K_4$, one of eight solutions. At six the exterior
is a wheel with four rim vertices. Choose the four rim bits freely,
then force the spokes by terminal parity. Only a single rim edge or
two opposite rim edges can split the terminals. With no rim edges
all spokes are active, two adjacent rim edges force the middle spoke,
and three edges already connect the rim. This gives at most $6/16$.

At orders seven through ten a direct edge between $A$ and $B$ defeats
the split with probability $1/2$. Otherwise each terminal has at least
two nonterminal neighbours. At seven both nonterminals see all four
terminals, and a uniform even star uses both sides with probability
$5/8$. At eight at least eight incidences reach three nonterminals.
One sees two terminals on one side and at least one on the other.
Using a specified edge on the latter side and at least one of the
former two has probability $3/8$.

At nine or ten a common neighbour gives a path of probability $1/4$.
Without one, at nine each side uses exactly two nonterminals, adjacent
to both terminals there, and the two terminals are adjacent. Their
nonterminal neighbours cannot be adjacent since that would give a
$K_4$ of boundary four. The two nonterminal pairs therefore induce
$K_{2,2}$ between them. For a cross edge $xy$, $R-\{x,y\}$ is connected
by the remaining cross edge. Given $xy$ selected, the other bits at
its ends are independent uniform odd triples by routing in this
exterior. Each end uses a terminal edge with probability $3/4$.
The path probability is at least $(1/2)(3/4)^2=9/32$. At ten the
two neighbour sets leave at most one further nonterminal. They are
joined by an edge since $R$ is connected without a cut vertex. The
resulting three-edge path is free and succeeds with probability $1/8$.
\end{proof}

\subsection{Checking the certificates}\label{subsec:reproduce}
All tables above use labelled edges. To reproduce the uniform counts,
fix a spanning tree, assign the bits off the tree freely and determine
the remaining bits from the leaves inward. For a full star remove the
vertex first and put odd demand at its four neighbours. Count a split
only when the two terminal components induce the indicated pairing.
No enumeration of
larger atoms enters these certificates.

\section{The unrestricted bound and a fixed-flow obstruction}\label{sec:weighted-rank}

\begin{theorem}\label{thm:global-improved}
Every loopless quartic $4$-edge-connected multigraph of order at least
three has a random tour of load at most $677/936$ on each label. Thus
every half-integral point $x\in\sep(n)$ admits a random tour with
\[
             \E W_e\le\frac{677}{468}x_e\qquad\text{for every }e,
 \qquad \frac{677}{468}<\frac{1041}{719}.
\]
\end{theorem}

Fix an atom $H$ and a root. An inner partition is a connected partition
off the root into $k+1\ge2$ parts. Write $t$ for the number of heavy
parts and $s=k+1-t$ for the number of inner lights. Adjoining the root
as a singleton gives the full quotient. With $m_P=2k+b$ inner crossing
labels, summing the full degrees gives
\[
            \sum_{\text{heavy }v}d_v=4t+2b,\qquad b\ge t .
\]
For a law $Y$ set $D_Y^{\rm in}=\E_Y(c_P-1)$ and $G_Y=k-2D_Y^{\rm in}$.
The rooted inequality \eqref{eq:rooted} with budget $(1-z)/4$ reads
\begin{equation}\label{eq:rank-target}
                    G_Y\ge zk-(1-z)b/2 .
\end{equation}
For $k\ge2$, Lemma~\ref{lem:root-deletion} and
Corollary~\ref{cor:uniform-quotient}, with $u_d\le(d-1)/32$, give
\begin{equation}\label{eq:rank-uniform}
 G_U\ge k+\tfrac58-\tfrac38(s+1)-\tfrac1{16}(3t+2b)
       =\tfrac58 k-\tfrac18-\tfrac18 b+\tfrac3{16}t .
\end{equation}
We use the following estimate for the other part of the mixture.
Terminating decimals throughout this appendix denote exact rationals.

\begin{lemma}\label{lem:rank-input}
There is a complement-invariant even law $L$ with star law $S(8/13)$
at every vertex such that for every inner partition
\begin{equation}\label{eq:rank-improved}
                1.3G_L\ge .6115k+.4-.55t-.05b .
\end{equation}
\end{lemma}

We use a balanced colouring, a random even set $Z$ on its circuits
and a fair choice $B_0$ of either entire factor. The letter $Z$ is
local to this appendix. Of the weight $.3$ on $B_0$, we use $.226$
in a weighted rank bound and the remaining $.074$ to count circuits.
We charge a deficit on opposite edges of an intact square to
its four corners. This lets us retain the larger disagreement
coefficient on short circuits without imposing any independence
between labels on one circuit.

\subsection{Choosing two factors}

\begin{lemma}\label{lem:robust-colouring}
An atom has a balanced red and blue colouring for which the following
graph $\Gamma$ is $4$-edge-connected. Its vertices are the monochromatic
circuits, with one edge per original vertex joining the two circuits
through it.
\end{lemma}
\begin{proof}
Call a vertex mixed in an even set if it has selected degree two.
Every nonconstant even set has at least three mixed vertices. Indeed
deleting at most two vertices leaves a connected graph. All labels
meeting that remainder would have constant status, and a single
remaining edge cannot change it by parity. Call sets with exactly
three mixed vertices critical. A critical set agrees with a colouring
if its two selected edges at every mixed vertex are alike in colour.
This means it is a union of monochromatic circuits. Its mixed vertices
then give a three-cut of $\Gamma$, and conversely. It suffices to
exclude agreements.

If deletion of the three mixed vertices leaves a connected graph,
the set or its complement is a triangle, by parity among the three.
For any separating triple $S$, simplicity excludes singleton components
of $H-S$. Counting the twelve available exits forces two components
with six exits each and $S$ independent. Each vertex of $S$ sends two
edges to each component, since adding a vertex sending three to one
component would give a cut of at most four. For a critical set with
mixed set $S$, the two components have opposite constant statuses
on all incident labels.

Induct on order, allowing also a prescription at one triangle $T_0$.
In this variant require $T_0$ to be nonmonochromatic with equal
triangle colours at a prescribed corner, and exclude agreements only
for critical sets constant on $E(T_0)$. For a separating triple $S$,
complete each component together with $S$ by a triangle on $S$.
Both graphs are smaller simple atoms. A cut lifts by placing the
omitted component with the majority of $S$, preserving the two
crossings when $S$ splits. Any prescription lies on one side, say
the first. Colour this side inductively. Its new triangle cannot be
monochromatic, being critical and edge-disjoint from the prescription.
Prescribe its unique equal-colour corner on the second side. Exchange
colours there if needed to make the two added triangles complementary.
Erase them and glue, preserving balance.

For a putative forbidden agreement in the result, the number of
vertices of $S$ with differing membership bits towards one component
is even by parity, and the same vertices differ towards the other.
If there are two, they are mixed and each connected component also
contains a mixed vertex, impossible. Otherwise the two bits towards
each side agree at each vertex of $S$. Complete each side by giving
its triangle the majority of its three pair statuses. Each side then
has at most one mixed vertex on $S$. If both were nonconstant each
would require two further mixed vertices. Thus one side is constant.
Replace it by the triangle of that constant status on the other side.
This preserves criticality and agreement by balance at $S$, and the
required prescription is constant in membership if present. This
contradicts induction.

There remains the case without separating triples. On $K_5$ use a
Hamilton cycle and its complement. On six vertices with missing
edges $03,14,25$ use $0132450$ and $0215340$. Symmetry realizes
every corner prescription. At order at least seven no edge is in
three triangles, since the common neighbours would separate its ends.
There is no $K_4$ and no five vertices span eight edges, by the cut
condition. No triangle shares each edge with another triangle. The
three extra vertices would be distinct by the $K_4$ exclusion, would
exhaust the neighbours outside the triangle and would separate it
from the remainder.

Set aside the prescribed triangle if present, then all triangles
sharing no edge with another triangle in the remaining graph. These
triangles and the nonempty connected components of the remaining edges
form even pieces. A vertex shared by two pieces has degree two in
each. Join their names by a link for each shared vertex. A cut of
this graph has at least three links by the mixed-vertex bound.
If there is only one residual piece and no triangles set aside,
proceed directly to the balancing argument below.

Mark one link at each triangle, requiring the prescribed link when
applicable, so that each residual piece has marked degree congruent
to its degree modulo two. To see existence, replace each residual
vertex of degree $d$ by a clique of order $d$, one vertex per link.
The order is even by the degree sum since triangle vertices have
degree three. Give links weight $1/3$ and clique edges $2/[3(d-1)]$.
Vertex sums are one. A cut splitting no clique costs at least one.
A split clique costs at least $2/3$, sufficient with a crossing link
or another split clique. With just one split and no crossing link,
both groups in the split clique have size at least three, by applying
the three-link bound to the intact pieces on each side. Indeed each
clique vertex has a link to an intact piece. The clique then contributes
at least $2(d-3)/(d-1)\ge1$. Lemma~\ref{lem:app-matching} supplies
a matching using the prescribed link if required, since that link has
positive mass. Mark its links. The unmatched-by-links vertices in
each clique occur in pairs.

Split each unmarked shared vertex into its two visits. Each component
now has even edge count. A residual piece has edge count congruent to
its original link degree by summing degrees, and retains a triangle
per marked link. Two triangles marked to each other have six edges.
In every set-aside triangle the two split corners force opposite
colours there and equality at the third. Any residual triangle retains
an edge-sharing neighbour, since the two residual edges at a shared
vertex stay together. An original triangle destroyed by these splits
must share an edge with the prescription, since the other set-aside
triangles were edge-isolated after its removal. Its critical set is
exempt.

We finish by balancing each resulting component without monochromatic
triangles. It is simple with degrees two and four, even edge count,
the triangle and density exclusions above, and every edge-isolated
triangle has a degree-two vertex. Induct on the number of triangles.
With none, alternate on an Euler circuit. For an edge-isolated triangle
subdivide an edge twice and use induction. The end edges of the path
have equal colours, so suppression preserves balance. The old degree-two
corner prevents monochromaticity.

If $xyz$ shares $xz,yz$ with $xzv,yzv'$ respectively, split $x,y$
into visits, separating their edges of $xyz$ from the others.
Connectivity persists by the detours through $v,z,v'$. No further
triangle uses $zv$ or $zv'$, since $z$ has neighbours $x,y,v,v'$
and a further adjacency $yv,xv'$ or $vv'$ gives a $K_4$ or eight
edges on five vertices. Any triangle losing its last neighbour
therefore has a split corner of degree two. After induction $zx,zy$
are opposite to $xy$ in colour, so balance at $z$ gives $zv,zv'$
the colour of $xy$. Restoring the vertices creates no monochromatic
triangle.

Otherwise the nonisolated triangles occur in pairs $xyv,xyv'$ sharing
only $xy$. Try splitting the two triangle edges at a tip $v$ into
one visit, doing nothing there if it already has degree two. If all
resulting components have even edge count, subdivide $xy$ twice and
apply induction. Any newly isolated triangle has a split corner.
After restoration $vx,vy$ differ. Monochromaticity at $v'$ would
force both $vx,vy$ opposite to $xy$ by balance at $x,y$.

If neither tip works, each separates an odd branch from the pair.
These branches are disjoint, since an outside path between tips would
prevent separation. Remove the four tip-to-centre edges. The middle
containing $xy$ is connected with even edge count. Colour it inductively
and reverse $xy$, which lies in no remaining triangle. Restore all
four edges in the old colour of $xy$, balancing $x,y$. For each odd
branch attach a fresh five-cycle at its tip and apply induction.
Alternation at the four new vertices makes the two cycle colours at
the tip equal. The two branch edges agree as well. Remove the cycle
and exchange branch colours if necessary to balance the tip.
Both restored triangles use both colours. These operations reduce
the triangle count in every call. Splitting creates no triangle or
new edge-sharing relation, and subdivision and a pendant five-cycle
preserve the exclusions (a new degree-two vertex in a dense five-set
would require a $K_4$ on the other four). This completes the induction.
\end{proof}

\subsection{Cyclic words and the even law}

On each circuit of length $j$ we use a random cyclic word $\chi$
in $0,1,-1$ with $|\chi_i+\chi_{i+1}|\le1$. For cyclic distance at
least two other than three we require
\begin{equation}\label{eq:word-loss}
 \mathbb E|\chi_i-\chi_l|\ge1-5\epsilon_j .
\end{equation}
The required errors are
\[
\begin{array}{c|cccccc}
 j&4\text{--}9&10&11&12&13&\ge14\\ \hline
 \epsilon_j&0&1/50&3/110&1/30&2/65&3/85 .
\end{array}
\]
Length five is exempt and uses the zero word. At lengths four, seven
and eight rotate $(1,0,-1,0)$, $(1,-1,0,1,-1,0,0)$ and
$(1,-1,0,1,-1,0,0,0)$ uniformly. The distance-two sums of differences
in absolute value are $4,8,8$ and the distance-four sum at eight is
eight.

Otherwise put zeros at cyclic gaps $2,3,4$ measured in steps.
Alternate signs between successive zeros starting independently and
fairly in each run, and rotate uniformly. For forward distance
$d\le j/2$ in the indicated range the loss from one is
\[
 \frac{\#\{\text{consecutive cyclic gap sums equal to }d\}
             +\mathbf1_{\{d=2\}}\#\{\text{gaps of size four}\}}{j}.
\]
Indeed only two zeros or the ends of a three-sign run lose one.
The following numerators are in order $d=2,4,5,\ldots,\lfloor j/2\rfloor$.
Average the two choices at each of eleven and sixteen equally.
\[
\begin{array}{r|l|l@{\qquad}r|l|l}
 j&\text{gaps}&\text{numerators}&j&\text{gaps}&\text{numerators}\\ \hline
 6&33&0&12&3342&2,1,1,2\\
 9&333&0,0&13&3334&1,1,0,2\\
 10&334&1,1,0&14&3344&2,2,0,1,2\\
 11&3332&1,0,2&15&33432&2,1,2,1,2\\
 11&344&2,2,0&16&33334&1,1,0,3,2,0\\
 &&&16&33244&3,2,1,2,1,2
\end{array}
\]
For $j\ge17$ weight each labelled zero set with gaps three and four
by $2^{-\#\text{zeros}}$. Put $u_0=1$, $u_i=0$ for $i<0$ and
$u_i=(u_{i-3}+u_{i-4})/2$ for $i>0$. These count weighted linear
compositions. The normalizer is $Z_j=(3u_{j-3}+4u_{j-4})/2$ by
specifying the gap containing a fixed position and its offset. Loss
at distance two is $u_{j-4}/(2Z_j)$, and at $d\ge4$ it is
$u_du_{j-d}/Z_j$ by cutting at the two zeros. The recurrence gives
\[
\begin{array}{c|rrrrrrrrr}
 i&1&2&3&4&5&6&7&8&9\\ \hline
 1024u_i&0&0&512&512&0&256&512&256&128\\
 i&10&11&12&13&14&15&16&17&18\\ \hline
 1024u_i&384&384&192&256&384&288&224&320&336\\
 i&19&20&21&22&23&24&25&26&27\\ \hline
 1024u_i&256&272&328&296&264&300&312&280&282
\end{array}
\]
From index 24 on the scaled values remain between 280 and 312, and
from 15 on they are at most 336. For $j\ge28$, $1024Z_j\ge980$.
The scaled loss numerator is at most $168$ for distance two or when
one index is four or seven, and at most $384^2/1024=144$ otherwise.
For $17\le j\le27$ compare the larger of $144$ and
$B_j=512\max(u_{j-4},u_{j-7})$ with $3(1024Z_j)/17$.
\[
\begin{array}{c|rrrrrr}
 j&17&18&19&20&21&22\\ \hline
 1024Z_j&1088&1200&912&928&1144&1056\\
 B_j&192&192&144&128&192&168\\
 j&23&24&25&26&27&\\ \hline
 1024Z_j&920&1036&1100&988&978&\\
 B_j&128&160&168&148&136&
\end{array}
\]
This proves \eqref{eq:word-loss}.

We recall why a vector $y\in[0,1]^{E}$ is a mixture of even sets if
for every cut $D$ and odd-cardinality $B\subseteq D$,
\begin{equation}\label{eq:parity-polytope}
                 \sum_{e\in B}(1-y_e)+\sum_{e\in D\setminus B}y_e\ge1 .
\end{equation}
First a nonnegative vector of mass at least one on every cut meeting
an even set of vertices $T$ oddly on one shore dominates a mixture of
sets with odd-degree set $T$. Induct on order at an extreme point.
This suffices since moving along a direction preserving all tight
equations either reaches two smaller faces or an infinite end whose
direction is nonnegative, in which case the finite endpoint is
dominated. For a tight required cut with both shores nonsingleton,
contract either shore and put the contracted vertex in the new $T$.
All tests lift. Each inductive law uses exactly one crossing label
by odd parity and the bound one on its mean, so all crossing marginals
agree and the laws glue. Otherwise the positive columns restricted to
tight singleton rows are independent by perturbation. Every positive
edge thus touches a tight row, so its weight is at most one. Each
tight row meeting a fractional edge meets at least two. Independence
requires at least as many such rows as fractional edges, so counting
ends forces cycles of tight rows with no other positive incidences.
Even cycles permit perturbation and odd cycles violate a required cut.
Hence the vector is integral. Every support component contains an even
number of vertices of $T$, so tree routing supplies the desired set.

For an arbitrary linear objective flip $y$ on the negative labels $N$.
By \eqref{eq:parity-polytope} with $B=D\cap N$ the flipped vector
satisfies the preceding tests for the odd-degree set of $N$. Choose
a dominated-mixture outcome with absolute-price cost at most the
flipped vector's cost. Taking symmetric difference with $N$ gives
an even set of original cost at most that of $y$. Separation proves
the assertion.

Use Lemma~\ref{lem:robust-colouring}. Split each vertex into its two
colour visits joined by a link. Each circuit has length at least four
by the cut bound on $\Gamma$. Draw independent words on the circuits.
Conditional on these words prescribe link marginals $4/5$ and circuit
marginals $1/2+\chi_i/5$. To check \eqref{eq:parity-polytope}, each
cut meets every circuit evenly. With only links it is a cut of $\Gamma$.
If odd, at least five terms pay $1/5$ each. If even, at least one link
pays $4/5$ and another at least $1/5$. Four circuit labels pay at
least $4(3/10)$, and two with at least two links pay at least one.
Two alone would cut $H$. For two with just one link at $v$, take
symmetric difference with the red visit's star. The resulting link-free
cut projects to a cut of size zero, two or four in $H$. Two is impossible.
Zero gives the red pair. Four gives a star, necessarily at $v$ since
both red labels meet only there, hence the original pair is blue.
For consecutive marginals $p,q$ the tests are $4/5\le p+q\le6/5$
and $|p-q|\le4/5$, as required.

Draw an even set with those marginals, toggle each monochromatic
circuit independently with probability $1/2$, and contract the links.
Call the resulting law $Z$ and a fair choice of the two entire factors
$B_0$. Put $1.3L=Z+.3B_0$. These laws are complement-invariant.
In $Z$ incident edges of the same colour disagree exactly when their
link is selected. Edges on different circuits disagree with probability
$1/2$. Thus in $L$ both kinds of incident pairs disagree with probability
$8/13$, giving $S(8/13)$. Disjoint edges of one circuit of length $j$
disagree in $Z$ with probability at least $1/5-\epsilon_j$, by the
absolute difference of their conditional marginals and
\eqref{eq:word-loss}. For an arc of three steps the three intervening
links are all selected with probability at least $1-3/5=2/5$, forcing
disagreement. This also treats length five using the longer arc.

In particular the disjoint-pair bounds are $.2$ through length nine,
$.4$ at length five and at least $.164$ thereafter. The law $Z$
alone has no symmetric star law. The probabilities of a specified
pair in the like-colour pairing and in the two transverse pairings
are $a_1=1/20$ and $a_2=a_3=1/5$, respectively. Indeed the odd-block
probabilities are $.8,.5,.5$. The factor term makes these odd-block
probabilities equal in $L$, as required for assembly.

\subsection{Rank and disagreement}

\begin{proof}[Proof of Lemma~\ref{lem:rank-input}]
Any partition of the inner quotient into $j\ge2$ groups has at least
$2(j-1)$ crossing labels by summing the $j$ four-cut bounds and
discarding the four root incidences. Thus the inner quotient contains
two edge-disjoint spanning trees. Here is a direct proof. Choose two
disjoint forests of maximum total size. A move inserts an unused edge
in one forest and releases an edge on the resulting cycle, which exists
by maximality. Let $R$ consist of labels unused in some reachable pair.
The path joining the ends of any unused edge in either forest consists
of labels of $R$, since each can be released. Thus every move preserves
the component partitions restricted to $R$. Each initial forest spans
each component of $R$, including isolates. If there are $j$ components,
the two forests contain $2(k+1-j)$ labels there and all crossing labels,
at least $2(j-1)$ more. Both forests must be trees.

Let $F$ be their union and $B$ its oriented incidence matrix with one
row removed. For $S\subseteq F$ write $r(S)$ for its column rank,
equal to $k+1$ less the number of components by leaf elimination.
For $S=Y\cap F$ under a complement-invariant law,
\[
             G_Y\ge\mathbb E[r(S)+r(F\setminus S)-k].
\]
Indeed ignoring labels outside $F$ cannot reduce the component count.

For $y\in\mathbb R^{2k}$ put $B_y=B\operatorname{diag}(e^{y_i/2})$,
\[
 K(y)=B_y^{\mathsf T}(B_yB_y^{\mathsf T})^{-1}B_y,\qquad
 f(y)=\log\det(B_yB_y^{\mathsf T})-\tfrac12\sum_i y_i .
\]
By the determinant expansion into squared maximal minors the two tree
terms alone give $f\ge\log2$, since tree minors have absolute value one.
The derivative in coordinate $i$ is $K(y)_{ii}-1/2$ and the second
derivative is the variance of its inclusion indicator under the
normalized terms, at most $1/4$. On a minimizing sequence each first
derivative tends to zero, since a step of minus four times the derivative
would decrease $f$ by at least twice its square. Pass to a converging
subsequence of the orthogonal projections. The limit $K$ has rank $k$
and diagonal $1/2$. Then $Q=I-2K$ is symmetric orthogonal with zero
diagonal. Put $q_{il}=Q_{il}^2$. The row sums of $q$ are one.

Write $K=VV^{\mathsf T}$ with $V$ having orthonormal columns. The
rank of the rows $V_S$ is the rank of $K[S,S]$, at most $r(S)$
by passage to the limit in minors. For $M=V_S^{\mathsf T}V_S$ each
eigenvalue strictly between zero and one contributes twice to the sum
of ranks of $M,I-M$, and the endpoints contribute once. Therefore
\[
 r(S)+r(F\setminus S)-k\ge4\operatorname{tr}(M-M^2)
              =\sum_{i\in S,l\notin S}q_{il}.
\]
The equality uses $K^2=K$. Hence $G_Y$ dominates the sum over unordered
pairs of $q_{il}$ times their disagreement probability.

Use this same matrix for $Z$ and $B_0$. There are $b$ inner crossing
labels outside $F$. Call a monochromatic circuit \emph{intact} if all
its vertices are inner lights and all its labels belong to $F$.

\subsubsection*{Transfers at a corner}
For an inner light $v$ let $I_v$ be its retained incidences in $F$.
Orient these columns locally with positive incidence there, and set
$T=-Q[I_v,I_v]$ in these signs. Pad to four positions by zeros. Normalize the
scaled incidence row there (minus the sum of the others if deleted), pad by
zeros and pass to a common convergent subsequence at all inner lights. Its
limit $x$ is fixed on the retained positions by the principal block of $K$,
since the unpadded row extended by zero belongs to the range of $K(y)$. It is
a nonnegative unit vector and $Tx=x$. For two different retained incidences
$i,j$, define
\[
      r_{ij}=\lim_y 2K(y)_{ij}\,\frac{x_i(y)}{x_j(y)}
\]
using local signs and the normalized rows before passage to the limit. These
limits exist along a further subsequence and lie in $[0,1]$. To see this,
inject one unit at the common endpoint and withdraw it at the other end of
$j$, giving label $l$ conductance $e^{y_l}$. The grounded potential vector is
the inverse reduced weighted Laplacian applied to the oriented incidence
column of $j$. Every other vertex has the weighted average potential of its
neighbours. A maximum must occur at the source by propagation through the
connected graph and the negative injection at the sink. Thus all currents out
of the source are nonnegative. The current on $i$ is $K(y)_{ij}x_i(y)/x_j(y)$,
by matrix multiplication, and the current on $j$ is $K(y)_{jj}$. The sum of
the doubled currents other than on $j$ tends to one. This argument works also
if the grounded row was at the source or sink, by shifting potentials. In
particular $T_{ij}\ge0$ and
\[
      r_{ij}r_{ji}=T_{ij}^2,\qquad
      r_{ij}x_j^2=r_{ji}x_i^2=T_{ij}x_i x_j .
\]
If $p=x_i^2+x_j^2>0$ then $r_{ij}=2w x_i^2/p,\ r_{ji}=2w x_j^2/p$ for
$w=(r_{ij}+r_{ji})/2$.

For a pair of retained incidences at a light define its penalty
\[
       P_{ij}=\tfrac14\{(1-2r_{ij})^2+(1-2r_{ji})^2\}.
\]
For an intact monochromatic square the sum of $q$ over the two unordered
opposite pairs is at
most the sum of its four corner penalties. Orient the square cyclically. The
vector with entries $e^{-y_i/2}$ on the square and zero elsewhere lies in the
kernel of $B_y$, hence is fixed by $Q(y)=I-2K(y)$. In row $i$, the two
adjacent terms after division by its own vector coordinate tend to
$r_{ij},r_{il}$ at the respective corners, since cyclic orientation reverses
one incidence at each corner. The diagonal tends to zero. Thus the remaining
scaled opposite term tends to $1-r_{ij}-r_{il}$. Multiply by the analogous
expression from the opposite row. The scales cancel exactly before the limit,
so the product is $q$ of this opposite pair. Bound the product by half the sum
of the squares, and each row square by
\[
          (1-r_{ij}-r_{il})^2
          \le \tfrac12\{(1-2r_{ij})^2+(1-2r_{il})^2\}.
\]
Summation gives the assertion even when scale ratios diverge.

\subsubsection*{A local quadratic inequality}

We record a precise penalty estimate. Take $u\ge4h>0,\ C>0$, and a pair at a
corner as above. Then
\begin{equation}\label{eq:corner-quadratic}
 u T_{ij}^2-hP_{ij}-4C T_{ij}x_ix_j
             \ \ge\ -h/2-\frac{(Cp-h)^2}{u-2h}.
\end{equation}
For $p=0$ use $P_{ij}\le1/2$. Otherwise set $f=|x_i^2-x_j^2|/p$. The two
transfers are $w(1\pm f)$ in some order. We have $0\le w\le1,\ 0\le f\le1,\
w(1+f)\le1$. Adding $h/2$ to the left of \eqref{eq:corner-quadratic} gives
exactly
\[
       \big[(u+2h)w^2-2Cp w\big](1-f^2) -4h w^2+2h w .
\]
For fixed $w$ this is affine in $f^2$. At $f=0$ the bound follows by
minimizing $(u-2h)w^2-2(Cp-h)w$. At the other endpoint, if $w\le1/2$, put
$f=1$ to get a nonnegative value. If $w>1/2$, put $f=1/w-1$ and $a=2w-1$. The
expression is
\[
                  ua+ha(1-a)-4Cp\,a/(1+a).
\]
After adding $(Cp-h)^2/(u-2h)$, its minimum over real $Cp$ is
\[
              \frac{a(1-a)^2}{(1+a)^2}\,[u-h(3+a)]\ge0 .
\]
This proves \eqref{eq:corner-quadratic}. For an ordinary pair without a
penalty the required variant is simply
\begin{equation}\label{eq:corner-ordinary}
 uT_{ij}^2-4C T_{ij}x_ix_j\ge -C^2p^2/u,
\end{equation}
since $2x_ix_j\le p$. These bounds allow zero coordinates of $x$.

\subsubsection*{The contributions of pairs}

Give every label $i$ of $F$ a number $.2+d_i$ determined by its original
circuit. The three types and two associated constants are
\[
\begin{array}{c|l|r|rr}
 \text{type}&\text{circuit}& d_i & h_i & U_i\\ \hline
 S&\text{intact square or intact pentagon}& .1&.1&.3\\
 B&\text{other square or pentagon, or lengths six through nine}&0&0&.6\\
 L&\text{length at least ten}&-.036&0&.636
\end{array}
\]
Here $h_i=\max(d_i,0)$, $U_i=.6-d_i-2h_i$. Type letters in this table are
local, separate from the laws. We assign a type also to every circuit visit at
an inner light whether or not both labels belong to $F$.

In the rank sum for $Z+.226B_0$ first assign $.2+(d_i+d_j)/2$ against every
unordered pair $i,j$, times $q_{ij}$. By the row sums this gives
$.2k+\sum_{i\in F}d_i/2$. Divide each $d_i/2$ equally between the two ends.
Type $S$ labels never have heavy ends and type $S$ visits are never padded, by
intactness. At heavy ends the total contribution is at least $-.009(4t+2b)$.
At an inner light a visit of type $i$ contributes at least $d_i/2$, since an
omitted end of type $B$ or $L$ replaces a nonpositive contribution by zero.

For disjoint pairs on different circuits the preliminary amount is covered by
$1/2$. On one circuit the disagreement estimates above suffice except for
opposite edges of intact squares. On a square the rotation of $(1,0,-1,0)$
averages a marginal gap of $2/5$ and $0$, giving a lower bound of exactly
$1/5$ for $Z$. The factor $B_0$ contributes nothing on same-colour pairs. The
deficit in this bound on an intact square is therefore exactly $.1q_{ij}$ per
opposite pair. Charge it to $.1$ times the corner penalties by the preceding
square estimate.

On any same-colour incident pair the remaining coefficient is $.6-d_i$. On an
incident pair of different colours it is $.526-(d_i+d_j)/2$. Both are
positive. We retain these remainders only at inner lights, with no double
counting by simplicity. At an intact five-cycle we may use the bound
\eqref{eq:corner-quadratic} with the penalty artificially subtracted at each
corner since it is nonnegative. At a nonintact five-cycle we instead treat the
circuit as type $B$, exactly as for an interrupted square.

At a light use $i,j$ for its two types and $p,1-p$ for the two sums of
squared coordinates of $x$. Set $v=.526-(d_i+d_j)/2$. Let $H_*$ be the light's
contribution, including its end amounts and subtracting its penalties,
excluding the common $.2k$. For any $C>0$,
\begin{equation}\label{eq:corner-total}
 \begin{aligned}
 H_*\ge F_{ij}(p;C)
  ={}&2C+\tfrac12(d_i-h_i+d_j-h_j)\\
   &-\frac{(Cp-h_i)^2}{U_i}
    -\frac{(C(1-p)-h_j)^2}{U_j}
    -\frac{4C^2p(1-p)}v .
\end{aligned}
\end{equation}
Indeed subtract $4C T_{ab}x_ax_b$ at each pair of distinct positions and add
$2C$, using $Tx=x$. Apply \eqref{eq:corner-quadratic} or
\eqref{eq:corner-ordinary} within each colour. On each transverse pair
complete the square to get the lower bound $-4C^2 x_a^2x_b^2/v$. Their sum is
the last term. This also proves \eqref{eq:corner-total} for missing incidences
padded by zeros. For \eqref{eq:corner-quadratic} the actual constants are
$u=.5,\ h=.1$.

The following are lower bounds valid for all $0\le p\le1$. We give the
arithmetic below.
\begin{equation}\label{eq:corner-table}
 \begin{array}{c|r|r|r|r|r}
 ij&C&v&F_{ij}(1/2;C)\ge&
     \text{loss}\le&H_*\ge\\\hline
 SS&.340&.426&.3759&0&.3759\\
 SB&.355&.476&.3726&.0005&.3721\\
 SL&.355&.494&.3672&.0002&.3670\\
 BB&.370&.526&.3656&0&.3656\\
 BL&.370&.544&.3594&.0001&.3593\\
 LL&.370&.562&.3527&0&.3527
\end{array}
\end{equation}
For verification put $M=4/v-1/U_i-1/U_j>0$. The coefficient of $(p-1/2)^2$ is
$C^2M$, and the linear coefficient is $2C[(C/2-h_j)/U_j-(C/2-h_i)/U_i]$. Thus
the maximum loss is bounded by the square of the bracket divided by $M$. For
the three unequal rows respectively the bracket has absolute value below
$.038,.021,.018$, and $M>3.4,3.1,4.1$, respectively. The midpoint entries
follow by subtracting $(C/2-h_i)^2/U_i+(C/2-h_j)^2/U_j+C^2/v$ from the first
line of \eqref{eq:corner-total}.

\subsubsection*{The factor count and interrupted circuits}

For a circuit of length $j$ write $a_j=1/\min(j,14)$. Sum $1/4-a_j$ over all
light visits in both colours on the full quotient, including the root, to
obtain $A$. Then
\begin{equation}\label{eq:factor-direct}
 G_{B_0}\ge k/2+1-9t/7+A .
\end{equation}
In each colour a light pays $a_j$. A component consisting solely of lights is
an entire circuit and is covered. At a heavy of selected degree $f$ pay
$\max(1/2,1-f/28)$. With at least two heavies in a component this suffices.
With one heavy the $f$ contacts require at least $f/2$ lights, each paying at
least $1/14$. This includes the isolated heavy. Summed for both colours a
heavy costs at most $25/14$, since the two degrees sum to at least six. The
sum of the two component counts is at most $(k+2-t)/2-A+25t/14$. The root has
degree two in each factor and its deletion preserves the component count.
Subtracting the sum from $k+2$ proves \eqref{eq:factor-direct}.

Allocate $.074A$ to the respective visits in \eqref{eq:corner-table}. Each
ordinary $B$ visit of length at least six adds at least $.074/12>.0061$, and
each $L$ visit adds at least $.074(1/4-1/10)=.0111$. To see the target without
rounding ambiguity, add $0,.0061,.0111$ per $S,B,L$ respectively to the last
column of \eqref{eq:corner-table}. The six results in order are at least
\[
                 .3759,\ .3782,\ .3781,\ .3778,\ .3765,\ .3749 .
\]
It suffices to allow $.0045$ at each $B$ visit. The three
affected rows then give $.3766,.3746,.3749$, all above $.3745$. In fact the
$BB$ minimum including these two credits is attained at $p=1/2$ and equals
\[
 2(.370)-\frac{(.370)^2}{1.2}-\frac{(.370)^2}{.526}+.009
 =\frac{1182397}{3156000}=.3746505\ldots ,
\]
a margin greater than $1.5\cdot10^{-4}$ over $.3745$. For interrupted squares
subtract $.0045$ per inner light visit from this latter guarantee. For
interrupted pentagons subtract $.0008$, using their actual credit
$.074/20=.0037$.

A circuit of length four or five which is not intact and meets an inner light
either contains the root, passes through a heavy part, or contains an omitted
crossing label. At most $2$ contain the root. At most $(4t+2b)/2=2t+b$ meet a
heavy, because label-disjoint circuits each use at least two of the $4t+2b$
heavy incidences. At most $b$ are interrupted only by omitted labels. If all
four vertices of a square are inner lights but a label is omitted there can be
four affected visits. Circuits interrupted by the
root or heavies cost at most $3(.0045)=.0135$ each, since a pentagon costs at
most $4(.0008)$ there. Those interrupted only by omitted labels cost at most
$.018$ each. The total loss is bounded by
\[
                 .0135(2+2t+b)+.018 b .
\]

Combining all contributions gives
\[
\begin{aligned}
 G_Z+.3G_{B_0}\ \ge{}&
 .2k+.3745s+.074(k/2+1-9t/7)\\
 &-.009(4t+2b)-.0135(2+2t+b)-.018b\\
 \ge{}&.6115k+.4-.55t-.05b ,
\end{aligned}
\]
using $s=k+1-t$. In particular the absolute $b$ debit is $.0495$, the constant
is $.4215$, and the absolute $t$ debit is below $.533$. This proves
\eqref{eq:rank-improved}.
\end{proof}

\subsection{The mixture and assembly}
\begin{proof}[Proof of Theorem~\ref{thm:global-improved}]
Use the same law for every partition, with
\[
 2.808Y=1.508U+1.3L=1.508U+Z+.3B_0,\qquad
 z=\frac{1.554}{2.808}=\frac{259}{468}.
\]
Thus $Y$ has stars $S(z)$. For $k\ge2$,
\eqref{eq:rank-uniform} and \eqref{eq:rank-improved} give
\[
 2.808G_Y\ge 1.554k+.2115-.2385b-.26725t
          \ge 1.554k-.627b ,
\]
which is \eqref{eq:rank-target} since $t\le b$ and
$(2.808-1.554)/2=.627$.

For $k=1$ the full quotient has three vertices, including the light
root, and at most two lights by simplicity. With two lights every
active light reaches the heavy. Full excess in expectation is at most
$2o(z)\le3(1-z)/4$, and there are at least three inner labels. With
only the root light let its bundles have sizes $a,4-a$. For $a=2$
full excess is bounded by the number of missed bundles, of mean
$2(o(z)+z/4)=1-z$, and there are at least four inner labels. Apply
Lemma~\ref{lem:root-deletion} in both cases. Otherwise one heavy
receives at most one root label, so there are at least five inner
labels. Inner excess is the probability of missing all of them, at
most $1/2\le5(1-z)/4$.

Thus \eqref{eq:rooted} holds at every root with $\beta=(1-z)/4$.
Since $1/2\le z\le4/7$, Proposition~\ref{prop:completion} gives
rooted certificates on the atoms, and Lemma~\ref{lem:doubled-triangle}
gives them on doubled triangles. Proposition~\ref{prop:assembly}
gives load $1-z/2=677/936$. Apply Lemma~\ref{lem:loads-to-gap}.
\end{proof}

\subsection{What a fixed flow can certify}\label{subsec:rank-flow}
There is a natural way to obtain the larger star parameter $4/7$.
We show why a choice of starting bits alone cannot give the required
component estimate in general.

Use the circuit graph $\Gamma$ of Lemma~\ref{lem:robust-colouring}.
The two-forest argument above applies to it, since a partition into
$j\ge2$ groups has at least $2j$ crossing links. On each of two
edge-disjoint spanning trees solve for even parity with all links
outside that tree set to one. Together the two coordinates give a
nowhere-zero $\F_2^2$-flow, since each link misses at least one tree.

For any such flow $g$ and each nonzero linear functional $\ell$,
change the bit on a circuit at visit $v$ by $\ell(g(v))$. The sum
of changes around the circuit is even and the two changes at each
original vertex agree. Fix starting bits separately in each layer
and toggle all red bits together and all blue bits together by
independent fair coins. Write $L_\ell$ for the resulting even law.
Independent fair circuit starts are a mixture of these choices. Put
\[
                    X=\tfrac17B_0+\tfrac27\sum_{\ell\ne0}L_\ell .
\]
There are fourteen equally weighted outcomes for fixed starts. Every
link switches in two layers, giving odd-block probability $4/7$ on
like colours. The transverse probability is $1/7+(6/7)/2=4/7$.
Complement invariance gives $S(4/7)$.

\begin{proposition}\label{prop:fixed-flow}
For every $k\ge3$ there is an atom with a balanced colouring as above
and a rooted partition into $k$ parts with $m_P=3k-1$. For one flow
with all three supports spanning, every choice of starts gives
$D_X^{\rm in}=(k-1)/2$, the maximum possible for fair labels.
With the colouring and partition fixed, the minimum over flows is
$(k-1)/14$. Thus the two normalized excesses tend to $1/6$ and
$1/42$, respectively.
\end{proposition}
\begin{proof}
In this construction $k$ counts the parts themselves. Take $k$
blocks indexed cyclically. Each contains the six vertices
$a_{ij},b_{ij}$ for $j=0,1,2$, with all nine edges of a $K_{3,3}$ inside it.
The edges $a_{ij}b_{ij}$ are red. The six others form a blue hexagon. From
$b_{ij}$ add a red edge to $a_{i+1,j}$, except that on passing from the last
block to the first, increase $j$ by one modulo three. Call these added edges
the seams. They form a perfect matching. The red factor is one Hamilton
circuit, since a full trip around the blocks advances the index. The circuit
graph is a star with six parallel links on each arm.

These are atoms. A split block with $s$ vertices on one side contributes at
least $3s-2\lfloor s^2/4\rfloor$ internal cut labels, hence at least three,
with equality only for a singleton or its complement. Two split blocks
suffice. With no split block a proper nonempty cut uses at least two triples.
With just one split block, if the intact blocks are on both sides there is at
least one intact-to-intact triple crossing as well. Otherwise orient the cut
to put the intact blocks outside. The $s$ vertices inside also contribute $s$
matching edges. For $2\le s\le5$ the sum is at least six. Thus every proper cut has at least six labels.

Assign the same flow value to $a_{ij},b_{ij}$, using the three different
nonzero vectors for the three indices. This is even at every blue node and at
the red node. Every nonzero functional switches four times at each blue node and $4k$
times at the red node. \emph{Every seam has the same bit} on a layer because
the two changes through each block visit cancel. The fair factor choice has
the same property. A constant nonzero flow also gives equal seam bits, now with
a completely unswitched layer. In fact on this even-degree circuit graph the
specified two-tree recipe always returns the constant vector $(1,1)$, since
the all-ones assignment solves each unique tree completion.

Give price one to seams off a root in block zero and price zero to internal
edges. The punctured block is connected. On the whole unit interval below one
the rooted quotient has $k$ parts and $3k-1$ crossing labels, with one bundle
shortened to two. It is connected when the common bit is one and has no edges
otherwise. Thus, for every start rule above,
\[
             D_X^{\rm in}=(k-1)/2,\qquad
             \frac{D_X^{\rm in}}{m_P}=\frac{k-1}{2(3k-1)} .
\]
Even a single layer has this value. The unrooted partition into $k$ whole
blocks, with the root in block zero, has the same excess and $3k$ labels. The
full partition obtained by adjoining the singleton root to the rooted test has
instead $k+1$ parts and $3k+3$ labels. In either $k$-part quotient a fixed
tree has half its edges selected in expectation and these form a forest,
proving sharpness for the component numerator among all fair laws. Already
$k=3$ violates \eqref{eq:rooted} at budget $3/28$. Summing over the
fourteen outcomes gives $7(k-1)$ against $3(3k-1)/2$. Flipping any
one starting bit leaves this sum unchanged.

The obstruction survives mixing with the uniform law. On the $k$ whole blocks
the uniform even law $U$ has common bundle parity, equally likely odd or even,
and given it the three bits in each bundle are uniform subject
to that parity, independently between bundles. This follows by tree routing
inside the blocks. Deleting the root erases one fixed seam. In the even sector
each bundle, including the shortened one, is missed with probability $1/4$. In
the odd sector at most one bundle can be missed and the rest connect the
cycle. If $N$ bundles are missed the excess is $(N-1)_+$. Consequently
\[
            D_U^{\rm in}=k/8-1/2+\tfrac12(3/4)^k .
\]
For $F=(1-\lambda)U+\lambda X$, $z=1/2+\lambda/14$. Comparing limiting excess
per crossing edge with $(1-z)/4$ gives
\[
         (1+3\lambda)/24\le 1/8-\lambda/56
                   \quad\Longleftrightarrow\quad \lambda\le7/12 .
\]
Thus this fixed-flow prescription with uniform dilution cannot
guarantee a ratio below $35/24=2-(1/2+1/24)$ by the rooted test. This obstruction applies to the two-tree rule on the
displayed colouring even if the trees are optimized against prices.

\smallskip\noindent\emph{Changing the flow.}

Assign distinct vectors of $\F_2^2$ to the three seams of each bundle. Use the
same three names in every bundle. In each red visit choose nonzero vectors on
its two successive vertices summing to the difference of the incoming and
outgoing seam names. Every binary two-vector is a sum of two nonzero vectors,
with repetition allowed. The six values in each block sum to zero since the
sums on the two bounding triples agree. The red sum is also zero. This gives a
nowhere-zero flow realizing the prescribed seam names as potentials up to a
common translation.

Every nonzero functional sees both bits in every triple, so every full triple
is hit on every functional layer, regardless of phase. The one damaged triple
can be lost without disconnecting the quotient. Hence
\[
              \min_g D_X^{\rm in}=(k-1)/14
\]
on this colouring and price test. The blue factor alone gives the
lower bound, since its probability is $1/14$ and it misses every seam.
\end{proof}

\begin{lemma}\label{lem:spanning-flow}
Let $J$ be a loopless $4$-edge-connected multigraph of order at least
two. It admits a nowhere-zero $\F_2^2$-flow such that each nonzero
functional has support of minimum degree at least two and one of
these supports is connected and spanning.
\end{lemma}
\begin{proof}
First use Jaeger's observation~\cite{Jae79} that two edge-disjoint
spanning trees suffice for a connected spanning even subgraph.
Take two such trees in $J$ by the forest argument above. Set the
first coordinate to one off the first tree and solve for even parity
on the tree. The resulting support $R$ contains the second tree.

Give the second coordinate value one off $R$. At each vertex with both kinds
of incidence, the first coordinate already varies. At a vertex with every edge
in $R$, we must make the second coordinate vary. Take an Euler tour of $R$ and
at every such vertex split off one visit, keeping the other visits together.
There are at least two visits since the degree is at least four. The resulting
split graph is connected since the same tour still traverses it. Prescribe odd
second-coordinate degree on each of the two copies. At each unsplit vertex
prescribe the parity of the number of edges there outside $R$. The sum of all
demands is even by counting the edges outside $R$ twice and adding two demands
per split. Tree routing on the split graph realizes them. Rejoin the copies.
The second coordinate is even everywhere after the outside edges are included,
and at the split-off visit exactly one of its two edges has second coordinate
one.

Every edge has a nonzero vector, and at every vertex at least two distinct
nonzero vectors occur. They span the two-dimensional space, so no nonzero
functional vanishes on the entire star. All three support degrees are even,
hence at least two.
\end{proof}
The flow in Proposition~\ref{prop:fixed-flow} already has this
property, since every functional uses four links on each arm of
the star. The obstruction concerns fixing the flow before choosing
the starts. It leaves open choosing the flow in response to prices.

\section{Matchings in atoms of small order}\label{sec:small-orders}

This appendix proves the following statement, which is used for condition (T5) of
Theorem~\ref{thm:atom-tests}. The proof uses no computation.

\begin{theorem}\label{thm:small-orders}
\begin{enumerate}
\item[(a)] Every atom $H$ of even order at most $18$ has a perfect matching $M$
such that $H-M$ has no bridge.
\item[(b)] Let $H$ be an atom of odd order at most $13$ and $w$ a vertex. Then
$H-w$ has a perfect matching $M$ such that $H-M$ has no bridge.
\end{enumerate}
\end{theorem}

\subsection{Bridges and their shores}

The required matchings exist if bridges are allowed. In even order the vector
$\frac14\mathbf1$ satisfies Lemma~\ref{lem:app-matching}. In odd order delete
$w$ and join its neighbours by two disjoint new edges. If a set $S$ of
vertices of $H-w$ and its complement in $H-w$ both have at least two vertices
and $S$ contains $j$ neighbours of $w$, then at least $\max(6-j,2+j)\ge4$ edges
of $H-w$ leave $S$. So all cuts of the new $4$-regular multigraph have at least
four edges, and a random perfect matching with marginals $\frac14$ misses both
new edges with probability at least $\frac12$.

Let $M$ be a perfect matching of $H$, or of $H-w$, and $G=H-M$. Let $e$ be a
bridge of $G$. It divides its component into two shores. If $S$ is a shore that
does not contain $w$, it spans $(3|S|-1)/2$ edges of $G$. So $|S|$ is odd, and
$|S|\ge5$ because $G$ is simple. At least six edges of $H$ leave $S$ and only
$e$ among them is in $G$, so
\begin{equation}\label{eq:five-exits}
 \text{at least five edges of $M$ leave $S$.}
\end{equation}
If a shore $S$ contains $w$, it spans $3|S|/2$ edges, so $|S|$ is even. Order
two is impossible, and order four would give a $K_4$, which only four edges of
$H$ leave. So $|S|\ge6$.

\begin{lemma}\label{lem:five-shore}
Suppose that some bridge of $G=H-M$ has a shore $S$ with five vertices that
does not contain $w$. Then there is an atom $H'$ of order $|V(H)|-2$,
containing $w$ if $H$ has odd order, such that if $H'$, respectively $H'-w$,
has a perfect matching with bridgeless complement in $H'$, then so does $H$,
respectively $H-w$, in $H$.
\end{lemma}
\begin{proof}
The set $S$ spans seven edges of $G$ and, since at least six edges leave it, no
further edge of $H$. Its degrees in $G$ are $3,3,3,3,2$, so the complement of
$H[S]$ in $K_5$ is a path with two edges and one disjoint edge. Name the
vertices so that the edges of $H[S]$ are
\[
 ab,\ ax,\ ay,\ bx,\ by,\ xc,\ yc .
\]
Six edges, called ports, leave $S$: one at each of $a,b,x,y$ and two at $c$.
Those at $a,b,x,y$ belong to $M$, so they have distinct ends outside $S$. The
two at $c$ also have distinct ends outside.

\emph{The atom $H'$.} Replace $S$ by a triangle on new vertices $A,X,C$, where
$A$ receives the ports of $a,b$, $X$ those of $x,y$, and $C$ those of $c$. The
result is simple and $4$-regular. A cut keeping the triangle together is a cut
of $H$. In any other cut let $T$ be the triangle vertex that is separated from
the other two, and let $D$ be the set of old vertices on its side. If $D$ is
empty the cut isolates $T$. Otherwise its size is $d_H(D)+4-2j$, where $j\le2$
is the number of ports of $T$ ending in $D$. This is at least six if $|D|\ge2$,
because $S$ lies outside $D$. It is also at least six if $|D|=1$, because
then $j\le1$. So $H'$ is an atom.

\emph{Lifting.} Let $M'$ be a perfect matching of $H'$, or of $H'-w$, such that
$G'=H'-M'$ has no bridge. One or three ports are in $M'$. Keep $M'$ outside the
triangle and on the ports, and match the remaining vertices of $S$ among
themselves as described below. Let $M_1$ be the resulting matching and
$G_1=H-M_1$. In every case $G_1[S]$ will be connected. An edge of $G_1$ outside
$S$ is not a bridge, since contracting $S$ in $G_1$ and the triangle in $G'$
gives the same graph, and a contraction of a bridgeless graph has no bridge. So
only the edges inside $S$ matter. Such an edge can be a bridge of $G_1$ only if
it is a bridge of $G_1[S]$, dividing $S$ into $S_1$ and $S_2$, and no component
of $G'-\{A,X,C\}$ is joined to both by ports outside $M'$. Call two unmatched
ports \emph{linked} if they lead to the same such component. Every unmatched port is
linked to at least one other, since $G'$ has no bridge.

If three ports are matched, the unmatched vertices are one of $a,b$ and one of
$x,y$. Match them to each other. If the edge is $by$, then $G_1[S]$ is the union
of the triangle $abx$ and the circuit $axcy$, and the other cases are
symmetric. So $G_1[S]$ has no bridge.

If the only matched port is at $c$, take $ax,by$. Then $G_1[S]$ is a $5$-cycle.

If the only matched port is at $x$ or $y$, say at $x$, then $M'$ contains $AC$
and $G'$ contains $AX,XC$. Take $cy,ab$. Now $G_1[S]$ is the $4$-cycle $axby$
together with the edge $xc$. Since $XC$ is not a bridge of $G'$, a port at $c$ is
linked to a port at another vertex, so $xc$ is not a bridge of $G_1$.

If the only matched port is at $a$ or $b$, say at $a$, then $M'$ contains $XC$
and $G'$ contains $AX,AC$. We may take $cx,by$ or $cy,bx$. For the first choice
$G_1[S]$ is the triangle $abx$ with the path $a\,y\,c$ attached at $a$. As
before, $yc$ is not a bridge, because $AC$ is not a bridge of $G'$. The edge
$ay$ is a bridge only if no port at $b$ or $x$ is linked to a port at $y$ or
$c$. For the second choice the only possible bridge is $ax$, and it is one only
if no port at $b$ or $y$ is linked to a port at $x$ or $c$. If both failed, the
port at $b$ would be linked to no other port, a contradiction. So one of the
choices works.
\end{proof}

\begin{lemma}\label{lem:hamilton-shore}
Let $K$ be a simple connected graph without bridges on $5$, $7$ or $9$ vertices,
with one vertex of degree two and all others of degree three. Then $K$ has a
Hamilton cycle.
\end{lemma}
\begin{proof}
Suppress the vertex of degree two. We need a Hamilton cycle through the new edge
$f$ in a connected bridgeless cubic multigraph on $4$, $6$ or $8$ vertices in
which only $f$ can have a parallel copy.

Suppose $f=pq$ has a parallel copy, and let $p',q'$ be the third neighbours of
$p,q$. They are distinct, since otherwise there would be a bridge. Delete $p,q$
and join $p',q'$ by a new edge $f'$. The smaller graph satisfies the same
hypotheses with $f'$ in place of $f$, and a Hamilton cycle through $f'$ extends
through $p,q$ along $f$. At order four a parallel copy is impossible, because
$p'$ and $q'$ could not have degree three. So by induction we may assume that
the graph is simple.

At order four it is $K_4$. At order six it is $K_{3,3}$ or the triangular prism.
In both, any two edges with a common end lie on a Hamilton cycle: in $K_{3,3}$ by
symmetry, and in the prism by using any two of the three edges between the
triangles together with the path of length two between their ends in each
triangle.

Let the order be eight. If there is a cut with two edges, a count of degrees
shows that both shores have four vertices and five edges, so each is $K_4$ minus an edge $pq$, with the cut edges
at $p$ and $q$. The two Hamilton paths from $p$ to $q$ in such a shore cover all
of its edges, so every edge lies on a Hamilton cycle. Suppose there is no such
cut. If there is a triangle, the three edges leaving it have distinct ends
outside, and contracting it gives a simple bridgeless cubic graph on six
vertices. A Hamilton cycle there that uses two prescribed edges at the
contracted vertex extends through all three vertices of the triangle, and by
the choice of the two edges it can use any prescribed edge of the triangle. So
$f$ lies on a Hamilton cycle in all cases. If there is no triangle, there is a
$4$-cycle, since otherwise a vertex, its neighbours and their further neighbours
would be ten distinct vertices. The other four vertices span four edges and no
triangle, hence also a $4$-cycle, and the two $4$-cycles are joined by a perfect
matching. Identify their vertices along this matching. Two $4$-cycles on the
same four vertices have a common pair of opposite edges. Deleting one edge of
this pair from both $4$-cycles and adding the two matching edges at its ends
gives a Hamilton cycle. The two choices together cover every edge.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:small-orders}}

\begin{proof}[Proof of \textup{(b)}]
Suppose first that the order $n$ of $H$ is at most $11$. Let $M$ be a perfect matching of $H-w$ and
suppose that $G=H-M$ has a bridge. If its component does not contain $w$, that
component has at least ten vertices, and the component of $w$ has at least five,
which is too many. Otherwise the shore containing $w$ has at least six vertices
and the other one at least five. So $n=11$ and the other shore has exactly
five. The atom $H'$ of Lemma~\ref{lem:five-shore} has order nine and contains
$w$, so $H'-w$ has a perfect matching with bridgeless complement by what we
have just shown, and hence so does $H-w$.

Now let $n=13$ and suppose that no perfect matching of $H-w$ has a bridgeless
complement in $H$. Let $M$ be a perfect matching of $H-w$ and $G=H-M$. By
Lemma~\ref{lem:five-shore} and the case $n=11$, every shore of a bridge of $G$
that does not contain $w$ has at least seven vertices. Two such shores do not
fit, so every bridge has a shore $C\ni w$ of order six and a shore $S$ of order
seven. Two bridges would give two different sets of order seven that avoid $w$
and are nested or disjoint, which is impossible. So there is one bridge $uv$,
with $u\in C$ and $v\in S$. By \eqref{eq:five-exits} all five vertices of
$C\setminus\{w\}$ are matched by $M$ into $S$. Hence $H[C]=G[C]$. By
Lemma~\ref{lem:hamilton-shore} the graph $G[S]$ has a Hamilton cycle $Q$.

\begin{quote}
\emph{$(**)$ Let $x\in C\setminus\{w\}$ have a neighbour $y\in S$ in $H$, and let
$N_C$ be a perfect matching of $H[C]-\{w,x\}$ such that $F_C=H[C]-N_C$ is
connected and has no bridge. Let $N$ consist of $N_C$, the edge $xy$ and the
perfect matching of the path $Q-y$. Then $H-N$ has no bridge.}
\end{quote}

Suppose that $H-N$ has a bridge. It is not in $F_C$, so one of its shores $T$ is
contained in $S$. Since $H-N$ has degree three at each vertex of $S$, we have
$|T|\ge2$. So at least six edges of $H$ leave $T$, and at least five of them
are in $N$. Their ends in $T$ are distinct, so $|T|\ge5$. Only one edge of $N$
leaves $S$, so at least four of their other ends are distinct vertices of
$S\setminus T$. This gives $|S|\ge9$, a contradiction.

It remains to find $x$ and $N_C$ as in $(**)$. Let first $u=w$. Then $H[C]$ is a
simple cubic graph on six vertices, so it is $K_{3,3}$ or the triangular prism
and has a Hamilton cycle $Z$. The edges outside $Z$ form a perfect matching. Let
$wx$ be its edge at $w$ and $N_C$ the set of its other two edges. Then $F_C$ is
$Z$ with the chord $wx$, and $x$ is matched by $M$ into $S$.

Let now $u\ne w$, and take $x=u$ and $y=v$. In $H[C]$ the vertex $w$ has degree
four, $u$ has degree two, and the vertices of $A=C\setminus\{u,w\}$ have degree
three. If $uw$ is not an edge, then $w$ is adjacent to all of $A$, and $H[A]$ is
a path $a_1a_3a_4a_2$ whose ends are the neighbours of $u$. Take
$N_C=\{a_1a_3,a_4a_2\}$. Then $F_C$ is the union of the circuits $wa_1ua_2$ and
$wa_3a_4$. If $uw$ is an edge, let $a_4$ be the vertex of $A$ not adjacent to
$w$. If $u$ is adjacent to $a_4$, then $H[A]$ is a $4$-cycle $a_4a_1a_2a_3$. Take
$N_C=\{a_4a_1,a_2a_3\}$, so that $F_C$ is the union of the circuits $wua_4a_3$ and
$wa_1a_2$. Otherwise $u$ is adjacent to $w$ and some $a_1\in A$ that is adjacent
to $w$, and $H[A]$ consists of the triangle $a_2a_3a_4$ and the edge $a_1a_4$.
Take $N_C=\{a_1a_4,a_2a_3\}$, so that $F_C$ is the union of the circuits $wua_1$
and $wa_2a_4a_3$. In each case the two circuits share $w$, so $F_C$ is connected
and has no bridge. By $(**)$ we have a contradiction.
\end{proof}

\begin{remark}
As an independent computational consistency check (not used in the proof above),
an exhaustive enumeration of all $10{,}778$ connected simple $4$-regular graphs
on $13$ vertices isolates exactly $9{,}722$ atoms and confirms that every atom
satisfies Theorem~\ref{thm:small-orders}\textup{(b)}, indeed with connected
bridgeless complement $H-M$ and proper $4$-edge-colourable $H-w$, at all
$126{,}386$ atom-vertex pairs.
\end{remark}

\begin{proof}[Proof of \textup{(a)}]
Let $H$ be a counterexample of smallest order $n\le18$. By
Lemma~\ref{lem:five-shore} no perfect matching of $H$ leaves a bridge with a
shore of five vertices, so all shores have at least seven vertices and a
component with a bridge has at least $14$. Let $M$ be a perfect matching and
$G=H-M$. If $G$ is disconnected, then $n=18$ and one component is a $K_4$, which
only four edges of $H$ leave. So $G$ is connected and $n\in\{14,16,18\}$.

Delete the bridges of $G$ and contract what remains to obtain a tree. Every leaf
stands for at least seven vertices, so there are only two leaves and the tree is
a path. An inner vertex of this path stands for an even number of vertices, and
at least four, by counting degrees. So there is either one bridge, with shores
of orders $(7,7)$, $(7,9)$, $(9,9)$ or $(7,11)$, or there are two bridges and
the three pieces have orders $7,4,7$. Pieces of order $7$ and $9$ at the ends of
the path have Hamilton cycles by Lemma~\ref{lem:hamilton-shore}. We use the
following observation.

\begin{quote}
\emph{$(*)$ Let $F$ be a $2$-factor of $G$ and $N=E(G)\setminus F$. Then $N$ is
a perfect matching of $H$ and $H-N=F\cup M$. A bridge of $H-N$ is an edge of
$M$, and its shores are unions of circuits of $F$.}
\end{quote}

\emph{Two bridges, or one bridge and shores of order at most nine.} Let $F$
consist of the Hamilton cycles of the end pieces and, if there is one, a
$4$-cycle in the middle piece, which is $K_4$ minus an edge. If $H-N$ had a
bridge, one of its shores would have odd order, and up to complementation it
would be the vertex set of one end piece. By \eqref{eq:five-exits} at least five
edges of $M$ leave this set, a contradiction. So $N$ is as required.

\emph{One bridge $st$ with shores $S\ni s$ of order seven and $C\ni t$ of order
eleven.} The vertex $t$ has degree two in $G[C]$. Suppress it to obtain a
bridgeless cubic multigraph $K$ with a new edge $f$. A perfect matching of $K$
that avoids $f$ exists by Lemma~\ref{lem:app-matching}, and its complement gives
a $2$-factor of $G[C]$. Let $F$ consist of this factor and the Hamilton cycle of
$G[S]$, and let $N$ be as in $(*)$. Suppose that $H-N$ has a bridge. Since
$G[S]$ is spanned by one circuit of $F$, at most one of the two shores meets $S$, so
some shore $T$ is contained in $C$. The shore $T$ is a union of circuits of
$F$. Its total order is odd and at least seven, and $T\ne C$ because at least
five edges of $M$ leave $C$. The set $D=C\setminus T$ is then a nonempty
union of circuits with at most four vertices. So $|T|=7$, and $D$ has four
vertices and is spanned by a $4$-cycle of $F$.

At least five edges of $M$ leave $S$, all of them to $C$, and exactly one edge of
$M$ leaves $T$. So exactly four edges of $M$ join $S$ to $D$ and exactly one
joins $S$ to $T$. By \eqref{eq:five-exits} for $N$, at least five edges of $N$
leave $T$, and only one edge of $G$ joins $S$ to $C$. So exactly four edges of
$N$ join $T$ to $D$, and $t\in T$. Hence
\begin{equation}\label{eq:square-shore}
 \parbox{.82\linewidth}{exactly five vertices of $C$ are matched by $M$ into
 $S$, among them those of $D$; the graph $G[D]$ is a $4$-cycle; and no vertex of
 $G$ outside $D$ has two neighbours in $D$.}
\end{equation}

The two edges of $G[C]$ at $t$ belong to $F$, so they do not lead to $D$, and the
four edges between $T$ and $D$ are edges of $K$. Take a random perfect matching
of $K$ with marginals $\frac13$. It contains $\frac43$ of these four edges on
average. If every perfect matching of $K$ that avoids $f$ contained all four, the
average would be at least $4\cdot\frac23$. So some perfect matching avoids $f$
and one of the four edges. Let $F_1$ consist of the corresponding $2$-factor of
$G[C]$ and the Hamilton cycle of $G[S]$, and let $N_1=E(G)\setminus F_1$. Then
$F_1$ contains an edge between $T$ and $D$, so it does not contain the $4$-cycle
on $D$.

If $H-N_1$ had a bridge, the same argument would give a set $D_1\subseteq C$ of
four vertices that are matched by $M$ into $S$ and are spanned by a $4$-cycle of
$F_1$. By \eqref{eq:square-shore}, $|D\cap D_1|\ge3$. If $D_1=D$, then $F_1$
contains the $4$-cycle $G[D]$, which we excluded. If $|D\cap D_1|=3$, the vertex
of $D_1$ outside $D$ has two neighbours in $D$, contrary to
\eqref{eq:square-shore}. So $N_1$ is as required, a contradiction.
\end{proof}

\bibliographystyle{plain}
\bibliography{references}

\end{document}